\RequirePackage{fix-cm}
\documentclass{interact}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,longtable}
\usepackage{graphicx}
\usepackage[natbibapa]{apacite}
\usepackage{hyperref}
\hypersetup{hidelinks}
\AtBeginDocument{\urlstyle{APACsame}}
\usepackage{microtype,etoolbox}
\AtBeginEnvironment{thebibliography}{\raggedright}
\usepackage{xcolor}

\makeatletter
\long\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss
    \parbox[t]{\LTcapwidth}{%
      \tabledim\z@
      \tablecaptionfont
      \noindent#1{{\tablenumfont#2}\hskip7pt}#3\par
      \vskip\baselineskip}%
    \hss}}}
\makeatother
\DeclareFontShape{OMX}{cmex}{m}{n}{<-> cmex10}{}

\newcommand{\TestFC}{\ensuremath{T_n^{\mathrm{FC}}}}
\newcommand{\TestFS}{\ensuremath{T_n^{\mathrm{FS}}}}
\newcommand{\TestO}{\ensuremath{T_n^{\mathrm{O}}}}
\newcommand{\TestM}{\ensuremath{T_n^M}}
\newcommand{\TestG}{\ensuremath{T_n^G}}
\newcommand{\TestAU}{\ensuremath{T_n^{\mathrm{AU}}}}
\newcommand{\TestMU}{\ensuremath{T_n^{\mathrm{MU}}}}
\newcommand{\TestGX}{\ensuremath{T_n^{\mathrm{GX}}}}
\newcommand{\TestAX}{\ensuremath{T_n^{\mathrm{AX}}}}
\newcommand{\TestMX}{\ensuremath{T_n^{\mathrm{MX}}}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\newtheorem{appendixlemma}{Lemma}[section]

\newtheorem{assumption}{Assumption}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{remark}{Remark}

\newcommand{\Vpath}{V_{\mathrm{path}}}
\newcommand{\Vcorr}{V_{\mathrm{corr}}}
\newcommand{\Vfeas}{V_{\mathrm{feas}}}
\newcommand{\Ofeas}{\Omega_{\mathrm{feas}}}
\newcommand{\wq}{w^{(q)*}}
\newcommand{\wfeas}{\hat w^{\mathrm{feas}}_n}

\title{Inference under Quantisation for Linear Regression: Target Shift, Variance Inflation, and a Feasible Corrected-Moment Test}
\author{
\name{
Jingyao Geng,
Feifei Chen and
Chuanlong Xie*
\thanks{CONTACT Chuanlong Xie.
Email: clxie@bnu.edu.cn}
}
\affil{
Department of Statistics, Faculty of Arts and Sciences, Beijing Normal University,
Zhuhai, China
}
}
\date{}
\makeatletter
\patchcmd{\@maketitle}{\ifsuppldata\else}{\iffalse}{}{\PackageError{manuscript}{Unable to suppress unset article history}{}}
\makeatother

\usepackage[section]{placeins}
\renewcommand\figcaptionfont{\fontsize{9}{11}\selectfont}

\begin{document}
\maketitle

\begin{abstract}
We study hypothesis testing for linear regression coefficients when covariates or stochastic-gradient residuals are subject to unbiased quantisation. Under additive and multiplicative second-moment models with known quantisation levels, we show how quantisation changes the centring and variance required for valid inference. For additive covariate quantisation, a feasible corrected-moment estimator accounts for uncertainty in the estimated Gram matrix through its influence function. A matching sandwich variance estimator yields tests with asymptotically correct size. Pairing this estimator with a studentiser targeting the oracle variance can produce over-rejection, as demonstrated in an independent Gaussian design. For multiplicative covariate quantisation, bias correction requires a corresponding rescaling of the variance. We also establish central limit theorems for averaged stochastic gradient descent with decreasing stepsizes under covariate and residual quantisation, and derive local power for the least-squares tests. Numerical studies illustrate the distinct effects of target correction, variance calibration, and finite-sample optimisation error.
\end{abstract}

\section{Introduction}
\label{sec:intro}\label{sec:related}
Quantisation reduces storage and communication costs in stochastic gradient methods~\citep{Alistarh2017qsgd,Wen2017terngrad}. For linear regression, \citet{ZhangSuZou2025quantization} analyse excess risk under several quantisation channels, and Zhang, Tang, et al.\ (\citeyear{ZhangTangLiangZou2026precision}) study precision scaling laws. These risk guarantees motivate a distinct inferential question: how do quantisation-induced changes in the regression target and sampling variance affect tests of the original coefficient?

\label{sec:measurement}
Covariate quantisation connects to measurement-error models~\citep{Fuller1987measurement_error}. Corrected scores restore population estimating equations~\citep{Nakamura1990corrected}, while multiplicative errors have been studied through errors-in-variables models and estimating functions~\citep{Hwang1986multiplicative,IturriaCarrollFirth1999multiplicative}. Our variance construction uses the heteroscedasticity-consistent sandwich principle~\citep{White1980} and accounts for the estimated correction. The corrected estimator also fits the general framework of moment-based estimation and testing~\citep{NeweyMcFadden1994}.

Stochastic approximation dates to \citet{RobbinsMonro1951}, while averaging was developed by \citet{Ruppert1988} and \citet{PolyakJuditsky1992}. For least squares, \citet{BachMoulines2013} give non-asymptotic risk bounds for constant-step averaged SGD. Online inference includes covariance estimation~\citep{Chen2020statistical_inference_sgd,ZhuChenWu2023}, bootstrap confidence intervals~\citep{Fang2018bootstrap_sgd}, random scaling~\citep{Lee2022random_scaling}, and HiGrad~\citep{SuZhu2023}. High-dimensional online inference has also been developed through debiased SGD~\citep{Han2024debiased_sgd}. These methods motivate examining how quantisation changes the covariance of an averaged iterate.

For quantised regression, \citet{HillSlawski2026onebit} derive asymptotic inference from one-bit dithered predictors, predictor squares, and responses. We consider full-precision responses, known additive or multiplicative error moments, and covariate or SGD-residual quantisation. The resulting target corrections and variance estimators depend on the channel and estimation procedure.

Let \(w^*\) be the population least-squares coefficient for the unquantised data. For a fixed nonzero direction \(a\) and specified value \(c_0\), we test
\begin{equation}\label{eq:null}
H_0:a^\top w^*=c_0\qquad\text{against}\qquad H_1:a^\top w^*\ne c_0.
\end{equation}
We compare ordinary least squares (OLS) with stochastic gradient descent (SGD) using Polyak--Ruppert (PR) averaging. Covariate quantisation can shift the target of both estimators. Residual quantisation preserves the target but changes the SGD innovation variance.
Throughout, quantisation levels are known, the covariate dimension is fixed, and at most one quantisation channel is active.

\paragraph{Contributions}
\begin{enumerate}
\item \emph{Feasible inference under additive covariate quantisation.} We derive a corrected-moment estimator whose influence function retains the joint fluctuation of the response moment and empirical Gram matrix. Its corrected-score sandwich variance yields asymptotically valid tests for OLS and decreasing-step averaged SGD (Theorem~\ref{thm:T2}(iv)--(v)). An oracle correction using the population Gram matrix has a different influence function. We characterise the null distortion from pairing the feasible numerator with the oracle variance target, and show that the ordering of the two variances depends on the distribution (Proposition~\ref{prop:N}(iii) and Appendix~\ref{sec:supp-N}).
\item \emph{Matching target and variance corrections.} For multiplicative covariate quantisation, we give equivalent tests on the quantised and original coefficient scales, with the corresponding variance rescaling. For residual quantisation, we derive the additional innovation variance required to calibrate the averaged-SGD test (Theorem~\ref{thm:T2}(i)--(ii)). We also derive the asymptotic consequences of omitting target correction or using a mismatched variance (Proposition~\ref{prop:N}).
\item \emph{Limit theory and finite-sample comparisons.} We establish central limit theorems for decreasing-step averaged SGD under covariate and residual quantisation (Theorem~\ref{thm:T1}) and local-power limits for OLS (Theorem~\ref{thm:T3}, Appendix~\ref{sec:supp-T3}). Paired experiments compare OLS and averaged SGD on the same observations, separating the effects of target correction and variance calibration from finite-sample optimisation error (Section~\ref{sec:experiments}).
\end{enumerate}

\section{Model and inferential framework}
\label{sec:setup}
We specify the regression and quantisation models, their population targets, and the estimators used for testing. We write \(\|\cdot\|\) for the Euclidean vector norm and \(\|\cdot\|_{\mathrm{op}}\) for the matrix operator norm. Convergence in probability and distribution is denoted by \(\to_p\) and \(\to_d\), respectively.

\subsection{Regression model and quantisation channels}
\label{sec:model}\label{sec:channels}
The inferential target is the population coefficient of the unquantised regression. The covariate dimension \(d\) is fixed. Let \((x,y)\in\mathbb R^d\times\mathbb R\) have positive definite population Gram matrix \(H=\mathbb E[xx^\top]\succ0\), and define 
the population linear projection coefficient by
\(w^*=H^{-1}\mathbb{E}[xy]\), with residual
\(\xi=y-x^\top w^*\) satisfying \(\mathbb{E}[x\xi]=0\).
Under a correctly specified linear conditional-mean model,
\(\mathbb{E}[\xi\mid x]=0\).

\begin{definition}[Multiplicative and additive quantisation]
\label{def:mult-add}
Let \(v\in\mathbb R^m\) be an input and \(\mathcal Q(v)\) its randomised output. Following~\citet[Assumption~3.1 and Definition~3.1]{ZhangSuZou2025quantization}, the map is unbiased if \(\mathbb E[\mathcal Q(v)\mid v]=v\). For a known level \(\epsilon\ge0\), it is \emph{multiplicative} if
\begin{equation}\label{eq:quant-mult}
\mathbb E[(\mathcal Q(v)-v)(\mathcal Q(v)-v)^\top\mid v]=\epsilon vv^\top,
\end{equation}
and \emph{additive} if
\begin{equation}\label{eq:quant-add}
\mathbb E[(\mathcal Q(v)-v)(\mathcal Q(v)-v)^\top\mid v]=\epsilon I_m,
\end{equation}
where \(I_m\) is the \(m\)-dimensional identity matrix.
\end{definition}

We consider two quantisation channels, with at most one
active in each model.
In the \emph{data channel}, the covariates are quantised as
\(z=\mathcal Q_d(x)=x+u\) at a known level \(\epsilon_d\),
and the residual quantiser \(\mathcal Q_o\) is the identity.
In the \emph{gradient channel}, \(\mathcal Q_o\) quantises
the scalar residual within each SGD update at a known
level \(\epsilon_o\), while the covariates remain
unquantised, so \(z=x\).

\subsection{Population targets after quantisation}
\label{sec:quant-targets}
Define the quantised Gram matrix \(H^{(q)}=\mathbb E[zz^\top]\) and target \(\wq=(H^{(q)})^{-1}\mathbb E[zy]\). The superscript \((q)\) identifies objects associated with the quantised regression. Its contrast bias is \(\mathrm{Bias}^{(q)}=a^\top(\wq-w^*)\). The residuals at the quantised and original targets are \(\xi^{(q)}=y-z^\top\wq\) and \(r=y-z^\top w^*\), respectively.

Under the unbiasedness and freshness conditions stated below, \(\mathbb E[zy]=Hw^*\). Consequently,
\begin{equation}\label{eq:quant-targets}
\begin{array}{lll}
\text{multiplicative:}&H^{(q)}=(1+\epsilon_d)H,&\wq=w^*/(1+\epsilon_d),\\[2pt]
\text{additive:}&H^{(q)}=H+\epsilon_dI,&\wq=(H+\epsilon_dI)^{-1}Hw^*.
\end{array}
\end{equation}
The corresponding contrast biases are
\begin{equation}\label{eq:Bias}
\mathrm{Bias}^{(q)}=
\begin{cases}
-\epsilon_d a^\top w^*/(1+\epsilon_d),&\text{multiplicative},\\
-\epsilon_d a^\top(H+\epsilon_dI)^{-1}w^*,&\text{additive}.
\end{cases}
\end{equation}
The multiplicative bias vanishes when \(a^\top w^*=0\), whereas additive quantisation can produce a nonzero contrast bias under the same null. An example is given in Appendix~\ref{sec:supp-worked}. These target changes connect the quantisation models with the measurement-error models reviewed in Section~\ref{sec:measurement}.

\begin{remark}[Known quantisation levels]\label{sec:known-eps}
Examples of quantisers with known levels are given in Appendix~\ref{sec:supp-population}.
\end{remark}

\subsection{Estimators and testing framework}
\label{sec:estimators}
We denote OLS by Track~C and averaged SGD by Track~S.

\paragraph{Least squares (Track C)}
For independent observations \((z_i,y_i)\), define the empirical moments
\[
\hat H_n=\frac1n\sum_{i=1}^nz_iz_i^\top,\qquad
\hat m_n=\frac1n\sum_{i=1}^nz_iy_i.
\]
The OLS estimator is
\begin{equation}\label{eq:ols}
\hat w_n=\hat H_n^{-1}\hat m_n.
\end{equation}
The required inverse exists with probability tending to one under the conditions below.

\paragraph{Averaged SGD (Track S)}
Starting from \(w_0=0\), the update and PR average are
\begin{equation}\label{eq:qsgd}
w_t=w_{t-1}+\gamma_tz_t\mathcal Q_o(y_t-z_t^\top w_{t-1}),\qquad
\bar w_n=\frac1n\sum_{t=0}^{n-1}w_t.
\end{equation}
The average contains \(n\) pre-update iterates. The data quantiser is drawn once per observation, and the same \(z_t\) is used in both positions of the update. The residual quantiser is applied once after observing the current residual. We use the decreasing schedule~\citep{PolyakJuditsky1992,Chen2020statistical_inference_sgd}
\begin{equation}\label{eq:steppr}
\gamma_t=\gamma_0t^{-\kappa},\qquad \gamma_0>0,\quad \kappa\in(1/2,1).
\end{equation}
Under this schedule, the state-dependent remainder vanishes on the root-\(n\) scale.

\paragraph{Testing framework}\label{sec:target}
If \(\hat\theta_n\) estimates \(a^\top w^*\) and \(\hat W_n\) estimates its root-\(n\) asymptotic variance, the Wald statistic and rejection rule are
\begin{equation}\label{eq:wald}
T_n=\frac{\sqrt n(\hat\theta_n-c_0)}{\sqrt{\hat W_n}},\qquad
\varphi_n=\mathbf1\{|T_n|>z_{1-\alpha/2}\}.
\end{equation}
Here \(\alpha\in(0,1)\), \(\Phi\) is the standard normal distribution function, \(z_p\) is its \(p\)th quantile, and \(\mathbf1\{\cdot\}\) is an indicator. The standard error of \(\hat\theta_n\) is \(\sqrt{\hat W_n/n}\). To define the statistics on every sample, we set \(T_n=0\) when a required empirical inverse or positive denominator is unavailable, and record that event. Under the respective theorem conditions, these exceptional events have vanishing probability.

\section{Asymptotic properties of the estimators}
\label{sec:theory}
The following conditions distinguish the moments required for OLS from those controlling the state-dependent noise in SGD.
\begin{assumption}[Standing conditions]
\label{ass:stage1}
\leavevmode\par
\begin{enumerate}
\item[\textbf{(A1)}] \begingroup
\emph{Sampling and freshness.} Dimension $d$ is fixed, each update uses one observation, and observations $(x_t,y_t)$ are i.i.d. and independent of the past. Quantisers are fixed measurable kernels driven by fresh auxiliary variables independent of the observations and all previous draws. Their outputs may depend on their stated inputs, including the current residual on Track~S. Those outputs need not be i.i.d. The direction $a\ne0$ is deterministic. The filtration $\mathcal F_t$ is generated by the observations and quantiser draws through step $t$, together with the initial iterate.
\par\endgroup
\item[\textbf{(A2)}] \emph{Quantisation.} \begingroup
At most one of $\mathcal Q_d,\mathcal Q_o$ is active, at a known level. Both are identities in the full-precision baseline. \endgroup Data channel: \(z=x+u\) with \(\mathbb{E}[u\mid x,y]=0\), and either \(\mathbb{E}[uu^\top\mid x]=\epsilon_dxx^\top\) (multiplicative) or \(\mathbb{E}[uu^\top]=\epsilon_dI\) (additive). Gradient channel: \(z=x\), and with \(o_t:=y_t-x_t^\top w_{t-1}\) and \(e_t:=\mathcal{Q}_o(o_t)-o_t\), \(\mathbb{E}[e_t\mid o_t,x_t,y_t,\mathcal{F}_{t-1}]=0\) and \(\mathbb{E}[e_t^2\mid o_t,x_t,y_t,\mathcal{F}_{t-1}]\) equals \(\epsilon_oo_t^2\) (multiplicative) or \(\epsilon_o\) (additive).
For additive covariate errors, the conditional model in Definition~\ref{def:mult-add} implies the unconditional covariance identity in (A2).
\item[\textbf{(A3)}] \emph{Moments.} Data channel: \(\mathbb{E}\|z\|^4<\infty\) and \(\mathbb{E}y^4<\infty\). Gradient channel: \(\mathbb{E}\|x\|^8<\infty\), \(\mathbb{E}[\|x\|^4\xi^4]<\infty\), \begingroup
and, for $\mathcal G_t=\sigma(\mathcal F_{t-1},x_t,y_t)$, the fixed kernel satisfies $\mathbb E[e_t^4\mid\mathcal G_t]\le C_Qo_t^4$ (multiplicative) or $\le C_Q$ (additive), with a finite deterministic $C_Q$ independent of $t$.
\par\endgroup
\item[\textbf{(A4)}] \emph{Stepsizes (Track S only).} \(\gamma_t\) follows~\eqref{eq:steppr}, \(w_0=0\), and \(\bar w_n\) is as in~\eqref{eq:qsgd}.
\item[\textbf{(A5)}] \emph{Constant conditional second moment, when invoked.} \(\mathbb{E}[\xi^2\mid x]=\sigma^2\) a.s. When \(\mathbb E[\xi\mid x]=0\), this is the usual homoscedasticity condition.
\item[\textbf{(A6)}] \emph{Spectral condition for feasible additive inference.} The truncation threshold \(\tau\in[0,1)\) satisfies
\begin{equation}\label{eq:s-trunc}
\text{S-Trunc}(\tau):\qquad\lambda_{\min}(H)>\tau\lambda_{\max}(H).
\end{equation}
\end{enumerate}
\end{assumption}

The additive data conditions in (A2) imply \(\mathbb E[xu^\top]=0\), \(\mathbb E[uy]=0\), and \(\mathbb E[uu^\top]=\epsilon_dI\). In both data models, \(H^{(q)}\succeq H\succ0\). Let \(\Sigma_0=\mathbb E[\xi^2xx^\top]\) and \(V_0=a^\top H^{-1}\Sigma_0H^{-1}a\) denote the full-precision score covariance and contrast variance. For regression on \(z\), define
\begin{equation}\label{eq:score-cov}
\begin{gathered}
\Sigma(\theta)
=\mathbb E[(y-z^\top\theta)^2zz^\top],\\[3pt]
S_n(\theta)
=\frac1n\sum_{i=1}^n(y_i-z_i^\top\theta)^2z_iz_i^\top,\\[3pt]
\Sigma^{(q)}=\Sigma(\wq),
\qquad
\Sigma_r=\Sigma(w^*).
\end{gathered}
\end{equation}
The three data-channel variance targets are
\begin{equation}\label{eq:targets}
\begin{gathered}
\Vpath
=a^\top(H^{(q)})^{-1}\Sigma^{(q)}(H^{(q)})^{-1}a,\\[3pt]
\Vcorr
=a^\top H^{-1}\Sigma^{(q)}H^{-1}a,\\[3pt]
\Vfeas
=a^\top H^{-1}\Ofeas H^{-1}a,\\[3pt]
\Ofeas
=\Sigma_r-\epsilon_d^2w^*w^{*\top}
\qquad\text{(additive)}.
\end{gathered}
\end{equation}
These root-\(n\) variance targets correspond to the uncorrected, oracle-corrected, and feasible estimators, respectively. The corresponding unscaled estimators have asymptotic variance \(V/n\). The corrected score defining \(\Ofeas\) is given in Section~\ref{sec:statistics}.
\begin{theorem}[Asymptotic normality and variance estimation]
\label{thm:T1}
Suppose that Assumption~\ref{ass:stage1}(A1)--(A3) holds.
\begin{enumerate}
\item[(i)] \begingroup\raggedright\emph{Track C, data channel.} 
The estimator and its variance estimate satisfy
\[
\begin{gathered}
\sqrt{n}\,a^\top(\hat w_n-\wq)
\to_dN(0,\Vpath), \\[6pt]
\hat V_n^{\mathrm{path}}
= a^\top\hat H_n^{-1}S_n(\hat w_n)\hat H_n^{-1}a
\to_p\Vpath,
\end{gathered}
\]
where \(a^\top\wq=a^\top w^*+\mathrm{Bias}^{(q)}\)
and \(\mathrm{Bias}^{(q)}\) is defined
in~\eqref{eq:Bias}.
\par\endgroup
\item[(ii)] \emph{Track S, data channel.} Under Assumption~\ref{ass:stage1}(A4),
\begin{equation}\label{eq:pr-expansion}
\sqrt n(\bar w_n-\wq)=(H^{(q)})^{-1}\frac1{\sqrt n}\sum_{t=1}^nz_t\xi^{(q)}_t+o_p(1).
\end{equation}
Consequently, if \(\Vpath>0\),
\[
\Vpath^{-1/2}\sqrt n\bigl(a^\top\bar w_n-a^\top w^*-\mathrm{Bias}^{(q)}\bigr)\to_dN(0,1).
\]
\item[(iii)] \emph{Track S, gradient channel.} Under Assumption~\ref{ass:stage1}(A4), \(\mathrm{Bias}^{(q)}=0\) and \(\sqrt n\,a^\top(\bar w_n-w^*)\to_dN(0,V_G)\) with
\[
V_G=(1+\epsilon_o)V_0\ \ \text{(multiplicative)},\qquad
V_G=V_0+\epsilon_o\,a^\top H^{-1}a\ \ \text{(additive)},
\]
provided \(V_G>0\). Under Assumption~\ref{ass:stage1}(A5), \(V_0=\sigma^2a^\top H^{-1}a\).
\end{enumerate}
\end{theorem}

The proof is given in Appendix~\ref{sec:supp-T1}.
For covariate quantisation, OLS and averaged SGD have the same leading score on a common sample. For residual quantisation, raw-data OLS has leading innovation \(x_t\xi_t\), while SGD has \(x_t(\xi_t+e_t)\). This explains why their common population target does not imply equal variances. In particular, \(V_G\ge V_0\), whereas \(\Vpath-V_0\) can have either sign because \(\Vpath\) is measured on the quantised target scale.

\begin{remark}[Constant stepsizes]\label{rem:fixed-gamma}
Constant stepsizes can change the long-run variance, and Appendix~\ref{sec:supp-fixedgamma} gives a scalar example and the variance-matching requirement for a test.
\end{remark}

\section{Hypothesis testing}
\label{sec:testing}
We construct tests with matching target and variance corrections, and compare them with uncorrected or mismatched statistics.

\subsection{Test statistics}
\label{sec:statistics}
Estimating a target correction contributes to the influence function and therefore to the standard error.

\paragraph{Multiplicative covariate quantisation}
Since \(a^\top w^*=(1+\epsilon_d)a^\top\wq\), the correctly centred statistic is
\begin{equation}\label{eq:test-M}
T_n^M=\frac{\sqrt n\{a^\top\hat w_n-c_0/(1+\epsilon_d)\}}{\sqrt{\hat V_n^{\mathrm{path}}}}
=\frac{\sqrt n\{(1+\epsilon_d)a^\top\hat w_n-c_0\}}{\sqrt{(1+\epsilon_d)^2\hat V_n^{\mathrm{path}}}}.
\end{equation}
For Track~S, replace only the numerator's OLS estimate by \(\bar w_n\). The same-data OLS residuals consistently estimate the path variance under the corresponding Track~S conditions. At \(c_0=0\), the first form coincides with the uncorrected test.

\paragraph{Residual quantisation}
For averaged SGD in the gradient channel, define
\begin{equation}\label{eq:test-G}
T_n^G=\frac{\sqrt n(a^\top\bar w_n-c_0)}{\sqrt{\hat V_{G,n}}},\qquad
\hat V_{G,n}=
\begin{cases}
(1+\epsilon_o)\hat\sigma^2a^\top\hat H_n^{-1}a,&\text{multiplicative},\\
(\hat\sigma^2+\epsilon_o)a^\top\hat H_n^{-1}a,&\text{additive}.
\end{cases}
\end{equation}
Here \(\hat\sigma^2=n^{-1}\sum_i(y_i-x_i^\top\hat w_n)^2\) uses OLS on the unquantised observations \((x_i,y_i)\), and \(\hat H_n=n^{-1}\sum_i x_ix_i^\top\). Under Assumption~\ref{ass:stage1}(A5), this residual mean square consistently estimates the residual second moment \(\sigma^2=\mathbb E[\xi^2]\). The quantisation contribution is included separately in~\eqref{eq:test-G}.

\paragraph{Additive covariate quantisation: oracle benchmark}
An oracle correction uses the true population Gram matrix \(H\):
\begin{equation}\label{eq:test-O}
T_n^{\mathrm O}=\frac{\sqrt n\{a^\top(I+\epsilon_dH^{-1})\hat w_n-c_0\}}{\sqrt{\hat V_n^{\mathrm{corr}}}},\qquad
\hat V_n^{\mathrm{corr}}=(L_na)^\top S_n(\hat w_n)(L_na).
\end{equation}
The inverse \(L_n\) in the variance estimator may equal \(H^{-1}\) or consistently estimate it. The numerator always uses the true \(H\), making this a theoretical benchmark. For Track~S, replace only the numerator's \(\hat w_n\) by \(\bar w_n\), keeping the same-data OLS variance estimate.

\paragraph{Additive covariate quantisation: feasible OLS}
Let \(\hat H=\hat H_n-\epsilon_dI\). For a symmetric matrix \(M\) with eigenpairs \((\lambda_k,v_k)\) and a fixed threshold \(\tau\in[0,1)\), define the truncated inverse and the event on which truncation is inactive by
\begin{equation}\label{eq:trunc}
\begin{gathered}
T_\tau(M)
=\sum_{k:\lambda_k>\tau\max_l|\lambda_l|}
 \lambda_k^{-1}v_kv_k^\top,\\[3pt]
E_n
=\{\hat H\succ0,\ 
   \lambda_{\min}(\hat H)>\tau\lambda_{\max}(\hat H)\}.
\end{gathered}
\end{equation}
Condition (A6) gives \(\mathbb P(E_n)\to1\). At \(\tau=0\), the condition is \(H\succ0\); for \(\tau>0\), every population direction lies above the truncation threshold. Appendix~\ref{sec:truncation-stress} examines persistent truncation.

The feasible estimator is
\begin{equation}\label{eq:feas-estimator}
\wfeas=(I+\epsilon_dT_\tau(\hat H))\hat w_n,
\qquad
\wfeas=(\hat H_n-\epsilon_dI)^{-1}\hat m_n\quad\text{on }E_n.
\end{equation}
Define its fitted scores and variance estimator by
\begin{equation}\label{eq:feas-var}
\begin{gathered}
\hat\psi_i
=z_i(y_i-z_i^\top\wfeas)+\epsilon_d\wfeas,\\[3pt]
\hat\Omega_n^{\mathrm{feas}}
=\frac1n\sum_{i=1}^n\hat\psi_i\hat\psi_i^\top,\\[3pt]
\hat V_n^{\mathrm{feas}}
=(T_\tau(\hat H)a)^\top
 \hat\Omega_n^{\mathrm{feas}}
 (T_\tau(\hat H)a).
\end{gathered}
\end{equation}
The feasible OLS statistic is
\begin{equation}\label{eq:test-FC}
T_n^{\mathrm{FC}}=\frac{\sqrt n(a^\top\wfeas-c_0)}{\sqrt{\hat V_n^{\mathrm{feas}}}}.
\end{equation}
The population corrected score is \(\psi=zr+\epsilon_dw^*\), with covariance \(\Ofeas\) in~\eqref{eq:targets}. The feasible variance uses the corrected scores at \(\wfeas\), incorporating the empirical Gram fluctuation. The centring identities are derived in Appendix~\ref{sec:supp-T2-FC}.

\paragraph{Additive covariate quantisation: feasible averaged SGD}
Using the same data to compute the empirical moments and the SGD path, put
\begin{equation}\label{eq:test-FS}
G_n=I+\epsilon_dT_\tau(\hat H),\qquad
\bar w_n^{\mathrm{feas}}=G_n\bar w_n,\qquad
T_n^{\mathrm{FS}}=\frac{\sqrt n(a^\top\bar w_n^{\mathrm{feas}}-c_0)}{\sqrt{\hat V_n^{\mathrm{feas}}}}.
\end{equation}
The variance estimate is exactly the OLS-based expression in~\eqref{eq:feas-var}. On a common sample, \(\bar w_n^{\mathrm{feas}}-\wfeas=G_n(\bar w_n-\hat w_n)\), allowing the OLS result to transfer to PR averaging through their root-\(n\) equivalence.

\subsection{Asymptotic level}\label{sec:level}
\begin{theorem}[Asymptotic level at a fixed known quantisation level]\label{thm:T2}
Suppose that Assumption~\ref{ass:stage1}(A1)--(A3) holds and \(H_0\) in~\eqref{eq:null} is true. In each of the following cases, the indicated statistic satisfies \(T_n\to_dN(0,1)\), and its rejection probability in~\eqref{eq:wald} tends to \(\alpha\).
\begin{enumerate}
\item[(i)] \emph{Multiplicative covariate quantisation:} \(T_n^M\) in~\eqref{eq:test-M}, with \(\Vpath>0\), for OLS or, additionally under Assumption~\ref{ass:stage1}(A4), averaged SGD.
\item[(ii)] \emph{Residual quantisation:} \(T_n^G\) in~\eqref{eq:test-G}, under Assumption~\ref{ass:stage1}(A4)--(A5) and \(V_G>0\).
\item[(iii)] \emph{Additive covariate quantisation, oracle benchmark:} \(T_n^{\mathrm O}\) in~\eqref{eq:test-O}, with \(\Vcorr>0\), for OLS or, additionally under Assumption~\ref{ass:stage1}(A4), averaged SGD.
\item[(iv)] \emph{Additive covariate quantisation, feasible OLS:} \(T_n^{\mathrm{FC}}\) in~\eqref{eq:test-FC}, under Assumption~\ref{ass:stage1}(A6) and \(\Vfeas>0\).
\item[(v)] \emph{Additive covariate quantisation, feasible averaged SGD:} \(T_n^{\mathrm{FS}}\) in~\eqref{eq:test-FS}, under Assumption~\ref{ass:stage1}(A4), (A6), and \(\Vfeas>0\), with the OLS-based variance estimate in~\eqref{eq:feas-var}.
\end{enumerate}
\end{theorem}
The central issue in part (iv) is the joint fluctuation of the response moment and the Gram matrix. The corrected moment equation gives
\begin{equation}\label{eq:feas-if}
\begin{gathered}
\sqrt n(\wfeas-w^*)
=H^{-1}\frac1{\sqrt n}\sum_{i=1}^n\psi_i+o_p(1),\\[3pt]
\psi_i
=(z_iy_i-Hw^*)-(z_iz_i^\top-H^{(q)})w^*.
\end{gathered}
\end{equation}
Both terms in the score use the same observation, and their covariance is retained in \(\Ofeas\). In contrast, the oracle influence function is \(H^{-1}z\xi^{(q)}\). This difference explains why the feasible numerator needs its own variance estimator. Detailed proofs of all five parts, including variance consistency and the common-sample transfer to averaged SGD, are given in Appendix~\ref{sec:supp-T2}.

\subsection{Consequences of omitted or mismatched corrections}\label{sec:N}
We compare the valid tests with statistics that omit target correction or use a mismatched variance.


\paragraph{Uncorrected targets}
Let \(\hat\theta_n^{\rm raw}=a^\top\hat w_n\) on Track~C and
\(\hat\theta_n^{\rm raw}=a^\top\bar w_n\) on Track~S.
For either covariate quantisation model, the uncorrected statistic is
\begin{equation}\label{eq:test-U}
\frac{\sqrt n(\hat\theta_n^{\rm raw}-c_0)}
{\sqrt{\hat V_n^{\mathrm{path}}}}.
\end{equation}
We denote this statistic by \(T_n^{\mathrm{AU}}\) under additive
covariate quantisation and by \(T_n^{\mathrm{MU}}\) under
multiplicative covariate quantisation.
Here \(\hat V_n^{\mathrm{path}}\) estimates \(V_{\mathrm{path}}\)
under the corresponding model.
Under the multiplicative model,
\(a^\top\wq=c_0/(1+\epsilon_d)\) when \(H_0\) holds, and
\[
T_n^{\mathrm{MU}}=T_n^M-
\frac{\sqrt n\,\epsilon_dc_0}
{(1+\epsilon_d)\sqrt{\hat V_n^{\mathrm{path}}}}.
\]
Thus \(T_n^{\mathrm{MU}}=T_n^M\) at \(c_0=0\), while a fixed
\(\epsilon_d>0\) produces a nonzero centring error when
\(c_0\ne0\).

\paragraph{Omitted or mismatched variance corrections}
In the gradient channel, omitting the quantisation variance gives
\begin{equation}\label{eq:test-GX}
T_n^{\mathrm{GX}}=\frac{\sqrt n(a^\top\bar w_n-c_0)}{\sqrt{\hat V_{0,n}}},\qquad
\hat V_{0,n}=\hat\sigma^2a^\top\hat H_n^{-1}a.
\end{equation}
For additive feasible correction, use \(\hat V_n^{\mathrm{corr}}=(T_\tau(\hat H)a)^\top S_n(\hat w_n)(T_\tau(\hat H)a)\), where \(\hat w_n\) is the same-data OLS estimator, and define
\begin{equation}\label{eq:test-AX}
T_n^{\mathrm{AXC}}=\frac{\sqrt n(a^\top\wfeas-c_0)}{\sqrt{\hat V_n^{\mathrm{corr}}}},\qquad
T_n^{\mathrm{AXS}}=\frac{\sqrt n(a^\top\bar w_n^{\mathrm{feas}}-c_0)}{\sqrt{\hat V_n^{\mathrm{corr}}}}.
\end{equation}
When discussing both tracks together, we write \(T_n^{\mathrm{AX}}\) for the corresponding member of this pair. The studentiser targets \(\Vcorr\), while the numerators incorporate the estimated Gram correction and have asymptotic variance \(\Vfeas\). Finally, the unscaled multiplicative pairing is
\begin{equation}\label{eq:test-MX}
T_n^{\mathrm{MX}}=\frac{\sqrt n\{(1+\epsilon_d)a^\top\hat w_n-c_0\}}{\sqrt{\hat V_n^{\mathrm{path}}}}
=(1+\epsilon_d)T_n^M,
\end{equation}
with the analogous replacement in the numerator for Track~S.
\begin{proposition}[Null limits under omitted or mismatched corrections]
\label{prop:N}
Suppose that Assumption~\ref{ass:stage1}(A1)--(A3) holds and \(H_0\) is true.
\begin{enumerate}
\item[(i)] Uncorrected covariate quantisation, Track~C or Track~S under Assumption~\ref{ass:stage1}(A4): suppose that \(\epsilon_d>0\) is fixed and the corresponding variance estimate in~\eqref{eq:test-U} converges to a finite positive limit. If \(a^\top\wq\neq c_0\), then \(|T_n^{\mathrm{AU}}|\to_p\infty\) in the additive case and \(|T_n^{\mathrm{MU}}|\to_p\infty\) in the multiplicative case, and the corresponding rejection probability tends to one. In the multiplicative case, the target shifts whenever \(c_0\ne0\).
\item[(ii)] Residual quantisation, Track~S under Assumption~\ref{ass:stage1}(A4)--(A5), with $V_0>0$: for \(T_n^{\mathrm{GX}}\) in~\eqref{eq:test-GX}, studentising by a consistent estimator of $V_0$ while omitting the quantisation-induced variance gives the null limits
\[
\begin{cases}
N(0,1+\epsilon_o),
& \text{multiplicative},\\[2pt]
N\!\left(0,1+
\dfrac{\epsilon_o a^\top H^{-1}a}{V_0}\right)
=
N\!\left(0,1+\dfrac{\epsilon_o}{\sigma^2}\right),
& \text{additive}.
\end{cases}
\]
For $\epsilon_o>0$, both tests have limiting rejection
probabilities greater than the nominal level $\alpha$.
\item[(iii)] Additive covariate quantisation, Track~C and, under Assumption~\ref{ass:stage1}(A4), Track~S, with Assumption~\ref{ass:stage1}(A6), $\Vfeas>0$, and $\Vcorr>0$: each of $T_n^{\mathrm{AXC}}$ and $T_n^{\mathrm{AXS}}$, with \(\hat V^{\mathrm{corr}}_n=(T_\tau(\hat H)a)^\top S_n(\hat w_n)(T_\tau(\hat H)a)\), converges to \(N(0,\Vfeas/\Vcorr)\). Its limiting rejection probability \(2\{1-\Phi(z_{1-\alpha/2}(\Vcorr/\Vfeas)^{1/2})\}\) exceeds \(\alpha\) if and only if \(\Vfeas>\Vcorr\).
\item[(iv)] Multiplicative covariate quantisation, under the conditions of Theorem~\ref{thm:T2}(i) on the relevant track: \(T_n^{\mathrm{MX}}\to_dN(0,(1+\epsilon_d)^2)\), with limiting rejection probability \(2\{1-\Phi(z_{1-\alpha/2}/(1+\epsilon_d))\}>\alpha\) for \(\epsilon_d>0\) (about \(6.20\%\) at \(\epsilon_d=0.05\), \(\alpha=0.05\)).
\end{enumerate}
\end{proposition}

In the independent Gaussian model, \(\Vfeas>\Vcorr\) whenever \(\epsilon_d>0\) and \(w^*\ne0\), so the mismatched tests are liberal. Appendix~\ref{sec:supp-N} gives the variance decomposition and a counterexample to a universal variance ordering. Figure~\ref{fig:size} marks the analytic rejection limit for the simulation design.
Table~\ref{tab:stats} summarises the statistics and the qualifications that determine their null limits.

\begin{table}[!htbp]
\centering\tablefont

\tbl{Statistics for~\eqref{eq:null}. Track~C denotes OLS and Track~S denotes averaged SGD. The null limits hold under the conditions of the cited theorem or proposition.}
{\tablefont
\begin{tabularx}{\textwidth}{@{}l l >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
Statistic & Track & Construction & Null behaviour\\
\midrule
\(T_n^M\), \eqref{eq:test-M} & C, S & Multiplicative bias correction with matching variance rescaling & Standard normal (Theorem~\ref{thm:T2}(i))\\
\(T_n^G\), \eqref{eq:test-G} & S & Studentisation incorporating the variance contribution from residual quantisation & Standard normal (Theorem~\ref{thm:T2}(ii))\\
\(T_n^{\mathrm O}\), \eqref{eq:test-O} & C, S & Oracle correction using the population Gram matrix \(H\) with matching studentisation & Standard normal (Theorem~\ref{thm:T2}(iii))\\
\(T_n^{\mathrm{FC}}\), \eqref{eq:test-FC} & C & Feasible OLS correction with corrected-score variance estimation & Standard normal under S-Trunc (Theorem~\ref{thm:T2}(iv))\\
\(T_n^{\mathrm{FS}}\), \eqref{eq:test-FS} & S & Feasible averaged SGD correction with corrected-score variance estimation & Standard normal under S-Trunc (Theorem~\ref{thm:T2}(v))\\
\(T_n^{\mathrm{AU}}\), \eqref{eq:test-U} & C, S & Omission of additive target-bias correction & Diverges in absolute value if the null target shifts (Proposition~\ref{prop:N}(i))\\
\(T_n^{\mathrm{MU}}\), \eqref{eq:test-U} & C, S & Omission of multiplicative target-bias correction & Equals \(T_n^M\) if \(c_0=0\); diverges in absolute value if \(\epsilon_d>0\) and \(c_0\ne0\) (Proposition~\ref{prop:N}(i))\\
\(T_n^{\mathrm{GX}}\), \eqref{eq:test-GX} & S & Omission of the variance contribution from residual quantisation & Over-rejection when \(\epsilon_o>0\) and \(V_0>0\) (Proposition~\ref{prop:N}(ii))\\
\(T_n^{\mathrm{AXC}},T_n^{\mathrm{AXS}}\), \eqref{eq:test-AX} & C, S & Feasible correction with mismatched studentisation targeting \(V_{\mathrm{corr}}\) & \(N(0,\Vfeas/\Vcorr)\). Over-rejection iff \(\Vfeas>\Vcorr\) (Proposition~\ref{prop:N}(iii))\\
\(T_n^{\mathrm{MX}}\), \eqref{eq:test-MX} & C, S & Multiplicative bias correction without variance rescaling & \(N(0,(1+\epsilon_d)^2)\) (Proposition~\ref{prop:N}(iv))\\
\bottomrule
\end{tabularx}}
\label{tab:stats}
\end{table}

Local-power limits for OLS are established in Theorem~\ref{thm:T3} of Appendix~\ref{sec:supp-T3}, under the fixed-law local array of Definition~\ref{def:locarr}. Table~\ref{tab:eps} summarises the level and power conclusions.

\begin{table}[!htbp]
\centering\tablefont

\tbl{Inference at a fixed known quantisation level. All entries are subject to the respective theorem conditions. For the data channels, the final column additionally assumes the
fourth-moment convergence of the quantisation error stated in Remark~\ref{rem:local-scope}. The
limits are taken first as \(n\to\infty\) and then as \(\epsilon\to0\). The final column describes recovery of full-precision variance after taking the large-sample limit.}
{\tablefont
\begin{tabularx}{\textwidth}{@{}l >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X l@{}}
\toprule
Channel & Asymptotically level-\(\alpha\) tests & Established local power (OLS) & \(\epsilon\to0\)\\
\midrule
Multiplicative covariate quantisation & \(T_n^M\) & \(\beta(\nu/\sqrt{V_M})\) & \(V_M\to V_0\)\\
Additive covariate quantisation, oracle & \(T_n^{\mathrm O}\) & \(\beta(\nu/\sqrt{\Vcorr})\), \(L_n=H^{-1}\) & \(\Vcorr\to V_0\)\\
Additive covariate quantisation, feasible & \(T_n^{\mathrm{FC}}\), \(T_n^{\mathrm{FS}}\) & \(\beta(\nu/\sqrt{\Vfeas})\) for OLS & \(\Vfeas\to V_0\)\\
Residual quantisation & \(T_n^G\) & \textemdash & \(V_G\to V_0\)\\
\bottomrule
\end{tabularx}}
\label{tab:eps}
\end{table}

\section{Numerical studies}
\label{sec:experiments}

\subsection{Experimental design}
\label{sec:design}
We compare least squares (Track~C) with decreasing-step averaged SGD (Track~S). The primary design has $d=10$, $H=\operatorname{diag}(j^{-2})_{j=1}^{10}$, $x\sim N(0,H)$, and $y=x^\top w^*+\xi$, where $\xi\sim N(0,1)$ is independent of $x$. We use $a=(e_1-e_2)/\sqrt2$ and $w^*=\mathbf1$, giving $c_0=0$, while the nonzero-null design uses $w^*=\mathbf1+0.5a$. Sample sizes are $n\in\{2000,5000,10000,20000\}$. Gaussian perturbations satisfy the specified quantisation moments. The independent Track~C study uses $R=10{,}000$ replications, while the paired Track~S--Track~C study uses $R=2000$ and $\kappa\in\{0.55,0.60,0.75\}$. The nominal level is $\alpha=0.05$. Appendix~\ref{sec:simulation-design} gives the mechanisms, quantisation levels, stepsizes, and Monte Carlo summaries.

\subsection{Target correction and variance matching}
Table~\ref{tab:level} compares the additive feasible and oracle tests with the mismatched-variance and uncorrected controls. At $\epsilon_d=0.05$, \TestFC{} rejects at $4.33\%$--$5.38\%$, whereas \TestAX{} rejects at $7.90\%$--$8.26\%$, near its analytic limiting probability of $7.556\%$. The rejection rate of \TestAU{} increases from $63.05\%$ to $100.00\%$ as the nonzero target shift dominates sampling variation. Appendix~\ref{sec:supp-r20} gives the complete additive results and the multiplicative comparison.

\begin{table}[!htbp]
\centering
\small
\tbl{Null rejection rates (\%), additive covariate quantisation, Track~C, \(d=10\), \(\lambda_j=j^{-2}\), \(\epsilon_d=0.05\), \(\alpha=0.05\), \(R=10{,}000\). Wilson 95\% intervals in brackets.}
{\small
\begin{tabular}{@{}rllll@{}}
\toprule
\(n\) & \TestFC{} & \TestO{} & \TestAX{} & \TestAU{} \\
\midrule
2000 & 4.33 [3.95, 4.75] & 5.27 [4.85, 5.73] & 8.26 [7.74, 8.82] & 63.05 [62.10, 63.99] \\
5000 & 5.14 [4.72, 5.59] & 5.14 [4.72, 5.59] & 8.04 [7.52, 8.59] & 95.47 [95.04, 95.86] \\
10000 & 5.24 [4.82, 5.69] & 5.12 [4.70, 5.57] & 7.90 [7.39, 8.44] & 99.92 [99.84, 99.96] \\
20000 & 5.38 [4.95, 5.84] & 5.42 [4.99, 5.88] & 7.91 [7.40, 8.46] & 100.00 [99.96, 100.00] \\
\bottomrule
\end{tabular}}
\label{tab:level}
\end{table}

Under the nonzero multiplicative null, at $n=20000$, $\epsilon_d=0.05$, and $\kappa=0.55$, \TestM{} on Track~S rejects at $5.05\%$, compared with $55.45\%$ for the uncorrected \TestMU{} and $6.40\%$ for \TestMX{}, which omits variance rescaling. Table~\ref{tab:B-headline} reports the corresponding mean estimates, standard errors, and coverage.

\subsection{Finite-sample behaviour of averaged SGD}
Figure~\ref{fig:S-rates} shows the corrected Track~S tests under all four quantisation mechanisms. At $n=20000$ and $\epsilon_d=0.05$, the additive \TestFS{} rejects at $5.00\%$, $5.55\%$, and $19.50\%$ for the three exponents, whereas the same-data \TestFC{} reference rejects at $4.80\%$. Both use the same OLS-based feasible variance, so their difference comes from the estimated contrast. For residual quantisation, matching the innovation variance reduces rejection, but substantial over-rejection remains at $\kappa=0.75$.

Appendix~\ref{sec:integrated-results} gives the complete calibration and paired comparisons. Appendix~\ref{sec:emp-stress} examines PR--OLS differences, remainder magnitudes, and initialisation effects in the primary and weak directions. Sensitivity to the covariance spectrum, persistent truncation, local alternatives, and constant stepsizes is reported in Appendix~\ref{sec:sensitivity}.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth,height=0.85\textheight,keepaspectratio]{figures/sgd_corrected_rates.pdf}
\caption{Null rejection rates (\%), Track~S, with $\epsilon=0.05$, $\alpha=0.05$, and $R=2000$. Panels show \TestFS{}, \TestM{}, and \TestG{} under the indicated quantisation mechanisms. Here $\epsilon=\epsilon_d$ for covariate quantisation and $\epsilon=\epsilon_o$ for residual quantisation, with $d=10$, $H=\operatorname{diag}(j^{-2})$, $a=(e_1-e_2)/\sqrt2$, and $w^*=\mathbf1$. Error bars are pointwise Wilson 95\% intervals. The dashed line marks the nominal level. Colours distinguish $\kappa=0.55,0.60,0.75$.}
\label{fig:S-rates}
\end{figure}

\FloatBarrier

\section{Conclusion}
\label{sec:conclusion}
Valid inference under quantisation requires matching the estimator's target and sampling variance. For additive covariate quantisation, the feasible corrected-moment estimator and its sandwich variance include uncertainty in the empirical Gram matrix. Multiplicative correction requires corresponding variance rescaling, while residual quantisation adds SGD innovation variance. The resulting OLS and decreasing-step averaged-SGD tests have asymptotically correct size. Paired experiments reveal finite-sample optimisation error in averaged SGD.

\FloatBarrier

\bibliographystyle{apacite}
\bibliography{refs}

@inproceedings{ZhangSuZou2025quantization,
  title={Learning under Quantization for High-Dimensional Linear Regression},
  author={Zhang, Dechen and Su, Junwei and Zou, Difan},
  booktitle={International Conference on Learning Representations},
  year={2026},
  url={https://proceedings.iclr.cc/paper_files/paper/2026/hash/2c3a698821dba6fa9a598879c7c96741-Abstract-Conference.html}
}

@inproceedings{ZhangTangLiangZou2026precision,
  title={Scaling Laws for Precision in High-Dimensional Linear Regression},
  author={Zhang, Dechen and Tang, Xuan and Liang, Yingyu and Zou, Difan},
  booktitle={Proceedings of the 43rd International Conference on Machine Learning},
  series={Proceedings of Machine Learning Research},
  volume={306},
  pages={158654--158750},
  publisher={PMLR},
  year={2026},
  url={https://proceedings.mlr.press/v306/zhang26fq.html},
  editor={Zhang, Tong and Dudik, Miroslav and Jaggi, Martin and Agarwal, Alekh and Li, Sharon and Schuurmans, Dale and Zhu, Jerry and Berkenkamp, Felix and Dong, Hanze and Bietti, Alberto}
}

@inproceedings{Alistarh2017qsgd,
  title={{QSGD}: Communication-efficient {SGD} via gradient quantization and encoding},
  author={Alistarh, Dan and Grubic, Demjan and Li, Jerry and Tomioka, Ryota and Vojnovic, Milan},
  booktitle={Advances in Neural Information Processing Systems},
  year={2017},
  volume={30},
  url={https://proceedings.neurips.cc/paper_files/paper/2017/hash/6c340f25839e6acdc73414517203f5f0-Abstract.html},
  editor={Guyon, I. and von Luxburg, U. and Bengio, S. and Wallach, H. and Fergus, R. and Vishwanathan, S. and Garnett, R.},
  publisher={Curran Associates, Inc.}
}

@article{PolyakJuditsky1992,
  title={Acceleration of stochastic approximation by averaging},
  author={Polyak, Boris T. and Juditsky, Anatoli B.},
  journal={SIAM Journal on Control and Optimization},
  volume={30},
  number={4},
  pages={838--855},
  year={1992},
  doi={10.1137/0330046}
}

@inproceedings{BachMoulines2013,
  title={Non-strongly-convex smooth stochastic approximation with convergence rate {$O(1/n)$}},
  author={Bach, Francis and Moulines, Eric},
  booktitle={Advances in Neural Information Processing Systems},
  year={2013},
  volume={26},
  url={https://proceedings.neurips.cc/paper/2013/hash/7fe1f8abaad094e0b5cb1b01d712f708-Abstract.html},
  editor={C. J. Burges and L. Bottou and M. Welling and Z. Ghahramani and K. Weinberger},
  publisher={Curran Associates, Inc.}
}

@article{White1980,
  title={A heteroskedasticity-consistent covariance matrix estimator and a direct test for heteroskedasticity},
  author={White, Halbert},
  journal={Econometrica},
  volume={48},
  number={4},
  pages={817--838},
  year={1980},
  doi={10.2307/1912934}
}

@inproceedings{Wen2017terngrad,
  title={{TernGrad}: Ternary Gradients to Reduce Communication in Distributed Deep Learning},
  author={Wen, Wei and Xu, Cong and Yan, Feng and Wu, Chunpeng and Wang, Yandan and Chen, Yiran and Li, Hai},
  booktitle={Advances in Neural Information Processing Systems},
  year={2017},
  volume={30},
  url={https://proceedings.neurips.cc/paper/2017/file/89fcd07f20b6785b92134bd6c1d0fa42-Paper.pdf},
  editor={Guyon, I. and von Luxburg, U. and Bengio, S. and Wallach, H. and Fergus, R. and Vishwanathan, S. and Garnett, R.},
  publisher={Curran Associates, Inc.}
}

@techreport{Ruppert1988,
  title={Efficient Estimations from a Slowly Convergent {Robbins--Monro} Process},
  author={Ruppert, David},
  institution={Cornell University, School of Operations Research and Industrial Engineering},
  number={781},
  year={1988},
  url={https://ecommons.cornell.edu/handle/1813/8664}
}

@article{Chen2020statistical_inference_sgd,
  title={Statistical inference for model parameters in stochastic gradient descent},
  author={Chen, Xi and Lee, Jason D. and Tong, Xin T. and Zhang, Yichen},
  journal={The Annals of Statistics},
  volume={48},
  number={1},
  pages={251--273},
  year={2020},
  doi={10.1214/18-AOS1801}
}

@article{Han2024debiased_sgd,
  title={Online inference with debiased stochastic gradient descent},
  author={Han, Ruijian and Luo, Lan and Lin, Yuanyuan and Huang, Jian},
  journal={Biometrika},
  volume={111},
  number={1},
  pages={93--108},
  year={2024},
  doi={10.1093/biomet/asad046}
}

@article{Fang2018bootstrap_sgd,
  title={Online bootstrap confidence intervals for the stochastic gradient descent estimator},
  author={Fang, Yixin and Xu, Jinfeng and Yang, Lei},
  journal={Journal of Machine Learning Research},
  volume={19},
  number={78},
  pages={1--21},
  year={2018},
  url={https://jmlr.org/papers/v19/17-370.html},
}

@article{SuZhu2023,
  title={{HiGrad}: Uncertainty Quantification for Online Learning and Stochastic Approximation},
  author={Su, Weijie J. and Zhu, Yuancheng},
  journal={Journal of Machine Learning Research},
  volume={24},
  number={124},
  pages={1--53},
  year={2023},
  url={https://www.jmlr.org/papers/v24/18-521.html}
}

@article{ZhuChenWu2023,
  title={Online Covariance Matrix Estimation in Stochastic Gradient Descent},
  author={Zhu, Wanrong and Chen, Xi and Wu, Wei Biao},
  journal={Journal of the American Statistical Association},
  volume={118},
  number={541},
  pages={393--404},
  year={2023},
  doi={10.1080/01621459.2021.1933498},
}

@article{Lee2022random_scaling,
  title={Fast and Robust Online Inference with Stochastic Gradient Descent via Random Scaling},
  author={Lee, Sokbae and Liao, Yuan and Seo, Myung Hwan and Shin, Youngki},
  journal={Proceedings of the {AAAI} Conference on Artificial Intelligence},
  volume={36},
  number={7},
  pages={7381--7389},
  year={2022},
  doi={10.1609/aaai.v36i7.20701}
}

@article{RobbinsMonro1951,
  title={A Stochastic Approximation Method},
  author={Robbins, Herbert and Monro, Sutton},
  journal={The Annals of Mathematical Statistics},
  volume={22},
  number={3},
  pages={400--407},
  year={1951},
  doi={10.1214/aoms/1177729586}
}

@book{vanderVaart1998,
  title={Asymptotic Statistics},
  author={van der Vaart, Aad W.},
  publisher={Cambridge University Press},
  year={1998},
  doi={10.1017/CBO9780511802256}
}

@incollection{NeweyMcFadden1994,
  title={Large sample estimation and hypothesis testing},
  author={Newey, Whitney K. and McFadden, Daniel},
  booktitle={Handbook of Econometrics},
  volume={4},
  pages={2111--2245},
  publisher={Elsevier},
  year={1994},
  doi={10.1016/S1573-4412(05)80005-4},
  editor={Engle, Robert F. and McFadden, Daniel L.}
}

@misc{HillSlawski2026onebit,
  title={Linear Regression from 1-bit Quantized Data},
  author={Hill, Daniel and Slawski, Martin},
  type={Preprint},
  howpublished={arXiv},
  year={2026},
  url={https://arxiv.org/abs/2603.28989}
}

@book{Fuller1987measurement_error,
  title={Measurement Error Models},
  author={Fuller, Wayne A.},
  publisher={Wiley},
  year={1987},
  doi={10.1002/9780470316665}
}

@article{Hwang1986multiplicative,
  title={Multiplicative Errors-in-Variables Models with Applications to Recent Data Released by the {U.S.} {D}epartment of {E}nergy},
  author={Hwang, Jiunn T.},
  journal={Journal of the American Statistical Association},
  volume={81},
  number={395},
  pages={680--688},
  year={1986},
  doi={10.1080/01621459.1986.10478321}
}

@article{IturriaCarrollFirth1999multiplicative,
  title={Polynomial Regression and Estimating Functions in the Presence of Multiplicative Measurement Error},
  author={Iturria, Stephen J. and Carroll, Raymond J. and Firth, David},
  journal={Journal of the Royal Statistical Society: Series B (Statistical Methodology)},
  volume={61},
  number={3},
  pages={547--561},
  year={1999},
  doi={10.1111/1467-9868.00192}
}

@inproceedings{Mou2020linear_sa,
  title={On Linear Stochastic Approximation: Fine-grained {P}olyak--{R}uppert and Non-Asymptotic Concentration},
  author={Mou, Wenlong and Li, Chris Junchi and Wainwright, Martin J. and Bartlett, Peter L. and Jordan, Michael I.},
  booktitle={Proceedings of the Thirty Third Conference on Learning Theory},
  series={Proceedings of Machine Learning Research},
  volume={125},
  pages={2947--2997},
  year={2020},
  url={https://proceedings.mlr.press/v125/mou20a.html},
  editor={Abernethy, Jacob and Agarwal, Shivani},
  publisher={PMLR}
}

@incollection{Dvoretzky1972,
  title={Asymptotic Normality for Sums of Dependent Random Variables},
  author={Dvoretzky, Aryeh},
  booktitle={Proceedings of the Sixth {Berkeley} Symposium on Mathematical Statistics and Probability},
  volume={2},
  pages={513--535},
  publisher={University of California Press},
  year={1972},
  url={https://digicoll.lib.berkeley.edu/record/113241},
  editor={Le Cam, Lucien M. and Neyman, Jerzy and Scott, Elizabeth L.}
}

@article{LipshitzWannamakerVanderkooy1992dither,
  title={Quantization and Dither: A Theoretical Survey},
  author={Lipshitz, Stanley P. and Wannamaker, Robert A. and Vanderkooy, John},
  journal={Journal of the Audio Engineering Society},
  volume={40},
  number={5},
  pages={355--375},
  year={1992},
  url={https://aes.org/publications/elibrary/elibrary-page/?id=7047}
}

@article{Nakamura1990corrected,
 author={Nakamura, Tsuyoshi},
 title={Corrected score function for errors-in-variables models: Methodology and application to generalized linear models},
 journal={Biometrika}, volume={77}, number={1}, pages={127--137}, year={1990}, doi={10.1093/biomet/77.1.127}
}
\appendix
\section{Notation and assumptions}
\label{sec:supp-notation}

The appendices provide the proofs, additional simulation results, paired comparisons, and remainder diagnostics. They also give a constant-step counterexample, conditional moment identities for parameter quantisation, and further discussion.

Notation follows Sections~\ref{sec:setup}--\ref{sec:statistics} of the main text. The additive and multiplicative quantisation models follow~\citet{ZhangSuZou2025quantization}.

\paragraph{Notation}
We write \(x\in\mathbb R^d\) for a covariate vector and \(y\in\mathbb R\) for a response. All vectors and matrices are real. We use \(\|\cdot\|\) for the Euclidean norm of a vector and \(\|\cdot\|_{\mathrm{op}}\) for the operator norm of a matrix. The relations \(A\succ0\) and \(A\succeq0\) mean that the symmetric matrix \(A\) is positive definite and positive semidefinite, respectively. The symbols \(\to_p\) and \(\to_d\) denote convergence in probability and in distribution. As usual, \(O_p(1)\) denotes boundedness in probability and \(o_p(1)\) convergence to zero in probability.

\paragraph{Objects} The covariate is \(z=\mathcal{Q}_d(x)=x+u\) in the data channel and \(z=x\) otherwise. The population Gram matrices and regression targets are \(H=\mathbb{E}[xx^\top]\), \(H^{(q)}=\mathbb{E}[zz^\top]\), \(w^*=H^{-1}\mathbb{E}[xy]\), and \(\wq=(H^{(q)})^{-1}\mathbb{E}[zy]\). The residuals are \(\xi=y-x^\top w^*\), \(\xi^{(q)}=y-z^\top\wq\), and \(r=y-z^\top w^*\). We write \(\Sigma(\theta)=\mathbb{E}[(y-z^\top\theta)^2zz^\top]\), \(\Sigma^{(q)}=\Sigma(\wq)\), \(\Sigma_r=\Sigma(w^*)\), and \(\Sigma_0=\mathbb{E}[\xi^2xx^\top]\), with \(S_n(\theta)\) denoting the sample analogue of \(\Sigma(\theta)\). The empirical moments are \(\hat H_n=n^{-1}\sum_iz_iz_i^\top\), \(\hat m_n=n^{-1}\sum_iz_iy_i\), and \(\hat H=\hat H_n-\epsilon_dI\). The variances \(\Vpath\), \(\Vcorr\), and \(\Vfeas\) are defined in~\eqref{eq:targets}. The quantities \(T_\tau\), \(E_n\), \(\wfeas\), \(\hat\Omega^{\mathrm{feas}}_n\), and \(\hat V^{\mathrm{feas}}_n\) are defined in Section~\ref{sec:statistics}.

\paragraph{Plot labels} FC, FS, O, M, G, AU, MU, MX, and GX denote the corresponding statistics in the main text. AU and MU denote the uncorrected statistics under additive and multiplicative covariate quantisation, respectively. AX denotes $T_n^{\mathrm{AXC}}$ on Track~C and $T_n^{\mathrm{AXS}}$ on Track~S. C and S distinguish tracks where needed.

\paragraph{Assumption labels} Table~\ref{tab:labels} maps the conditions of the main text to the shorter labels used in the proofs.

\paragraph{Organisation}
Appendices~\ref{sec:supp-T1}--\ref{sec:supp-T3} establish the estimator limits, corrected-score inference, and OLS local power. Appendices~\ref{sec:supp-fixedgamma}--\ref{sec:supp-param} examine constant-step variance and the innovation moments induced by parameter quantisation.
\par We use the weak law of large numbers entrywise at fixed \(d\). The multivariate Lindeberg--L\'evy and Lindeberg--Feller central limit theorems are applied via the Cram\'er--Wold device~\citep{vanderVaart1998}. For martingale arrays, we use the central limit theorem of~\citet{Dvoretzky1972}. Other tools are Slutsky's lemma, the continuous mapping theorem, and the portmanteau lemma~\citep{vanderVaart1998}, together with Weyl's eigenvalue inequality \(|\lambda_k(A)-\lambda_k(B)|\le\|A-B\|\) for symmetric \(A,B\).

\begin{table}[!htbp]
\centering
\tablefont
\tbl{Assumption labels.}
{\tablefont
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X l@{}}
\toprule
Label & Content & Main text \\
\midrule
S-QFresh & quantiser randomness at step \(t\) independent of the past given its input, with the exact second-moment model & (A1)--(A2) \\
S-PRMom & moments for the SGD linearisation & (A3) \\
S-StepPR & \(\gamma_t=\gamma_0t^{-\kappa}\), \(\kappa\in(1/2,1)\), \(w_0=0\) & (A4) \\
S-Hom & \(\mathbb{E}[\xi^2\mid x]=\sigma^2\) & (A5) \\
S-AddMom & \(\mathbb{E}[u\mid x,y]=0\), \(\mathbb{E}[uu^\top]=\epsilon_dI\) & (A2) \\
S-FeasMom & \(\mathbb{E}\|z\|^4<\infty\), \(\mathbb{E}y^4<\infty\), i.i.d.\ rows & (A1), (A3) \\
S-Trunc\((\tau)\) & \(\lambda_{\min}(H)>\tau\lambda_{\max}(H)\) & (A6) \\
S-FeasPos, S-CorrPos, S-PathPos & \(\Vfeas>0\), \(\Vcorr>0\), \(\Vpath>0\) & Theorem~\ref{thm:T2}, Proposition~\ref{prop:N} \\
S-LocArr & local triangular array & Definition~\ref{def:locarr} \\
\bottomrule
\end{tabularx}}
\label{tab:labels}
\end{table}

\FloatBarrier

\section{Proof of Theorem~\ref{thm:T1}}
\label{sec:supp-T1}

\subsection{Population identities in the data channel}
\label{sec:supp-population}

Let \(z=x+u\) with \(\mathbb{E}[u\mid x,y]=0\). Then \(\mathbb{E}[xu^\top]=0\) and \(\mathbb{E}[uy]=0\), so \(\mathbb{E}[zy]=\mathbb{E}[xy]=Hw^*\) and \(\mathbb{E}[zx^\top]=H\).

\emph{Multiplicative.} \(\mathbb{E}[uu^\top\mid x]=\epsilon_dxx^\top\) gives \(\mathbb{E}[zz^\top\mid x]=(1+\epsilon_d)xx^\top\), hence \(H^{(q)}=(1+\epsilon_d)H\), \(\wq=w^*/(1+\epsilon_d)\), and \(\mathrm{Bias}^{(q)}=a^\top(\wq-w^*)=-\epsilon_da^\top w^*/(1+\epsilon_d)=-\epsilon_da^\top\wq\). If \(a^\top w^*=0\) then \(\mathrm{Bias}^{(q)}=0\).

\emph{Additive.} \(\mathbb{E}[uu^\top]=\epsilon_dI\) gives \(H^{(q)}=H+\epsilon_dI\) and \(\wq=(H+\epsilon_dI)^{-1}Hw^*\). Since \(H^{(q)}w^*=Hw^*+\epsilon_dw^*\), \(\wq-w^*=-\epsilon_d(H^{(q)})^{-1}w^*\), so
\begin{equation}
\label{eq:bias-add}
\mathrm{Bias}^{(q)}=-\epsilon_d\,a^\top(H+\epsilon_dI)^{-1}w^*=-\epsilon_d\,a^\top H^{-1}\wq,
\end{equation}
where the last equality uses that \(H\) and \(H^{(q)}\) commute. The identity does not factor through \(a^\top w^*\).
In both models \(\mathbb{E}[z\xi^{(q)}]=\mathbb{E}[zy]-H^{(q)}\wq=0\).

\emph{Homoscedastic multiplicative example.} 
Under S-Hom, $\mathbb E[\xi\mid x]=0$, and $u\perp\xi\mid x$,
 \(\Sigma^{(q)}=\sigma^2(1+\epsilon_d)H+(1+\epsilon_d)^{-2}\mathbb{E}[((\epsilon_dx-u)^\top w^*)^2zz^\top]\). The \(\sigma^2\) part of \(\Vpath\) equals \(V_0/(1+\epsilon_d)\) and the second part is nonnegative, so \(\Vpath-V_0\) has no sign a priori, whereas \(V_M=(1+\epsilon_d)^2\Vpath\ge V_0\).

\paragraph{Known quantisation levels}
Subtractive uniform dithering on a grid of known spacing
\(\Delta\), with dithers independent of the input and no
overload, produces input-independent additive errors with
variance \(\Delta^2/12\)
\citep{LipshitzWannamakerVanderkooy1992dither}.
Independent coordinate dithers therefore give the covariate
error covariance \((\Delta^2/12)I\) and quantisation level
\(\epsilon_d=\Delta^2/12\), while the scalar construction
gives the corresponding additive residual model.
The multiplicative covariance in~\eqref{eq:quant-mult}
is obtained from \(z=(1+g)x\), where \(g\) is a common
scalar gain independent of \((x,y)\) with
\(\mathbb{E}[g]=0\) and
\(\mathbb{E}[g^2]=\epsilon_d\).

\subsection{Example: additive null bias}
\label{sec:supp-worked}

Consider
\[
H=\operatorname{diag}(\lambda_1,\lambda_2),\qquad
w^*=(1,1)^\top,\qquad
a=\frac{e_1-e_2}{\sqrt2},
\]
where \(\lambda_1,\lambda_2>0\), \(\lambda_1\ne\lambda_2\), and \(e_j\) is the \(j\)th standard basis vector. Then \(a^\top w^*=0\), but the two coordinates are attenuated differently. With \(H=\operatorname{diag}(1,0.25)\) and \(\epsilon_d=0.05\), \(\wq=(1/1.05,\ 0.25/0.30)^\top\approx(0.952,0.833)^\top\), and \(\mathrm{Bias}^{(q)}\approx\{(0.952-1)-(0.833-1)\}/\sqrt2\approx0.084\). Hence \(\sqrt n\,\mathrm{Bias}^{(q)}\approx6\) at \(n=5000\). If \(a=e_j\) and \(H\) is diagonal, \(\mathrm{Bias}^{(q)}=-\epsilon_dw^*_j/(\lambda_j+\epsilon_d)\), which vanishes under \(w^*_j=0\). The simulation contrast \(a=(e_1-e_2)/\sqrt2\) with \(w^*=\mathbf 1\) is the same mechanism in higher dimension.

\subsection{Part (i): least squares}
\label{sec:supp-T1-OLS}

On \(\{\hat H_n\text{ invertible}\}\), whose probability tends to one by the law of large numbers and \(H^{(q)}\succ0\), \(\hat w_n-\wq=\hat H_n^{-1}n^{-1}\sum_iz_i\xi^{(q)}_i\) exactly. The summands \(z_i\xi^{(q)}_i\) are i.i.d., mean zero, with \(\mathbb{E}\|z\xi^{(q)}\|^2<\infty\) by (A3) and Cauchy--Schwarz. The Lindeberg--L\'evy theorem gives \(n^{-1/2}\sum_iz_i\xi^{(q)}_i\to_dN(0,\Sigma^{(q)})\). Together with \(\hat H_n^{-1}\to_p(H^{(q)})^{-1}\), Slutsky's lemma gives \(\sqrt n\,a^\top(\hat w_n-\wq)\to_dN(0,\Vpath)\).
For the residual sandwich studentiser~\citep{White1980}, with \(\delta_n=\hat w_n-\wq=O_p(n^{-1/2})\),
\[
\|S_n(\hat w_n)-S_n(\wq)\|\le2\|\delta_n\|\frac1n\sum_i|\xi^{(q)}_i|\|z_i\|^3+\|\delta_n\|^2\frac1n\sum_i\|z_i\|^4=o_p(1),
\]
and \(S_n(\wq)\to_p\Sigma^{(q)}\) by the law of large numbers. Hence \(\hat V^{\mathrm{path}}_n\to_p\Vpath\) by continuous mapping.

\subsection{Parts (ii)--(iii): decreasing-step SGD}

Write \(H_q:=H^{(q)}\) (\(=H\) in the gradient channel), \(\mu:=\lambda_{\min}(H_q)\), \(\eta_t:=w_t-\wq\) (\(\wq=w^*\) in the gradient channel), and \(D_t:=z_t\xi^{(q)}_t\) (data) or \(D_t:=x_t(\xi_t+e_t)\) (gradient). In both channels the recursion is exactly
\begin{equation}
\label{eq:rec}
\eta_t=\eta_{t-1}-\gamma_tH_q\eta_{t-1}+\gamma_t\zeta_t,\qquad \zeta_t=D_t-(z_tz_t^\top-H_q)\eta_{t-1}.
\end{equation}
\emph{Data:} \(y_t-z_t^\top w_{t-1}=\xi^{(q)}_t-z_t^\top\eta_{t-1}\). \emph{Gradient:} \(o_t=\xi_t-x_t^\top\eta_{t-1}\). In each case add and subtract \(\gamma_tH_q\eta_{t-1}\).

Let \(\mathcal F_t\) be the sigma-field generated by the observations and quantiser draws through step \(t\), together with the deterministic initial iterate. Then \(\eta_{t-1}\) is \(\mathcal F_{t-1}\)-measurable, and the fresh observation at step \(t\) is independent of \(\mathcal F_{t-1}\). In the gradient channel put \(\mathcal G_t=\sigma(\mathcal F_{t-1},x_t,y_t)\). The residual \(o_t\) is \(\mathcal G_t\)-measurable. By (A1)--(A2), \(\mathbb E[e_t\mid\mathcal G_t]=0\). Consequently, in either channel,
\[
\mathbb E[D_t\mid\mathcal F_{t-1}]=0,
\qquad \mathbb E[z_tz_t^\top\mid\mathcal F_{t-1}]=H_q.
\]
By (A3), the conditional fourth moment satisfies
$\mathbb E[e_t^4\mid\mathcal G_t]\le C_Qo_t^4$
in the multiplicative case and
$\mathbb E[e_t^4\mid\mathcal G_t]\le C_Q$
in the additive case.
\par

\begin{appendixlemma}[Second-moment bound]
\label{lem:second}
Under (A1)--(A4) there is \(K<\infty\) with \(\mathbb{E}\|\eta_t\|^2\le K\gamma_t\) for all \(t\ge1\).
\end{appendixlemma}

\begin{proof}

Let \(v_t=\mathbb E\|\eta_t\|^2\), \(A_t=I-\gamma_tz_tz_t^\top\), and \(b=\mathbb E[\|z\|^2z\xi^{(q)}]\), with \(z=x\) and \(\xi^{(q)}=\xi\) in the gradient channel. The recursion is \(\eta_t=A_t\eta_{t-1}+\gamma_tD_t\). Define
\[
m_4=\mathbb E\|z\|^4,\quad
s_2=\mathbb E[\|z\|^2\bigl(\xi^{(q)}\bigr)^2],\quad
m_3=\mathbb E[\|z\|^3|\xi^{(q)}|].
\]
These constants are finite: in the data channel, \(\mathbb E\bigl(\xi^{(q)}\bigr)^4<\infty\) follows from \(\xi^{(q)}=y-z^\top\wq\), and H\"older's inequality bounds \(s_2\) and \(m_3\). The gradient moments in (A3) likewise suffice. Since \((zz^\top)^2=\|z\|^2zz^\top\),
\[
\mathbb E[A_t^\top A_t\mid\mathcal F_{t-1}]
=I-2\gamma_tH_q+\gamma_t^2\mathbb E[\|z\|^2zz^\top]
\preceq(1-2\mu\gamma_t+m_4\gamma_t^2)I.
\]
The first-order cross term vanishes by \(\mathbb E[z\xi^{(q)}]=0\). The quantiser cross term vanishes by conditioning on \(\mathcal G_t\), even though \(e_t\) depends on the current state. Thus
\[
2\gamma_t\eta_{t-1}^\top
\mathbb E[A_t^\top D_t\mid\mathcal F_{t-1}]
=-2\gamma_t^2\eta_{t-1}^\top b
\le \gamma_t^2m_3(1+\|\eta_{t-1}\|^2).
\]
In the data channel \(\mathbb E[\|D_t\|^2\mid\mathcal F_{t-1}]=s_2\). In the gradient channel, the mixed term \(\xi_te_t\) also vanishes, so the exact second-moment model gives
\[
\begin{aligned}
\mathbb E[\|D_t\|^2\mid\mathcal F_{t-1}]
&=s_2+\epsilon_o\mathbb E[\|x\|^2(\xi-x^\top\eta_{t-1})^2\mid\mathcal F_{t-1}]\\
&\le(1+2\epsilon_o)s_2+2\epsilon_om_4\|\eta_{t-1}\|^2
\end{aligned}
\]
in the multiplicative case, and it equals \(s_2+\epsilon_o\mathbb E\|x\|^2\) in the additive case. Hence there are finite nonnegative constants \(A,B\) such that
\[
v_t\le(1-2\mu\gamma_t+A\gamma_t^2)v_{t-1}+B\gamma_t^2.
\]
This also establishes finiteness of every \(v_t\), starting from \(v_0=\|\wq\|^2\). For sufficiently large \(t\), \(\mu\gamma_t\le1\) and \(A\gamma_t\le\mu\), yielding
\[
v_t\le(1-\mu\gamma_t)v_{t-1}+B\gamma_t^2.
\]
For \(t\ge2\), the mean value theorem gives
\[
0\le\gamma_{t-1}-\gamma_t
\le C_\kappa\frac{\gamma_t}{t},\qquad
C_\kappa=\kappa 2^{\kappa+1}.
\]
Because \(t\gamma_t=\gamma_0t^{1-\kappa}\to\infty\), choose \(T\ge2\) so that all preceding large-\(t\) bounds hold and \(C_\kappa/t\le\mu\gamma_t/2\) for \(t\ge T\). Put
\[
K=\max\left\{\max_{1\le t\le T}\frac{v_t}{\gamma_t},\frac{2B}{\mu}\right\}.
\]
If \(v_{t-1}\le K\gamma_{t-1}\), the nonnegative contraction factor and \(\gamma_{t-1}\ge\gamma_t\) give
\[
\begin{aligned}
v_t&\le K\gamma_{t-1}-\mu K\gamma_t\gamma_{t-1}+B\gamma_t^2\\
&\le K\gamma_t+K(\gamma_{t-1}-\gamma_t)-\mu K\gamma_t^2+B\gamma_t^2\\
&\le K\gamma_t+(B-\mu K/2)\gamma_t^2\le K\gamma_t.
\end{aligned}
\]
Induction from \(T\), together with the finite initial segment in the definition of \(K\), proves the assertion.
\par
\end{proof}

\begin{appendixlemma}[Linearisation]
\label{lem:lin}
Under (A1)--(A4), \(\sqrt n\,\bar\eta_n=H_q^{-1}n^{-1/2}\sum_{t=1}^nD_t+o_p(1)\), where \(\bar\eta_n=n^{-1}\sum_{t=0}^{n-1}\eta_t\).
\end{appendixlemma}

\begin{proof}

Put \(M_t=(z_tz_t^\top-H_q)\eta_{t-1}\). Rearranging~\eqref{eq:rec} yields
\[
H_q\eta_{t-1}=\frac{\eta_{t-1}-\eta_t}{\gamma_t}+D_t-M_t.
\]
The summation-by-parts identity follows by shifting the index in the second sum:
\[
\begin{aligned}
\sum_{t=1}^n\frac{\eta_{t-1}-\eta_t}{\gamma_t}
&=\sum_{t=0}^{n-1}\frac{\eta_t}{\gamma_{t+1}}
-\sum_{t=1}^n\frac{\eta_t}{\gamma_t}\\
&=\frac{\eta_0}{\gamma_1}-\frac{\eta_n}{\gamma_n}
+\sum_{t=1}^{n-1}\eta_t\left(\frac1{\gamma_{t+1}}-\frac1{\gamma_t}\right).
\end{aligned}
\]
The summation-by-parts approach to averaged stochastic approximation~\citep{PolyakJuditsky1992} gives the following exact identity, whose remainder terms are bounded below:
\[
H_q\sqrt n\,\bar\eta_n
=\frac1{\sqrt n}\sum_{t=1}^nD_t+B_n+J_n-R_{H,n},
\]
where
\[
\begin{aligned}
B_n&=\frac1{\sqrt n}\left(\frac{\eta_0}{\gamma_1}-\frac{\eta_n}{\gamma_n}\right),\\
J_n&=\frac1{\sqrt n}\sum_{t=1}^{n-1}\eta_t
\left(\frac1{\gamma_{t+1}}-\frac1{\gamma_t}\right),\qquad
R_{H,n}=\frac1{\sqrt n}\sum_{t=1}^nM_t.
\end{aligned}
\]
Lemma~\ref{lem:second} and Cauchy--Schwarz give
\[
\mathbb E\|B_n\|\le\frac{\|\eta_0\|}{\gamma_1\sqrt n}
+\frac{\sqrt K}{\sqrt{n\gamma_n}}
=O(n^{-1/2})+O(n^{(\kappa-1)/2}).
\]
Since \(s\mapsto s^\kappa\) is concave,
\[
0\le\frac1{\gamma_{t+1}}-\frac1{\gamma_t}
\le\frac{\kappa}{\gamma_0}t^{\kappa-1}.
\]
Consequently,
\[
\mathbb E\|J_n\|\le\frac{C}{\sqrt n}\sum_{t=1}^{n-1}t^{\kappa/2-1}
=O(n^{(\kappa-1)/2})\to0.
\]
For the random-Hessian remainder, freshness gives the conditional statements
\[
\mathbb E[M_t\mid\mathcal F_{t-1}]=0,\qquad
\mathbb E[\|M_t\|^2\mid\mathcal F_{t-1}]
\le C_H\|\eta_{t-1}\|^2,
\]
with \(C_H=\mathbb E\|zz^\top-H_q\|_{\mathrm{op}}^2<\infty\). Taking expectations yields \(\mathbb E\|M_t\|^2\le C_Hv_{t-1}\). For \(s<t\), \(M_s\) is \(\mathcal F_{t-1}\)-measurable and
\[
\mathbb E[M_s^\top M_t]
=\mathbb E[M_s^\top\mathbb E(M_t\mid\mathcal F_{t-1})]=0.
\]
Orthogonality therefore gives, treating \(t=1\) separately,
\[
\begin{aligned}
\mathbb E\|R_{H,n}\|^2
&=\frac1n\sum_{t=1}^n\mathbb E\|M_t\|^2\\
&\le\frac{C_H}{n}\left(v_0+K\sum_{t=2}^n\gamma_{t-1}\right)
=O(n^{-1})+O(n^{-\kappa})\to0.
\end{aligned}
\]
Both \(B_n,J_n\) converge to zero in \(L^1\), and \(R_{H,n}\) converges to zero in \(L^2\), hence also in \(L^1\) and in probability. Since \(\|H_q^{-1}\|_{\mathrm{op}}\le\mu^{-1}\), multiplication by \(H_q^{-1}\) proves the claim for precisely the averaging convention \(\bar\eta_n=n^{-1}\sum_{t=0}^{n-1}\eta_t\).
\par
\end{proof}

\emph{Part (ii).} In the data channel \(D_t=z_t\xi^{(q)}_t\) is i.i.d.\ with mean zero and covariance \(\Sigma^{(q)}\). The Lindeberg--L\'evy theorem and Lemma~\ref{lem:lin} give \(\sqrt n\,a^\top(\bar w_n-\wq)\to_dN(0,\Vpath)\), and \(a^\top\wq=a^\top w^*+\mathrm{Bias}^{(q)}\). The vector form of Lemma~\ref{lem:lin} is the expansion stated in Theorem~\ref{thm:T1}(ii).

\emph{Part (iii).} For the gradient channel, the tower property gives
\[
\mathbb E[D_t\mid\mathcal F_{t-1}]
=\mathbb E[x_t\xi_t\mid\mathcal F_{t-1}]
+\mathbb E[x_t\mathbb E(e_t\mid\mathcal G_t)\mid\mathcal F_{t-1}]=0.
\]
Thus \(D_t\) is a square-integrable martingale difference, although its distribution depends on \(\eta_{t-1}\). Write \(C_t=\mathbb E[D_tD_t^\top\mid\mathcal F_{t-1}]\). Conditioning on \(\mathcal G_t\) eliminates both mixed terms, so
\[
C_t=\Sigma_0+\mathbb E[x_tx_t^\top\mathbb E(e_t^2\mid\mathcal G_t)\mid\mathcal F_{t-1}].
\]
For additive quantisation this is exactly \(\Sigma_0+\epsilon_oH\). For multiplicative quantisation, define
\[
L(h)=\mathbb E[xx^\top\xi(x^\top h)],\qquad
Q(h)=\mathbb E[xx^\top(x^\top h)^2].
\]
Expansion of \(o_t^2=(\xi_t-x_t^\top\eta_{t-1})^2\) gives
\[
C_t=(1+\epsilon_o)\Sigma_0-2\epsilon_oL(\eta_{t-1})+\epsilon_oQ(\eta_{t-1}).
\]
With \(c_3=\mathbb E[\|x\|^3|\xi|]<\infty\) and \(c_4=\mathbb E\|x\|^4<\infty\),
\[
\|L(h)\|_{\mathrm{op}}\le c_3\|h\|,\qquad
\|Q(h)\|_{\mathrm{op}}\le c_4\|h\|^2.
\]
These moments follow from (A3), for example
\(c_3\le(\mathbb E[\|x\|^2\xi^2])^{1/2}(\mathbb E\|x\|^4)^{1/2}\).
Let \(\Sigma_G=(1+\epsilon_o)\Sigma_0\) (multiplicative) or \(\Sigma_G=\Sigma_0+\epsilon_oH\) (additive). In the multiplicative case Lemma~\ref{lem:second} gives
\[
\begin{aligned}
\mathbb E\left\|\frac1n\sum_{t=1}^n C_t-\Sigma_G\right\|_{\mathrm{op}}
&\le\frac{\epsilon_o}{n}\sum_{t=1}^n
\left(2c_3\sqrt{v_{t-1}}+c_4v_{t-1}\right)\\
&=O(n^{-1})+O(n^{-\kappa/2})+O(n^{-\kappa})\to0.
\end{aligned}
\]
The initial contribution is controlled separately by the finite second moment \(v_0\). This establishes convergence of the predictable covariance in \(L^1\), hence in probability.

To verify conditional Lindeberg without assuming fourth moments of the iterates, fix \(\delta>0\) and set
\[
\mathcal L_n(\delta)=\frac1n\sum_{t=1}^n
\mathbb E[\|D_t\|^2\mathbf1\{\|D_t\|>\delta\sqrt n\}\mid\mathcal F_{t-1}],
\qquad A_t^*=\{\|\eta_{t-1}\|\le1\}.
\]
The event \(A_t^*\) is \(\mathcal F_{t-1}\)-measurable. On this event, the kernel fourth-moment bound, \((a+b)^4\le8(a^4+b^4)\), and (A3) imply a deterministic bound
\[
\mathbf1_{A_t^*}\mathbb E[\|D_t\|^4\mid\mathcal F_{t-1}]\le C_D.
\]
Indeed, in the multiplicative case,
\[
\begin{aligned}
\mathbb E[\|x\|^4e_t^4\mid\mathcal F_{t-1}]
&\le C_Q\mathbb E[\|x\|^4(\xi-x^\top\eta_{t-1})^4\mid\mathcal F_{t-1}]\\
&\le8C_Q\left(\mathbb E[\|x\|^4\xi^4]
+\mathbb E\|x\|^8\|\eta_{t-1}\|^4\right),
\end{aligned}
\]
and the additive case is bounded by \(C_Q\mathbb E\|x\|^4\). Thus the contribution of \(A_t^*\) to \(\mathcal L_n(\delta)\) is at most \(C_D/(\delta^2n)\).

On the complementary event use the second-moment estimate from Lemma~\ref{lem:second}, valid in either gradient model:
\[
\mathbb E[\|D_t\|^2\mid\mathcal F_{t-1}]\le C(1+\|\eta_{t-1}\|^2).
\]
Dropping the tail indicator only on this complementary event gives
\[
\begin{aligned}
\mathbb E\mathcal L_n(\delta)
&\le\frac{C_D}{\delta^2n}
+\frac Cn\sum_{t=1}^n\left\{\mathbb P((A_t^*)^c)
+\mathbb E[\|\eta_{t-1}\|^2\mathbf1_{(A_t^*)^c}]\right\}\\
&\le\frac{C_D}{\delta^2n}+\frac{2C}{n}\sum_{t=1}^n v_{t-1}
=O(n^{-1})+O(n^{-\kappa})\to0.
\end{aligned}
\]
Here \(\mathbb P(\|\eta_{t-1}\|>1)\le v_{t-1}\). Since \(\mathcal L_n(\delta)\ge0\), Markov's inequality proves conditional Lindeberg in probability.

For any fixed \(c\in\mathbb R^d\), apply the scalar martingale CLT to the array \(X_{n,t}=c^\top D_t/\sqrt n\), \(1\le t\le n\), with filtration \(\mathcal F_t\). Its conditional means are zero and
\[
\sum_{t=1}^n\mathbb E[X_{n,t}^2\mid\mathcal F_{t-1}]
=c^\top\left(\frac1n\sum_{t=1}^nC_t\right)c\to_p c^\top\Sigma_Gc.
\]
For \(c\ne0\), its conditional Lindeberg sum at threshold \(\delta\) is bounded by \(\|c\|^2\mathcal L_n(\delta/\|c\|)\), hence tends to zero in probability. For positive variance, division of \(X_{n,t}\) by \((c^\top\Sigma_Gc)^{1/2}\) matches the unit-variance formulation of~\citet[Theorem~2.2, p.~516]{Dvoretzky1972}. The opening of Section~4 (p.~523) allows increasing sigma-fields containing those generated by the row variables, so the filtration \(\mathcal F_t\) is admissible. This martingale CLT gives \(\sum_tX_{n,t}\to_dN(0,c^\top\Sigma_Gc)\) when this variance is positive. If it is zero, the \(L^1\) covariance convergence and martingale orthogonality give \(\mathbb E(\sum_tX_{n,t})^2\to0\), so the same conclusion holds with a degenerate normal limit. Cram\'er--Wold therefore yields
\[
\frac1{\sqrt n}\sum_{t=1}^nD_t\to_dN(0,\Sigma_G).
\]
Lemma~\ref{lem:lin} and Slutsky's lemma now give
\(\sqrt n\,a^\top(\bar w_n-w^*)\to_dN(0,V_G)\), with
\(V_G=a^\top H^{-1}\Sigma_GH^{-1}a\).
Under S-Hom, \(\Sigma_0=\sigma^2H\), yielding \(V_G=(1+\epsilon_o)V_0\) or \(V_G=V_0+\epsilon_oa^\top H^{-1}a\), respectively.
\par

\paragraph{Remainder bound}
With
\[
R_n:=H_q^{-1}(B_n+J_n-R_{H,n}),
\]
the preceding bounds give
\[
R_n=O_p\!\left(n^{(\kappa-1)/2}\right).
\]
The bounds for $B_n$ and $J_n$ hold in $L^1$,
whereas the bound for $R_{H,n}$ holds in $L^2$.
The constants may depend on the model and the
step-size parameters.
The bounds describe the asymptotic remainder order. Appendix~\ref{sec:integrated-remainders} examines its finite-sample components.

\section{Proof of Theorem~\ref{thm:T2}}
\label{sec:supp-T2}

\subsection{Part (i): multiplicative covariate quantisation}
Under $H_0$,
\[
\frac{c_0}{1+\epsilon_d}
=\frac{a^\top w^*}{1+\epsilon_d}
=a^\top w^{(q)*}.
\]
The numerator of $T_n^M$ is therefore
$\sqrt n\,a^\top(\hat w_n-w^{(q)*})$ on Track~C
and $\sqrt n\,a^\top(\bar w_n-w^{(q)*})$ on Track~S.
Theorem~\ref{thm:T1}(i)--(ii) gives the limit
$N(0,V_{\mathrm{path}})$.
On Track~S, the path variance may be estimated using
either the same-data OLS residuals or the PR residuals.
In both cases, consistency follows from the residual
perturbation bound in Appendix~\ref{sec:supp-T1-OLS} and the corresponding
root-$n$ consistency.
Thus
$\hat V_n^{\mathrm{path}}\to_p V_{\mathrm{path}}>0$.
Slutsky's lemma and the continuity of the normal
distribution give the stated asymptotic level.

The plug-in form on the original coefficient scale equals $T_n^M$
because its numerator and denominator are both
$(1+\epsilon_d)$ times their counterparts in $T_n^M$.
When $c_0=0$, the statistic without centring correction
is $T_n^M$ itself.

\subsection{Part (ii): residual quantisation}

\(\mathrm{Bias}^{(q)}=0\) and Theorem~\ref{thm:T1}(iii) give the numerator limit \(N(0,V_G)\). 
Under S-Hom, raw-data OLS is consistent: $\hat w_n-w^*=\hat H_n^{-1}n^{-1}\sum_i x_i\xi_i=o_p(1)$. With $\delta=\hat w_n-w^*$, its residual mean square is $n^{-1}\sum_i\xi_i^2-2\delta^\top n^{-1}\sum_i x_i\xi_i+\delta^\top\hat H_n\delta\to_p\sigma^2$ by the LLN and finite second moments. The calculation uses raw-data OLS residuals. Thus $\hat\sigma^2\to_p\sigma^2$ and $\hat H_n\to_p H$, so \((1+\epsilon_o)\hat\sigma^2a^\top\hat H_n^{-1}a\to_p(1+\epsilon_o)V_0\) and \((\hat\sigma^2+\epsilon_o)a^\top\hat H_n^{-1}a\to_pV_0+\epsilon_oa^\top H^{-1}a\).

\subsection{Part (iii): additive covariate quantisation, oracle benchmark}
Let
\[
G:=I+\epsilon_dH^{-1}=H^{-1}H^{(q)}.
\]
Then $Gw^{(q)*}=w^*$.
Under $H_0$, the oracle numerator is
$\sqrt n\,a^\top G(\hat w_n-w^{(q)*})$ on Track~C
and $\sqrt n\,a^\top G(\bar w_n-w^{(q)*})$ on Track~S.
By Theorem~\ref{thm:T1} and
$G(H^{(q)})^{-1}=H^{-1}$, both have limit
\[
N\!\left(0,a^\top H^{-1}\Sigma^{(q)}H^{-1}a\right)
=N(0,V_{\mathrm{corr}}).
\]

For $L_n\to_p H^{-1}$, the variance estimator
\[
(L_na)^\top S_n(\hat w_n)(L_na)
\]
converges to $V_{\mathrm{corr}}$, here $\hat w_n$
denotes OLS on the same data.
This inverse estimator $L_n$ is distinct from the
feasible correction matrix
$G_n=I+\epsilon_dT_\tau(\hat H)$.
Since $V_{\mathrm{corr}}>0$, Slutsky's lemma gives
$T_n^{\mathrm O}\to_d N(0,1)$ and the stated
asymptotic level.

\subsection{Part (iv): additive covariate quantisation, feasible OLS}
\label{sec:supp-T2-FC}

Throughout this subsection the additive data conditions (A1)--(A3), (A6), and $\Vfeas>0$ hold,
 \(\epsilon:=\epsilon_d\), \(D:=zz^\top-H^{(q)}\), and \(\psi(\theta):=z(y-z^\top\theta)+\epsilon\theta\), \(\psi:=\psi(w^*)=zr+\epsilon w^*\).

\emph{Step 0 (integrability).} \(\mathbb{E}\|z\|^2<\infty\), \(\mathbb{E}\|u\|^2=\epsilon d\), \(\mathbb{E}y^2<\infty\). From \(r^2\le2y^2+2\|z\|^2\|w^*\|^2\) and Cauchy--Schwarz, \(\mathbb{E}[r^2\|z\|^2]<\infty\) and \(\mathbb{E}[|r|\|z\|^3]<\infty\). Hence \(\mathbb{E}\|\psi\|^2<\infty\), \(\mathbb{E}\|D\|^2<\infty\), and all population matrices below are finite.

\emph{Step 1 (exact identity on \(E_n\)).} On \(E_n\), every eigenvalue of \(\hat H\) exceeds \(\tau\lambda_{\max}(\hat H)\), so \(T_\tau(\hat H)=\hat H^{-1}\). Also \(\hat H_n=\hat H+\epsilon I\succ0\). Since \(I+\epsilon\hat H^{-1}=\hat H^{-1}\hat H_n\),
\[
\wfeas=(I+\epsilon\hat H^{-1})\hat H_n^{-1}\hat m_n=\hat H^{-1}\hat m_n .
\]
For any \(\theta\), \(n^{-1}\sum_i\psi_i(\theta)=\hat m_n-\hat H\theta\), which vanishes at \(\theta=\wfeas\).

\emph{Step 2 (\(\mathbb{P}(E_n)\to1\)).} \(\hat H\to_pH\) entrywise by the law of large numbers. Let \(c:=\lambda_{\min}(H)-\tau\lambda_{\max}(H)>0\) and \(\eta:=c/\{2(1+\tau)\}\). On \(\{\|\hat H-H\|\le\eta\}\), Weyl's inequality gives \(\lambda_{\min}(\hat H)-\tau\lambda_{\max}(\hat H)\ge c-(1+\tau)\eta=c/2>0\), so this event is contained in \(E_n\). For random vectors defined everywhere by finite measurable completions when necessary, agreement on $E_n$ implies $n^k(X_n-Y_n)\to_p0$ for every fixed $k$: for any $\delta>0$, $\mathbb P(n^k\|X_n-Y_n\|>\delta)\le\mathbb P(E_n^c)\to0$. 
Consequently, identities on $E_n$ yield convergence in probability and in distribution after finite measurable completion on $E_n^c$.

\emph{Step 3 (centring and covariance).} The residual \(r=y-z^\top w^*\) is evaluated at the original target, whereas \(\xi^{(q)}=y-z^\top\wq\) is evaluated at the quantised OLS target. By S-AddMom,
\[
\mathbb E[zr]=\mathbb E[zy]-H^{(q)}w^*
=Hw^*-(H+\epsilon I)w^*=-\epsilon w^*.
\]
Consequently \(\psi=zr+\epsilon w^*=zr-\mathbb E[zr]\) is centred. Its covariance is
\begin{equation}\label{eq:feas-score}
\begin{aligned}
\Ofeas&=\mathbb E[\psi\psi^\top]=\operatorname{Var}(zr)\\
&=\mathbb E[r^2zz^\top]-\mathbb E[zr]\mathbb E[zr]^\top
=\Sigma_r-\epsilon^2w^*w^{*\top}.
\end{aligned}
\end{equation}
Thus the negative rank-one term is the usual centring term in a covariance, and \(\Ofeas\) is positive semidefinite.

\emph{Step 4 (influence function and limit).} Step 1 gives, on \(E_n\),
\[
\begin{gathered}
0=\frac1n\sum_i\psi_i(\wfeas)
 =\frac1n\sum_i\psi_i(w^*)-\hat H(\wfeas-w^*),\\[3pt]
\wfeas-w^*=\hat H^{-1}\bar\psi_n,
\qquad
\bar\psi_n=\frac1n\sum_i\psi_i(w^*).
\end{gathered}
\]
The score average can be written as
\[
\begin{aligned}
\bar\psi_n
&=\hat m_n-(\hat H_n-\epsilon I)w^*\\
&=(\hat m_n-Hw^*)-(\hat H_n-H^{(q)})w^*.
\end{aligned}
\]
At the observation level this is
\[
\psi_i=(z_iy_i-Hw^*)-(z_iz_i^\top-H^{(q)})w^*.
\]
The two centred fluctuations are both of order \(n^{-1/2}\) in their sample averages: Step 0 supplies finite second moments for \(zy\) and \(zz^\top\). They share the same observations, so their cross-covariance must be retained. The influence function \(H^{-1}\psi\) includes the Gram fluctuation \(-(zz^\top-H^{(q)})w^*\).

By Steps 0 and 3, the i.i.d. scores have mean zero and finite covariance \(\Ofeas\). Hence
\(\sqrt n\,\bar\psi_n\to_dN(0,\Ofeas)\) by the Lindeberg--L\'evy theorem. Step 2 and continuous mapping give \(\hat H^{-1}\to_pH^{-1}\) on events with probability tending to one. Since \(\sqrt n\,\bar\psi_n=O_p(1)\),
\[
(\hat H^{-1}-H^{-1})\sqrt n\,\bar\psi_n=o_p(1).
\]
Using the exact identity on \(E_n\) and \(\mathbb P(E_n)\to1\),
\[
\sqrt n(\wfeas-w^*)
=H^{-1}\frac1{\sqrt n}\sum_{i=1}^n\psi_i+o_p(1)
\to_dN(0,H^{-1}\Ofeas H^{-1}).
\]
Projection onto \(a\) gives the variance \(\Vfeas\), and the same representation implies \(\wfeas-w^*=O_p(n^{-1/2})\). This differs from the oracle influence function \(H^{-1}z\xi^{(q)}\), whose covariance yields \(\Vcorr\).

\emph{Step 5 (studentiser).} On $E_n$, define
\[
\hat r_i:=y_i-z_i^\top\hat w_n^{\mathrm{feas}},
\qquad
\hat\psi_i:=z_i\hat r_i
+\epsilon\hat w_n^{\mathrm{feas}}.
\]
The fitted moment equation yields
\[
\frac1n\sum_i z_i\hat r_i=\hat m_n-\hat H_n\wfeas=-\epsilon\wfeas,
\qquad \frac1n\sum_i\hat\psi_i=0.
\]
Expanding the empirical score covariance gives
\[
\begin{aligned}
\hat\Omega^{\mathrm{feas}}_n
&=S_n(\wfeas)
+\epsilon\left(\frac1n\sum_i z_i\hat r_i\right)\wfeas{}^\top\\
&\quad+\epsilon\wfeas\left(\frac1n\sum_i z_i\hat r_i\right)^\top
+\epsilon^2\wfeas\wfeas{}^\top\\
&=S_n(\wfeas)-\epsilon^2\wfeas\wfeas{}^\top.
\end{aligned}
\]
Since
$\hat\Omega_n^{\mathrm{feas}}
=n^{-1}\sum_i\hat\psi_i\hat\psi_i^\top$,
it is positive semidefinite. To establish its limit, let \(\delta_n=\wfeas-w^*\). The identity \(\hat r_i=r_i-z_i^\top\delta_n\) gives
\[
\|S_n(\wfeas)-S_n(w^*)\|_{\mathrm{op}}
\le 2\|\delta_n\|\frac1n\sum_i|r_i|\|z_i\|^3
+\|\delta_n\|^2\frac1n\sum_i\|z_i\|^4
=o_p(1).
\]
Step 0 and the law of large numbers make the two averages \(O_p(1)\), and Step 4 gives \(\delta_n=O_p(n^{-1/2})\). Also \(S_n(w^*)\to_p\Sigma_r\) and \(\wfeas\to_pw^*\). The sample identity on \(E_n\), whose probability tends to one, therefore yields
\(\hat\Omega^{\mathrm{feas}}_n\to_p\Sigma_r-\epsilon^2w^*w^{*\top}=\Ofeas\).
Finally \(T_\tau(\hat H)a\to_pH^{-1}a\), so continuous mapping gives
\[
\hat V^{\mathrm{feas}}_n\to_p
 a^\top H^{-1}\Ofeas H^{-1}a=\Vfeas.
\]
\par

\emph{Step 6 (level).} Under \(H_0\), Steps 4--5, \(\Vfeas>0\), Slutsky's lemma, and the portmanteau lemma give \(T_n^{\mathrm{FC}}\to_dN(0,1)\) and \(\mathbb{P}(|T_n^{\mathrm{FC}}|>z_{1-\alpha/2})\to\alpha\).

\subsection{Part (v): additive covariate quantisation, feasible averaged SGD}

Write $\epsilon=\epsilon_d$ and let $\hat w_n$ denote OLS on exactly the same $z_t,y_t$ as the PR recursion, and $G_n=I+\epsilon T_\tau(\hat H)$. The exact OLS equation gives
\[
\sqrt n(\hat w_n-\wq)=\hat H_n^{-1}\frac1{\sqrt n}\sum_{t=1}^nz_t\xi^{(q)}_t
=H_q^{-1}\frac1{\sqrt n}\sum_{t=1}^nz_t\xi^{(q)}_t+o_p(1).
\]
The final equality uses the LLN, $H_q\succ0$, and the finite covariance of the summands. Lemma~\ref{lem:lin} gives precisely the same sum for $\sqrt n(\bar w_n-\wq)$. Subtracting these common-sample expansions yields
\begin{equation}\label{eq:paired-equivalence}
\sqrt n(\bar w_n-\hat w_n)=o_p(1).
\end{equation}
By S-Trunc and Step~2 of Appendix~\ref{sec:supp-T2-FC}, $\mathbb P(E_n)\to1$ and $T_\tau(\hat H)\to_pH^{-1}$. Hence $G_n=O_p(1)$. {On the common domain where the empirical OLS inverse exists, the definitions give the exact identity}
\[
\bar w_n^{\mathrm{feas}}-\wfeas=G_n(\bar w_n-\hat w_n),\qquad
\sqrt n(\bar w_n^{\mathrm{feas}}-\wfeas)=o_p(1).
\]
The product of $G_n=O_p(1)$ and the root-$n$ estimator difference is $o_p(1)$. Combining this result with Appendix~\ref{sec:supp-T2-FC}, Step~4 yields
\[
\sqrt n(\bar w_n^{\mathrm{feas}}-w^*)=H^{-1}\frac1{\sqrt n}\sum_{t=1}^n\psi_t+o_p(1).
\]
Thus the corrected PR estimator has influence function
$H^{-1}\psi$ and asymptotic covariance
$H^{-1}\Omega_{\mathrm{feas}}H^{-1}$.
The Gram-estimation contribution is contained in
$\psi$.
The numerator limit and Slutsky's lemma give
$T_n^{\mathrm{FS}}\to_d N(0,1)$.

\par

\section{Proof of Proposition~\ref{prop:N}}
\label{sec:supp-N}

\paragraph{Part (i)}
For either covariate quantisation model, write on Track~C
\[
\sqrt n(a^\top\hat w_n-c_0)
=
\sqrt n\,a^\top(\hat w_n-w^{(q)*})
+\sqrt n(a^\top w^{(q)*}-c_0).
\]
The same decomposition holds on Track~S with
$\hat w_n$ replaced by $\bar w_n$.
By Theorem~\ref{thm:T1}, the first term is $O_p(1)$.
If $a^\top w^{(q)*}\ne c_0$, the absolute value
of the second term diverges.
Division by a studentiser converging to a finite positive constant gives $|T_n^{\mathrm{AU}}|\to_p\infty$ in the additive case and $|T_n^{\mathrm{MU}}|\to_p\infty$ in the multiplicative case, with rejection probability tending to one. Under the multiplicative model and $H_0$,
\[
a^\top w^{(q)*}-c_0=-\frac{\epsilon_dc_0}{1+\epsilon_d},
\]
which is nonzero for fixed $\epsilon_d>0$ and $c_0\ne0$.

\paragraph{Part (ii)}
Under the assumptions of Proposition~\ref{prop:N},
Theorem~\ref{thm:T1}(iii) gives the numerator variance
\[
V_G=
\begin{cases}
(1+\epsilon_o)V_0,
& \text{multiplicative},\\[2pt]
V_0+\epsilon_o a^\top H^{-1}a,
& \text{additive}.
\end{cases}
\]
If $V_0>0$ and $\hat V_0\to_p V_0$, studentising
by $\hat V_0^{1/2}$ gives the limits
\[
\begin{cases}
N(0,1+\epsilon_o),
& \text{multiplicative},\\[2pt]
N\!\left(0,1+
\dfrac{\epsilon_o a^\top H^{-1}a}{V_0}\right),
& \text{additive}.
\end{cases}
\]
Under (A5),
$V_0=\sigma^2a^\top H^{-1}a$, so the additive
variance ratio is $1+\epsilon_o/\sigma^2$.
Both limiting rejection probabilities exceed
$\alpha$ when $\epsilon_o>0$.

These variance calculations use projection orthogonality $\mathbb E[x\xi]=0$ and conditional centring of $e_t$.
Under (A5), $V_0>0$ is equivalent to $\sigma^2>0$
because $a\ne0$ and $H\succ0$.
The omitted-variance standardisation has a positive limiting denominator when $V_0>0$.
For the studentisers under condition (A5), the
omitted-variance statistic equals the correct
statistic multiplied by $\sqrt{1+\epsilon_o}$
in the multiplicative case and by
$\sqrt{1+\epsilon_o/\hat\sigma^2}$
in the additive case, provided $\hat\sigma^2>0$.

\paragraph{Part (iii)}
Write $\epsilon=\epsilon_d$,
$D=zz^\top-H^{(q)}$,
$b=(H^{(q)})^{-1}w^*$, and
$\psi=zr+\epsilon w^*$.
Since
$\xi^{(q)}=r+\epsilon z^\top b$
and $H^{(q)}b=w^*$,
\[
z\xi^{(q)}-\epsilon Db=zr+\epsilon z(z^\top b)-\epsilon zz^\top b+\epsilon H^{(q)}b=zr+\epsilon w^*=\psi .
\]
Since \(\mathbb{E}[z\xi^{(q)}]=0\) and \(\mathbb{E}[Db]=0\), expanding \(\psi\psi^\top\) gives \(\Ofeas=\Sigma^{(q)}-\epsilon(C+C^\top)+\epsilon^2K\) with \(C=\mathbb{E}[\xi^{(q)}\,z\,b^\top D]\) and \(K=\mathbb{E}[Dbb^\top D]\). Hence
\[
\Vfeas=\Vcorr+a^\top H^{-1}\bigl\{\epsilon^2\,\mathbb{E}[Dbb^\top D]-\epsilon(C+C^\top)\bigr\}H^{-1}a.
\]
The first term \(a^\top H^{-1}z\xi^{(q)}\) is the oracle influence and \(-\epsilon a^\top H^{-1}Db\) is the Gram-estimation channel.

\emph{Limit.}
The residual perturbation argument in Appendix~\ref{sec:supp-T1-OLS}
gives $S_n(\hat w_n)\to_p\Sigma^{(q)}$.
Together with $T_\tau(\hat H)\to_p H^{-1}$,
this yields
$\hat V_n^{\mathrm{corr}}\to_p V_{\mathrm{corr}}$.
By Step~4 of Appendix~\ref{sec:supp-T2-FC}, the numerator
has limit $N(0,V_{\mathrm{feas}})$.
Under $H_0$ and $V_{\mathrm{corr}}>0$,
Slutsky's lemma therefore gives
\[
T_n^{\mathrm{AXC}}
\to_d
N\!\left(0,
\frac{V_{\mathrm{feas}}}{V_{\mathrm{corr}}}\right).
\]
Its limiting rejection probability is
\[
2\left\{
1-\Phi\!\left(
z_{1-\alpha/2}
\sqrt{\frac{V_{\mathrm{corr}}}{V_{\mathrm{feas}}}}
\right)
\right\}.
\]

\emph{Track S.}
Equation~\eqref{eq:paired-equivalence} and $G_n=O_p(1)$ give
\[
\sqrt n\,a^\top
(\bar w_n^{\mathrm{feas}}
-\hat w_n^{\mathrm{feas}})
=o_p(1).
\]
The two statistics use the same OLS-based studentiser on the root-$n$ scale, which converges to
$V_{\mathrm{corr}}^{1/2}>0$.
Hence
\[
T_n^{\mathrm{AXS}}
-T_n^{\mathrm{AXC}}=o_p(1),
\]
and
\[
T_n^{\mathrm{AXS}}
\to_d
N\!\left(0,
\frac{V_{\mathrm{feas}}}{V_{\mathrm{corr}}}\right)
\]
under the additive data conditions (A1)--(A4), (A6), $\Vfeas>0$, and $\Vcorr>0$.

For either track, the limiting rejection probability
exceeds $\alpha$ if and only if
$V_{\mathrm{feas}}>V_{\mathrm{corr}}$.
The following Gaussian example and non-Gaussian counterexample give both possible strict orderings.

\emph{Gaussian example.} Let \(x\sim N(0,H)\), \(u\sim N(0,\epsilon I)\), \(\xi\sim N(0,\sigma^2)\) be independent and \(y=x^\top w^*+\xi\). Write \(w=w^*\). Then \(r=\xi-u^\top w\), and Isserlis' theorem gives
\[
\Sigma_r=(\sigma^2+\epsilon\|w\|^2)H^{(q)}+2\epsilon^2ww^\top,\qquad \Ofeas=(\sigma^2+\epsilon\|w\|^2)H^{(q)}+\epsilon^2ww^\top .
\]
The pair \((z,\xi^{(q)})\) is jointly Gaussian with \(\mathbb{E}[z\xi^{(q)}]=0\), so \(z\) and \(\xi^{(q)}\) are independent and \(\Sigma^{(q)}=\mathbb{E}[\bigl(\xi^{(q)}\bigr)^2]H^{(q)}\) with \(\mathbb{E}\bigl(\xi^{(q)}\bigr)^2=\sigma^2+\epsilon\|w\|^2-\epsilon^2w^\top(H^{(q)})^{-1}w\). Therefore
\[
\Ofeas-\Sigma^{(q)}=\epsilon^2\bigl\{(w^\top(H^{(q)})^{-1}w)H^{(q)}+ww^\top\bigr\}\succeq0,
\]
and \(\Vfeas-\Vcorr\ge\epsilon^2(w^\top(H^{(q)})^{-1}w)\,a^\top H^{-1}H^{(q)}H^{-1}a>0\) for \(\epsilon>0\), \(w\neq0\), \(a\neq0\). At \(\epsilon=0\), \(\Ofeas=\Sigma^{(q)}\) and \(\Vfeas=\Vcorr\). For the simulation design of Section~\ref{sec:design} (\(d=10\), \(\lambda_j=j^{-2}\), \(\sigma^2=1\), \(w=\mathbf 1\), \(a=(e_1-e_2)/\sqrt2\)), 
the exact Gaussian ratios $\Vfeas/\Vcorr$ are $1.000360$, $1.007073$, $1.022468$, and $1.216451$ at $\epsilon_d=0.001,0.005,0.01,0.05$. At $\epsilon_d=0.05$, direct linear algebra gives $\Vfeas=4.39875$ and $\Vcorr=3.616053$. These give the analytic limiting rejection probability $7.5559\%$ for $T_n^{\mathrm{AXC}}$ and $T_n^{\mathrm{AXS}}$ at $\alpha=0.05$. Figure~\ref{fig:size} includes this limit as a reference line. 

\paragraph{A non-Gaussian counterexample}
An additive kernel can yield $V_{\mathrm{feas}}<V_{\mathrm{corr}}$.
Let $d=1$, $x\in\{-1,1\}$ be equiprobable, $y=x$, $w^*=H=1$, and $\epsilon_d=1$. Take a fresh auxiliary variable $v$ independent of $x$, with $\mathbb P(v=1/2)=4/5$ and $\mathbb P(v=-2)=1/5$, and put $u=\operatorname{sgn}(x)v$, $z=x+u$. Define $\operatorname{sgn}(0)=1$ to extend the kernel to all real inputs. Then $\mathbb E[u\mid x]=0$ and $\mathbb E[u^2\mid x]=1$ for every input, so this is an additive kernel. All moments are finite and S-Trunc holds for every $\tau<1$. Here $H_q=2$, $w^{(q)*}=1/2$. Conditional on the two values of $v$, the oracle score $z\xi^{(q)}$ equals $3/8,-3/2$ and the feasible score $\psi=z(y-z)+1$ equals $1/4,-1$, respectively. Both scores are centred, and direct weighted squares give
\[
 V_{\rm corr}=\frac45\left(\frac38\right)^2+\frac15\left(\frac32\right)^2
 =\frac9{16},\qquad
 V_{\rm feas}=\frac45\left(\frac14\right)^2+\frac15=\frac14.
\]
Thus $T_n^{\mathrm{AXC}}$ and, under (A4), $T_n^{\mathrm{AXS}}$ have limiting variance $4/9$, and are conservative. In the independent Gaussian model, $\Omega_{\rm feas}=\Sigma^{(q)}$ at $w^*=0$, so the two variances coincide. The inequality $\Vfeas>\Vcorr$ is strict when $\epsilon_d>0$ and $w^*\ne0$.

\paragraph{Part (iv)}
The identity
$T_n^{\mathrm{MX}}=(1+\epsilon_d)T_n^M$
and Theorem~\ref{thm:T2}(i) give
\[
T_n^{\mathrm{MX}}
\to_d N\!\left(0,(1+\epsilon_d)^2\right).
\]
Hence the limiting rejection probability is
\[
2\left\{
1-\Phi\!\left(
\frac{z_{1-\alpha/2}}{1+\epsilon_d}
\right)
\right\},
\]
which exceeds $\alpha$ when $\epsilon_d>0$.

\section{Local power}
\label{sec:supp-T3}

\subsection{Local alternatives and power limits}\label{sec:power}
To examine alternatives approaching the null, we now allow the regression coefficient to vary with sample size while keeping the covariate, noise, and quantisation laws fixed. This separates a local change in the inferential target from a change in the observation mechanism.
\begin{definition}[Local array]
\label{def:locarr}
For each \(n\), row \(n\) consists of \(n\) i.i.d.\ copies of \((x,\xi,U)\sim P\), where \(P\), the quantisation kernel \(z=q(x,U)\), and \(\epsilon\) do not depend on \(n\), \(\mathbb{E}[x\xi]=0\), \(\mathbb{E}[q(x,U)\mid x,\xi]=x\), \(\mathbb{E}\|z\|^4<\infty\), and \(\mathbb{E}\xi^4<\infty\). The response is \(y_{n,i}=x_{n,i}^\top w^*_n+\xi_{n,i}\) with deterministic \(w^*_n\to w^*_0\), \(a^\top w^*_0=c_0\), and \(\sqrt n\,(a^\top w^*_n-c_0)=\nu\) for a fixed \(\nu\in\mathbb{R}\).
\end{definition}

Only \(w^*_n\) varies along the array. In particular the laws of \(\hat H_n\) and of the truncation event \(E_n\) of Section~\ref{sec:statistics} do not depend on \(w^*_n\) at a given \(n\).
Let \(\beta(\mu)=\Phi(\mu-z_{1-\alpha/2})+\Phi(-\mu-z_{1-\alpha/2})\) denote the rejection probability of a two-sided normal test with mean shift \(\mu\). This function is even, nondecreasing in \(|\mu|\), and Lipschitz with constant \(C_\alpha\le(2\pi)^{-1/2}\). In the theorem below, all variance targets are evaluated at \(w_0^*\): use \(W=V_M=(1+\epsilon_d)^2\Vpath\) for \(T_n^M\), \(W=\Vcorr\) for the oracle, \(W=\Vfeas\) for the feasible additive OLS statistic, and \(W=V_0\) for full precision.
\begin{theorem}[Local power]
\label{thm:T3}
Consider the local array of Definition~\ref{def:locarr}, the data model of the relevant part, and \(W>0\).
\begin{enumerate}
\item[(i)] \emph{Track C.} {For \(T_n^M\), \(T_n^{\mathrm O}\) with the specified oracle studentiser $L_n=H^{-1}$, \(T_n^{\mathrm{FC}}\) (under condition (A6)), and the full-precision OLS test,} \(T_n\to_dN(\nu/\sqrt W,1)\) and the rejection probability tends to \(\beta(\nu/\sqrt W)\).
\item[{(ii)}] \begingroup
\emph{Power loss.} For $V_0>0$, with $\mu_0=\nu/\sqrt{V_0}$\endgroup and \(\mu_q=\nu/\sqrt W\), \(|\beta(\mu_0)-\beta(\mu_q)|\le U_{\mathrm{abs}}:=C_\alpha|\nu|\,|V_0^{-1/2}-W^{-1/2}|\). If \(W\ge V_0\), then \(0\le\beta(\mu_0)-\beta(\mu_q)\le U_+:=\tfrac12C_\alpha|\nu|V_0^{-3/2}(W-V_0)\). \begingroup
For the established data-channel comparisons, $W\ge V_0$ if $\mathbb E[\xi\mid x]=0$ and quantiser randomness is conditionally independent of $\xi$ given $x$.
\par\endgroup
\end{enumerate}
\end{theorem}
The proof below uses the fixed-law polynomial form of the scores to establish the triangular-array limit and consistency of the studentisers.

\begin{remark}[Interpretation of local power]\label{rem:local-scope}
Local power is compared on the original coefficient scale, using \(V_M\) for multiplicative quantisation. For a family of data kernels satisfying \(\mathbb E\|q_\epsilon(x,U)-x\|^4\to0\) with the law of \((x,\xi)\) fixed, the variances \(V_M,\Vcorr,\Vfeas\) converge to \(V_0\) as \(\epsilon\to0\). This describes recovery of full-precision asymptotic power in the iterated limit, first \(n\to\infty\) and then \(\epsilon\to0\). Table~\ref{tab:eps} collects the level and power conclusions.
\end{remark}

\subsection{Part (i): Track C}
\label{sec:supp-T3-C}

Let \(M:=(H^{(q)})^{-1}H\), \(\rho:=x-M^\top z\), \(u:=z-x\). Along the array, \(\wq_n=Mw^*_n\) and the residuals are affine in \(w^*_n\) with coefficients of fixed law: \(\xi^{(q)}_n=\xi+\rho^\top w^*_n\) with \(\mathbb{E}[z\rho^\top]=0\), and, in the additive model, \(r_n=\xi-u^\top w^*_n\) with feasible score \(\psi_n=z\xi+(\epsilon I-zu^\top)w^*_n\), \(\mathbb{E}\psi_n=0\).

\emph{(a) Variance continuity.} \(\Sigma^{(q)}(w)=\mathbb{E}[zz^\top(\xi+\rho^\top w)^2]\) and \(\Ofeas(w)=\operatorname{Var}(z\xi+(\epsilon I-zu^\top)w)\) are matrix polynomials of degree at most two in \(w\) with finite coefficients, so every target converges to its value at \(w^*_0\) and is eventually positive if the limit is.

\emph{(b) Array CLT.}
Let $B:=\sup_n\|w_n^*\|<\infty$.
The score vectors satisfy
\[
\|z\xi^{(q)}_n\|
\le
\|z\|\bigl(|\xi|+B\|\rho\|\bigr),
\]
and, in the additive feasible case,
\[
\|\psi_n\|
\le
\|z\||\xi|+B\bigl(\epsilon+\|z\|\|u\|\bigr).
\]
These envelopes do not depend on $n$ and are
square-integrable under the stated moment conditions.
The row-wise score vectors are centred.
The Lindeberg--Feller theorem therefore gives,
for every fixed $c\in\mathbb R^d$,
\[
\frac1{\sqrt n}\sum_{i=1}^n
c^\top z_i\xi^{(q)}_{n,i}
\to_d
N\!\left(0,c^\top\Sigma^{(q)}(w_0^*)c\right),
\]
and
\[
\frac1{\sqrt n}\sum_{i=1}^n
c^\top\psi_{n,i}
\to_d
N\!\left(
0,c^\top\Omega_{\mathrm{feas}}(w_0^*)c
\right).
\]

\emph{(c) Gram and truncation.} \(\hat H_n\) and \(E_n\) depend on \((z_1,\ldots,z_n)\) only, at each \(n\) their law is free of \(w^*_n\), \(\hat H_n\to_pH^{(q)}\), and \(\mathbb{P}(E_n)\to1\) under S-Trunc\((\tau)\) as in Step~2 of Appendix~\ref{sec:supp-T2-FC}.

\emph{(d) Linearisations.} \(\sqrt n(\hat w_n-\wq_n)=\hat H_n^{-1}n^{-1/2}\sum_iz_i\xi^{(q)}_{n,i}\), and on \(E_n\), \(\sqrt n(\wfeas-w^*_n)=\hat H^{-1}n^{-1/2}\sum_i\psi_{n,i}\).

\emph{(e) Studentisers.} We establish studentiser consistency through fixed-law coefficient averages. Here $\mathbb E\|x\|^4\le\mathbb E\|z\|^4$ by conditional Jensen and $\mathbb E\|u\|^4<\infty$ since $u=z-x$. The finite-dimensional coefficient matrices of $S_n(\theta)$ are empirical averages of $y_{n,i}^2z_iz_i^\top$, $y_{n,i}z_i^{\otimes3}$, and $z_i^{\otimes4}$. Write $y_{n,i}=x_i^\top w_n^*+\xi_i$ and expand these coefficients in the deterministic bounded vector $w_n^*$. Every resulting fixed-law coefficient is integrable by fourth moments and H\"older. Its sample average converges by the ordinary LLN. Since there are finitely many coefficients at fixed $d$, the changing-law meat matrices converge to their targets at $w_0^*$. The score CLTs in (b), the Gram convergence in (c),
and the exact identities in (d) give
\[
\hat w_n-w_n^{(q)*}=O_p(n^{-1/2}),
\qquad
\hat w_n^{\mathrm{feas}}-w_n^*
=O_p(n^{-1/2}).
\]
The same coefficient bounds imply that replacing
the row-specific targets by the fitted estimators
changes the empirical score covariance matrices
by $o_p(1)$.
Together with the variance continuity in (a), this
establishes the studentiser consistency required
for the Track~C local-power results.

\emph{Oracle studentiser along the array.}
For \TestO{}, Theorem~\ref{thm:T3}(i) specifies $L_n=H^{-1}$.
Its denominator is therefore consistent by the
preceding score-covariance argument.
Pointwise and local-array behaviour of $L_n$ can differ, as the following example illustrates. Let $d=1$, $x\equiv1$, $c_0=w_0^*=1$, with independent equiprobable $\xi\in\{-1,1\}$ and $u\in\{-1/2,1/2\}$. Then $H=1$, $\epsilon_d=1/4$, $H_q=5/4$, and $V_0=1$. At $w_0^*=1$ the centred oracle score is $z\xi+z(1-z/(5/4))$, whose variance is $\Vcorr=5/4+9/100=67/50>0$. Consider $w_n^*=1+n^{-1/2}$, so $\nu=1$, and the otherwise admissible inverse estimator $L_n=1+\mathbf1\{y_1-1-n^{-1/2}\in\{-1,1\}\}$. At every fixed $w^*$ its indicator can be nonzero at only finitely many $n$, so it is eventually exactly $H^{-1}=1$. On this array it is always $2$. Along this array, the oracle statistic therefore converges to
\[
N\!\left(
\frac{1}{2\sqrt{V_{\mathrm{corr}}}},\frac14
\right),
\]
rather than
$N(1/\sqrt{V_{\mathrm{corr}}},1)$.
All fourth moments and the fixed-kernel array assumptions hold. Theorem~\ref{thm:T3} uses $L_n=H^{-1}$, whose value is constant along the array.

\emph{(f) Drift.} On the scale of \(a^\top w^*\), \(\sqrt n(a^\top w^*_n-c_0)=\nu\) for \TestFC{} and \TestO{}. For \TestM{}, \(\sqrt n(a^\top\wq_n-c_0/(1+\epsilon_d))=\nu/(1+\epsilon_d)\), which gives \(\nu/\sqrt{V_M}\) after scaling by \(\Vpath^{1/2}=V_M^{1/2}/(1+\epsilon_d)\).
Combining (a)--(f) with Slutsky's lemma gives
\[
T_n\to_d N(\nu/\sqrt W,1),
\]
The rejection probability therefore tends to
$\beta(\nu/\sqrt W)$.
The full-precision case follows by taking
$q(x,U)=x$.

\subsection{Part (ii): Power bounds}

\(\beta'(\mu)=\phi(\mu-z_{1-\alpha/2})-\phi(\mu+z_{1-\alpha/2})\), so \(|\beta'|\le(2\pi)^{-1/2}\) and \(|\beta(\mu_0)-\beta(\mu_q)|\le C_\alpha|\nu|\,|V_0^{-1/2}-W^{-1/2}|\). If \(W\ge V_0>0\), put \(s=\sqrt{V_0}\), \(t=\sqrt W\). Then \(t-s=(W-V_0)/(t+s)\le(W-V_0)/(2s)\) and \(s^{-1}-t^{-1}=(t-s)/(st)\le\tfrac12V_0^{-3/2}(W-V_0)\), which gives \(U_+\). Monotonicity of \(\beta\) in \(|\mu|\) gives the lower bound \(0\).

\emph{When $W\ge V_0$.} Under $\mathbb E[\xi\mid x]=0$ and conditional independence of quantiser randomness and $\xi$ given $x$, write the data score as $x\xi+u\xi+A$, with $A=z(x^\top w_0^*-z^\top w_0^{(q)*})$ for the oracle/multiplicative score, or $A=(\epsilon I-zu^\top)w_0^*$ for the additive feasible score. 
Conditional unbiasedness of the data quantiser gives
\[
\mathbb E[x\xi(u\xi)^\top]=0.
\]
The conditions $\mathbb E[\xi\mid x]=0$ and
conditional independence of the quantiser randomness
and $\xi$ given $x$ give
\[
\mathbb E[x\xi A^\top]=0.
\]
The whole remainder $u\xi+A$ has mean zero, so its covariance is positive semidefinite, proving $\Sigma^{(q)}-\Sigma_0\succeq0$ and $\Ofeas-\Sigma_0\succeq0$. Congruence by $H^{-1}$ gives $V_M,\Vcorr,\Vfeas\ge V_0$ on the original coefficient scale. These inequalities compare each corrected variance with $V_0$. The variance $\Vpath$ is expressed on the quantised target scale. The relative ordering of $\Vfeas$ and $\Vcorr$ depends on the distribution, as shown in Appendix~\ref{sec:supp-N}. The gradient-channel identity separately gives $V_G-V_0\ge0$.

\emph{Full-precision recovery.}
Let $q_\epsilon$ be a family of data-quantisation
kernels satisfying
\[
\mathbb E\|q_\epsilon(x,U)-x\|^4\to0
\qquad\text{as }\epsilon\to0,
\]
with the law of $(x,\xi)$ fixed.
Under the stated moment conditions, the relevant
data-channel scores converge to $x\xi$ in $L^2$.
Consequently,
\[
V_M(\epsilon)\to V_0,\qquad
V_{\mathrm{corr}}(\epsilon)\to V_0,\qquad
V_{\mathrm{feas}}(\epsilon)\to V_0.
\]
For $V_0>0$, this also gives
$U_{\mathrm{abs}}(\epsilon)\to0$.
The limits are taken in the order \(n\to\infty\) followed by \(\epsilon\to0\).

\section{Constant-step long-run variance}
\label{sec:supp-fixedgamma}

For a sufficiently small constant stepsize $\gamma$,
the second-moment recursion gives
\[
\mathbb E\|\eta_t\|^2
\le \rho^t\mathbb E\|\eta_0\|^2+C\gamma
\]
for some $\rho\in(0,1)$.
In the stationary regime, martingale orthogonality
then gives
\[
R_{H,n}=O_p(\sqrt\gamma).
\]
When a stationary regime with a finite long-run variance exists,
denote that variance by \(V_\gamma\). At fixed \(\gamma\), the
random-Hessian term can contribute to \(V_\gamma\), as the following
example shows.

\emph{Counterexample.}
Let $(x_t,\xi_t)_{t\in\mathbb Z}$ be i.i.d.,
with $x_t\sim N(0,1)$, $\xi_t$ independent of $x_t$,
$\mathbb E\xi_t=0$, and $\mathbb E\xi_t^2=1$.
With $d=1$ and no quantisation, the error recursion is
\[
\eta_t=(1-\gamma x_t^2)\eta_{t-1}
+\gamma x_t\xi_t.
\]
{Writing $A_t=1-\gamma x_t^2$ and $b_t=\gamma x_t\xi_t$, one has $\mathbb E A_t^2=1-2\gamma+3\gamma^2<1$ for $0<\gamma<2/3$. The causal series $\eta_t^{\rm st}=\sum_{j\ge0}(\prod_{\ell=0}^{j-1}A_{t-\ell})b_{t-j}$ converges in $L^2$: its centred summands are orthogonal and their variances sum to $\gamma^2\sum_{j\ge0}(\mathbb E A_t^2)^j<\infty$. This constructs the stationary second-moment solution. Its stationary variance solves} $v=(1-2\gamma+3\gamma^2)v+\gamma^2$, so $v=\gamma/(2-3\gamma)$ for $0<\gamma<2/3$. Moreover $\mathbb E[\eta_{t+h}\mid\eta_t]=(1-\gamma)^h\eta_t$. Summing the stationary autocovariances gives
\[
V_\gamma=v\left\{1+2\sum_{h=1}^\infty(1-\gamma)^h\right\}
=\frac{2-\gamma}{2-3\gamma}>1.
\]
{A deterministic initial state couples to this stationary solution with an $L^2$ discrepancy decaying as $(\mathbb E A_t^2)^{t/2}$. The sum of the discrepancies is $O_{L^2}(1)$, so its root-$n$ average is negligible. This explicitly computes the limiting second-moment variance of $\sqrt n\,\bar\eta_n$,} consistently with the correction mechanism in~\citet{Mou2020linear_sa}. The test calculation below additionally assumes a central limit theorem.

\emph{Consequence for tests.}
Suppose that, under a correctly centred null,
\[
\sqrt n\,a^\top(\bar w_n-w^{(q)*})
\to_d N(0,V_\gamma),
\qquad V_\gamma>0,
\]
and that the variance estimator satisfies
$\hat V_n\to_p V>0$.
Then
\[
\frac{\sqrt n\,a^\top(\bar w_n-w^{(q)*})}
{\sqrt{\hat V_n}}
\to_d N(0,V_\gamma/V),
\]
so the limiting rejection probability is
\[
2\left\{
1-\Phi\!\left(
z_{1-\alpha/2}\sqrt{\frac{V}{V_\gamma}}
\right)
\right\}.
\]
For the recursion centred at \(w^{(q)*}\), the random coefficient is \(zz^\top\) and the mean-zero right-hand-side noise is \(z\xi^{(q)}\). Applied to this centred recursion, Assumption~3 of \citet{Mou2020linear_sa} imposes componentwise uncorrelatedness between \(zz^\top-H^{(q)}\) and \(z\xi^{(q)}\). In the following multiplicative Gaussian example, their covariance is nonzero.
For example, let \(x,g\sim N(0,1)\) be independent,
let \(\xi\) be independent of \((x,g)\) with mean zero, and set
\(y=xw^*+\xi\) and \(z=(1+\sqrt\epsilon g)x\).
For \(\epsilon>0\) and \(w^*\ne0\), the quantised target is
\(w^{(q)*}=w^*/(1+\epsilon)\), and
\[
\mathbb E[z^3\xi^{(q)}]
=3w^*\left\{1+3\epsilon-
\frac{1+6\epsilon+3\epsilon^2}{1+\epsilon}\right\}
=-\frac{6\epsilon w^*}{1+\epsilon}\ne0.
\]
Since \(\mathbb E[z\xi^{(q)}]=0\), this is also the covariance
between \(z^2-H^{(q)}\) and \(z\xi^{(q)}\).

\section{Parameter channel: conditional derivation}
\label{sec:supp-param}

Parameter quantisation contributes an additional term to the conditional innovation covariance, as discussed in Appendix~\ref{sec:param-extension}.

Let \(\varepsilon^{(p)}_{t-1}:=\mathcal{Q}_p(w_{t-1})-w_{t-1}\). The constant-stepsize update \(w_t=w_{t-1}+\gamma z_t(y_t-z_t^\top\mathcal{Q}_p(w_{t-1}))\) gives
\[
\eta_t=(I-\gamma z_tz_t^\top)\eta_{t-1}+\gamma z_t\xi^{(q)}_t-\gamma z_tz_t^\top\varepsilon^{(p)}_{t-1}.
\]
{Assume a fixed parameter kernel with a fresh auxiliary variable independent of $\mathcal F_{t-1}$ and the entire fresh pair $(z_t,y_t)$, including its data-quantiser randomness, conditional on the input $w_{t-1}$. Whenever the displayed second moments are finite, unbiasedness and conditioning give} \(\mathbb{E}[z_tz_t^\top\varepsilon^{(p)}_{t-1}\mid\mathcal F_{t-1}]=0\), {identifying $w^{(q)*}$ as the zero of the population mean-drift equation,} and \(\psi_t=z_t\xi^{(q)}_t-z_tz_t^\top\varepsilon^{(p)}_{t-1}\) is a martingale difference with
\[
\mathbb{E}[\psi_t\psi_t^\top\mid\mathcal F_{t-1}]=\Sigma^{(q)}+\mathbb{E}\bigl[z_tz_t^\top\varepsilon^{(p)}_{t-1}\varepsilon^{(p)\top}_{t-1}z_tz_t^\top\mid\mathcal F_{t-1}\bigr].
\]

For the additive parameter kernel with conditional covariance $\epsilon_pI$, independent of the fresh observation given the previous state, the additional term is $\epsilon_p\mathbb E[\|z\|^2zz^\top]$. The population mean-drift equation has root $w^{(q)*}$.
\par

\section{Simulation design and implementation}
\label{sec:simulation-design}
\subsection{Models and experimental blocks}

We use an independent least-squares study (Track~C) to examine the statistical corrections and a decreasing-step averaged-SGD study (Track~S) to assess their interaction with optimisation error. Within each study, methods share observations. 

The primary design has fixed dimension $d=10$, with
\[
H=\operatorname{diag}(j^{-2})_{j=1}^{10},
\qquad
x\sim N(0,H),
\qquad
y=x^\top w^*+\xi,
\]
where $\xi\sim N(0,1)$ is independent of $x$.
The contrast is $a=(e_1-e_2)/\sqrt2$.
Writing $\mathbf{1}=(1,\ldots,1)^\top$, the zero-null design uses $w^*=\mathbf{1}$, giving
$a^\top w^*=c_0=0$.
The nonzero-null design uses
$w^*=\mathbf{1}+0.5a$, giving $c_0=0.5$.
Both parameter vectors are fixed across sample sizes.

Additive covariate noise follows
$N(0,\epsilon_d I)$ independently of $(x,\xi)$.
Multiplicative covariate noise is $\sqrt{\epsilon_d}gx$,
where $g\sim N(0,1)$ is a common scalar gain.
Gradient quantisation adds either
$\sqrt{\epsilon_o}g_t$ or
$\sqrt{\epsilon_o}g_to_t$ to the current residual $o_t$.
The simulations use Gaussian perturbations satisfying the specified moment identities. 

The Track~C study uses $R=10{,}000$
replications, quantisation levels
$\epsilon_d\in\{0,0.001,0.005,0.01,0.05\}$,
sample sizes $n\in\{2000,5000,10000,20000\}$,
and nominal levels $\alpha\in\{0.05,0.10\}$.
The multiplicative design includes $c_0=0$ and $c_0=0.5$.
The Track~S study uses $R=2000$ replications per
configuration, $\alpha=0.05$, the same four sample
sizes, and $\kappa\in\{0.55,0.60,0.75\}$.
Its nine states comprise full precision and four
quantisation mechanisms---additive and multiplicative
covariate quantisation, and additive and multiplicative
residual quantisation---each at levels $0.01$ and $0.05$.
Only one quantisation channel is active in each state.

Plots use the labels FC, FS, O, M, and G for the valid statistics defined in Section~\ref{sec:statistics}. AU and MU denote the uncorrected statistics under additive and multiplicative covariate quantisation. GX and MX denote statistics that omit the variance contribution from residual quantisation or multiplicative variance rescaling, respectively (Section~\ref{sec:N}). AX denotes the additive variance-mismatched comparison, \(T_n^{\mathrm{AXC}}\) or \(T_n^{\mathrm{AXS}}\), according to the track.

\subsection{Stepsizes and truncation}
Each path starts from $w_0=0$ and uses
\[
\gamma_t=\gamma_0t^{-\kappa},
\qquad
\gamma_0=\frac{c_\gamma}{\operatorname{tr}(H_q)},
\qquad c_\gamma=1.
\]
Here $H_q=H^{(q)}$ for data quantisation and $H_q=H$
otherwise.
The value of $c_\gamma$ was selected using independent
preliminary streams and stability and remainder
criteria.

Additive correction uses $\tau=0.001$. The population ratio
$\lambda_{\min}(H)/\lambda_{\max}(H)=0.01$ exceeds this threshold.
Secondary Track~C designs and constant-step diagnostics are reported in Appendix~\ref{sec:sensitivity}. 

\subsection{Monte Carlo}
Within each state and replicate, the four sample
sizes use prefixes of the same observation sequence of length
$n_{\max}=20000$.
The stepsize exponents share the observations
and base quantiser draws.
The zero-null and nonzero-null experiments contain $54{,}000$ and $12{,}000$ averaged-SGD paths, respectively. Each method has $2000$ defined results per configuration.

Rejection proportions use the strict rule
$|T_n|>z_{1-\alpha/2}$.
Coverage is computed from the corresponding
closed two-sided intervals.
For paired indicators
$I_{r,\mathrm{other}}$ and
$I_{r,\mathrm{reference}}$, define
\[
d_r
=
I_{r,\mathrm{other}}-I_{r,\mathrm{reference}},
\qquad
\hat\Delta
=
\frac1R\sum_{r=1}^R d_r.
\]
The estimated Monte Carlo standard error is
\[
\widehat{\operatorname{MCSE}}(\hat\Delta)
=
\left\{
\frac{\sum_{r=1}^R(d_r-\hat\Delta)^2}
{R(R-1)}
\right\}^{1/2}.
\]

Empirical distributions and quantiles are computed from replicate-level results.
For a variance estimator on the original coefficient scale
$\hat V_n$, the corresponding standard error
is $\sqrt{\hat V_n/n}$.
Wilson intervals describe pointwise Monte Carlo uncertainty in rejection and coverage proportions.

\section{Calibration of OLS tests}
\label{sec:supp-r20}
\subsection{Additive covariate quantisation}

The additive experiment asks whether correcting the coefficient is sufficient for calibration, or whether uncertainty in the estimated correction must also enter the variance. Table~\ref{tab:level} compares the feasible and oracle tests with the mismatched-variance and uncorrected controls, and Figure~\ref{fig:size} displays the first three methods. 

The OLS results distinguish the matching feasible variance from a studentiser targeting \(\Vcorr\) paired with the feasible numerator. At $\epsilon_d=0.05$, \TestFC{} rejects at $4.33\%$--$5.38\%$ over the four $n$, whereas \TestAX{} rejects at $7.90\%$--$8.26\%$, 
near the analytic Gaussian limiting probability $7.556\%$. 
\TestAU{} rises from $63.05\%$ to essentially $100.00\%$ because the contrast of the shifted target is nonzero even though $a^\top w^*=0$. The divergence reflects the nonzero projection of the target shift onto the chosen contrast, as specified in Proposition~\ref{prop:N}(i). 
Table~\ref{tab:r20-all} reports the results for
$d=10$ and $\lambda_j=j^{-2}$.
Truncation is inactive in all $10{,}000$ replications, which satisfy $E_n$.
At $\epsilon_d=0$, \TestFC{}, \TestAX{}, and \TestAU{}
coincide with the OLS sandwich test.
The oracle \TestO{} can differ at finite sample sizes
because its studentiser uses the population
inverse rather than the empirical inverse.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth,height=0.85\textheight,keepaspectratio]{figures/covariate_additive_rates.pdf}
\caption{Null rejection rates (\%), additive covariate
quantisation, Track~C, \(d=10\), \(\lambda_j=j^{-2}\), \(\alpha=0.05\), \(R=10{,}000\).
The panels correspond to the indicated values of
$\epsilon_d$.
FC, O, and AX denote the tests based on
$T_n^{\mathrm{FC}}$, $T_n^{\mathrm O}$, and
$T_n^{\mathrm{AXC}}$, respectively.
Error bars are pointwise Wilson 95\% intervals.
The black dashed line marks the nominal level.
The grey dotted line in the $\epsilon_d=0.05$ panel
marks the analytic limiting rejection probability
of \TestAX{}, approximately $7.556\%$.}
\label{fig:size}
\end{figure}

\begin{table}[!htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\tbl{Null rejection rates (\%), additive covariate quantisation, Track~C, with $d=10$, $\lambda_j=j^{-2}$, $\alpha=0.05$, and $R=10{,}000$. Values in each entry correspond to $n=2000,5000,10000,20000$, respectively.}
{\scriptsize
\begin{tabular}{@{}lcccc@{}}
\toprule
$\epsilon_d$
& \TestFC{}
& \TestO{}
& \TestAX{}
& \TestAU{} \\
\midrule
0
& 5.02/5.05/4.86/5.20
& 5.07/5.02/4.85/5.26
& = \TestFC{}
& = \TestFC{} \\
0.001
& 5.04/5.05/4.95/5.14
& 5.06/4.98/4.97/5.18
& 5.04/5.04/4.96/5.15
& 5.03/5.06/5.27/5.62 \\
0.005
& 4.97/4.96/5.00/5.19
& 5.05/4.97/4.96/5.18
& 5.12/4.99/5.10/5.34
& 5.94/7.42/10.22/14.99 \\
0.01
& 4.95/5.02/5.15/5.38
& 5.19/4.99/4.99/5.28
& 5.23/5.29/5.45/5.65
& 9.20/14.34/24.40/42.83 \\
0.05
& 4.33/5.14/5.24/5.38
& 5.27/5.14/5.12/5.42
& 8.26/8.04/7.90/7.91
& 63.05/95.47/99.92/100.00 \\
\bottomrule
\end{tabular}}
\label{tab:r20-all}
\end{table}

\FloatBarrier

\subsection{Multiplicative covariate quantisation}

Multiplicative covariate quantisation separates variance scaling from centring under the zero null. On both tracks, $T_n^{\mathrm{MX}}=(1+\epsilon_d)T_n^M$, while the uncorrected estimator remains centred at $c_0=0$. Table~\ref{tab:mult} compares the two statistics on Track~C using the same observations. Appendix~\ref{sec:nonzero} examines the additional centring correction required under a nonzero null.

\begin{table}[!htbp]
\centering
\small
\setlength{\tabcolsep}{18pt}
\tbl{Null rejection rates (\%), multiplicative covariate quantisation, Track~C, with $d=10$ and $\lambda_j=j^{-2}$, $\epsilon_d=0.05$, $\alpha=0.05$, and $R=10{,}000$. The limiting rejection rate of \TestMX{} is $6.20\%$.}
{\small
\begin{tabular}{@{}rllll@{}}
\toprule
& \multicolumn{2}{c}{\(c_0=0\)} & \multicolumn{2}{c}{\(c_0=0.5\)} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
\(n\) & \TestM{} & \TestMX{} & \TestM{} & \TestMX{} \\
\midrule
2000 & 5.15 & 6.54 & 5.19 & 6.50 \\
5000 & 5.10 & 6.23 & 5.05 & 6.11 \\
10000 & 4.99 & 6.24 & 4.99 & 6.18 \\
20000 & 5.18 & 6.38 & 5.14 & 6.27 \\
\bottomrule
\end{tabular}}
\label{tab:mult}
\end{table}

\FloatBarrier

\section{Calibration of averaged SGD tests}
\label{sec:integrated-results}
\subsection{Zero null value}
Table~\ref{tab:S-headline} collects the results at $n=20000$ and quantisation level $0.05$. Table~\ref{tab:a-complete} reports rejection rates and coverage for both quantisation levels, all four sample sizes, and all three stepsize exponents.

\begin{table}[!htbp]

\centering\small
\begingroup
\tbl{Null rejection rates (\%), \(c_0=0\),
\(n=20000\), \(\alpha=0.05\), \(R=2000\), 
and quantisation level \(0.05\).
The columns vary the step-size exponent \(\kappa\)
on Track~S.
Track~C results do not depend on \(\kappa\)
and are reported only in the first numerical column. C denotes OLS and S denotes averaged SGD.}
{\small
\begin{tabular}{@{}llrrr@{}}\toprule Quantisation & Statistic & $\kappa=0.55$ & $0.60$ & $0.75$ \\ \midrule
Additive covariate & \TestFS{} & 5.00 & 5.55 & 19.50 \\
Additive covariate & \TestAU{} (S) & 100.00 & 100.00 & 100.00 \\
Additive covariate & \(T_n^{\mathrm{AXS}}\) & 8.20 & 8.40 & 25.30 \\
Additive covariate & \TestFC{} & 4.80 & --- & --- \\
Multiplicative covariate & \TestM{} (S) & 6.65 & 7.00 & 22.35 \\
Multiplicative covariate & \TestMX{} (S)& 8.05 & 8.55 & 24.45 \\
Multiplicative covariate & \TestM{} (C) & 5.30 & --- & --- \\
Additive residual & \TestG{} & 5.70 & 6.50 & 23.50 \\
Additive residual & \TestGX{} & 6.40 & 7.50 & 24.10 \\
Multiplicative residual & \TestG{} & 6.30 & 6.90 & 23.05 \\
Multiplicative residual & \TestGX{} & 6.70 & 7.35 & 24.10 \\
\bottomrule\end{tabular}}
\label{tab:S-headline}
\par\endgroup

\end{table}

For averaged SGD, the same variance correction leaves an additional source of finite-sample error in the estimated contrast. At $n=20000$, $\epsilon_d=0.05$, \TestFS{} rejects at $5.00\%$, $5.55\%$, and $19.50\%$ for the three exponents, whereas the same-data \TestFC{} reference rejects at $4.80\%$. All use the same OLS-based feasible variance, so the finite-sample difference is due to the numerator, with the exact identity
\[
\bar w_n^{\mathrm{feas}}-\wfeas=(I+\epsilon_dT_\tau(\hat H))(\bar w_n-\hat w_n).
\]
Thus the finite-sample gap between the corrected estimators is the original PR--OLS gap transformed by the correction matrix. At $\kappa=0.55$, $T_n^{\mathrm{AXS}}$ rejects at $8.20\%$ and \TestAU{} at $100.00\%$. At $0.75$ the corresponding rates are $25.30\%$ and $100.00\%$. These comparisons distinguish a variance mismatch from an algorithmic transient, while showing that both can affect the same SGD statistic. At $\epsilon_d=0.01$, \TestFS{} at $\kappa=0.55$ rejects at $5.15\%$, while the variance mismatch is less pronounced. Figures~\ref{fig:A05} and~\ref{fig:A01} show the complete curves at levels $0.05$ and $0.01$, respectively.

At $\epsilon_d=0.05$, $n=20000$, and $\kappa=0.55$, the Track~S rejection rates are $6.65\%$ for \TestM{} and $8.05\%$ for \TestMX{}, compared with $5.30\%$ for \TestM{} on Track~C using the same observations. Table~\ref{tab:S-headline} and Figure~\ref{fig:S-rates} show greater over-rejection at larger stepsize exponents. The difference between the two Track~S statistics reflects variance scaling, whereas the difference between \TestM{} on Tracks~C and~S reflects finite-sample estimation error (Appendix~\ref{sec:emp-stress}).

\paragraph{Residual quantisation}
\label{sec:emp-trackS}

Residual quantisation preserves the population target and increases the innovation variance. We compare \TestG{} with \TestGX{}, which uses the same numerator but omits the quantisation contribution to the variance. Under Assumption~\ref{ass:stage1}(A5), the variance estimates for additive and multiplicative residual quantisation are $(\hat\sigma^2+\epsilon_o)a^\top\hat H_n^{-1}a$ and $(1+\epsilon_o)\hat\sigma^2a^\top\hat H_n^{-1}a$, respectively. The ratio of \TestGX{} to \TestG{} is therefore $\sqrt{1+\epsilon_o/\hat\sigma^2}$ in the additive case when $\hat\sigma^2>0$, and $\sqrt{1+\epsilon_o}$ in the multiplicative case.

At $\epsilon_o=0.05$, $n=20000$, and $\kappa=0.55$, the additive and multiplicative rejection rates are $5.70\%$ and $6.30\%$ for \TestG{}, compared with $6.40\%$ and $6.70\%$ for \TestGX{}. These reductions agree with the variance effect in Proposition~\ref{prop:N}(ii). At $\kappa=0.75$, \TestG{} still rejects at $23.50\%$ and $23.05\%$, indicating an additional contribution from finite-sample optimisation error.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth,height=0.85\textheight,keepaspectratio]{figures/same_data_rates_eps005.pdf}
\caption{Null rejection rates (\%), Track~S, with $\epsilon=0.05$, $\alpha=0.05$, and $R=2000$. Here $\epsilon=\epsilon_d$ for covariate quantisation and $\epsilon=\epsilon_o$ for residual quantisation. Vertical bars show pointwise Wilson 95\% intervals. The dashed line marks the nominal level. Colours distinguish the stepsize exponents.}
\label{fig:A05}
\end{figure}

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth,height=0.85\textheight,keepaspectratio]{figures/same_data_rates_eps001.pdf}
\caption{Null rejection rates (\%), Track~S, with $\epsilon=0.01$, $\alpha=0.05$, and $R=2000$. Curve and interval conventions are as in Figure~\ref{fig:A05}.}
\label{fig:A01}
\end{figure}

\FloatBarrier
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{38mm}>{\raggedright\arraybackslash}p{11mm}rrll@{}}
\caption{Null rejection rates and coverage (\%), with $c_0=0$, $\alpha=0.05$, and $R=2000$. Brackets contain pointwise Wilson 95\% intervals. Here $\epsilon=\epsilon_d$ for covariate quantisation and $\epsilon=\epsilon_o$ for residual quantisation. Statistics use the same observations within each replication. Track~C results are reported once per setting, with a dash in the $\kappa$ column. C denotes OLS and S denotes averaged SGD.}\label{tab:a-complete}\\
\toprule Quantisation / $\epsilon$ & Statistic & $\kappa$ & $n$ & Rejection [95\% CI] & Coverage [95\% CI] \\ \midrule\endfirsthead
\multicolumn{6}{l}{\textit{Table~\thetable\ (continued)}}\\
\toprule Quantisation / $\epsilon$ & Statistic & $\kappa$ & $n$ & Rejection [95\% CI] & Coverage [95\% CI] \\ \midrule\endhead
\bottomrule\endfoot
Additive covariate / 0.01 & \TestFS{} & 0.55 & 2000 & 8.55 [7.40,9.86] & 91.45 [90.14,92.60] \\
Additive covariate / 0.01 & \TestAU{} (S) & 0.55 & 2000 & 16.75 [15.18,18.45] & 83.25 [81.55,84.82] \\
Additive covariate / 0.01 & \(T_n^{\mathrm{AXS}}\) & 0.55 & 2000 & 9.25 [8.06,10.60] & 90.75 [89.40,91.94] \\
Additive covariate / 0.01 & \TestFC{} & --- & 2000 & 6.00 [5.04,7.13] & 94.00 [92.87,94.96] \\
Additive covariate / 0.01 & \TestFS{} & 0.60 & 2000 & 11.35 [10.03,12.81] & 88.65 [87.19,89.97] \\
Additive covariate / 0.01 & \TestAU{} (S) & 0.60 & 2000 & 21.15 [19.42,22.99] & 78.85 [77.01,80.58] \\
Additive covariate / 0.01 & \(T_n^{\mathrm{AXS}}\) & 0.60 & 2000 & 11.70 [10.36,13.18] & 88.30 [86.82,89.64] \\
Additive covariate / 0.01 & \TestFS{} & 0.75 & 2000 & 41.50 [39.36,43.67] & 58.50 [56.33,60.64] \\
Additive covariate / 0.01 & \TestAU{} (S) & 0.75 & 2000 & 52.25 [50.06,54.43] & 47.75 [45.57,49.94] \\
Additive covariate / 0.01 & \(T_n^{\mathrm{AXS}}\) & 0.75 & 2000 & 42.20 [40.05,44.38] & 57.80 [55.62,59.95] \\
Additive covariate / 0.01 & \TestFS{} & 0.55 & 5000 & 7.40 [6.33,8.63] & 92.60 [91.37,93.67] \\
Additive covariate / 0.01 & \TestAU{} (S) & 0.55 & 5000 & 20.70 [18.98,22.53] & 79.30 [77.47,81.02] \\
Additive covariate / 0.01 & \(T_n^{\mathrm{AXS}}\) & 0.55 & 5000 & 7.85 [6.75,9.11] & 92.15 [90.89,93.25] \\
Additive covariate / 0.01 & \TestFC{} & --- & 5000 & 5.60 [4.67,6.70] & 94.40 [93.30,95.33] \\
Additive covariate / 0.01 & \TestFS{} & 0.60 & 5000 & 9.70 [8.48,11.08] & 90.30 [88.92,91.52] \\
Additive covariate / 0.01 & \TestAU{} (S) & 0.60 & 5000 & 23.80 [21.98,25.72] & 76.20 [74.28,78.02] \\
Additive covariate / 0.01 & \(T_n^{\mathrm{AXS}}\) & 0.60 & 5000 & 10.10 [8.85,11.50] & 89.90 [88.50,91.15] \\
Additive covariate / 0.01 & \TestFS{} & 0.75 & 5000 & 35.05 [32.99,37.17] & 64.95 [62.83,67.01] \\
Additive covariate / 0.01 & \TestAU{} (S) & 0.75 & 5000 & 54.15 [51.96,56.32] & 45.85 [43.68,48.04] \\
Additive covariate / 0.01 & \(T_n^{\mathrm{AXS}}\) & 0.75 & 5000 & 35.60 [33.53,37.72] & 64.40 [62.28,66.47] \\
Additive covariate / 0.01 & \TestFS{} & 0.55 & 10000 & 6.25 [5.27,7.40] & 93.75 [92.60,94.73] \\
Additive covariate / 0.01 & \TestAU{} (S) & 0.55 & 10000 & 29.10 [27.15,31.13] & 70.90 [68.87,72.85] \\
Additive covariate / 0.01 & \(T_n^{\mathrm{AXS}}\) & 0.55 & 10000 & 6.75 [5.73,7.93] & 93.25 [92.07,94.27] \\
Additive covariate / 0.01 & \TestFC{} & --- & 10000 & 5.35 [4.45,6.42] & 94.65 [93.58,95.55] \\
Additive covariate / 0.01 & \TestFS{} & 0.60 & 10000 & 7.30 [6.24,8.52] & 92.70 [91.48,93.76] \\
Additive covariate / 0.01 & \TestAU{} (S) & 0.60 & 10000 & 31.25 [29.26,33.32] & 68.75 [66.68,70.74] \\
Additive covariate / 0.01 & \(T_n^{\mathrm{AXS}}\) & 0.60 & 10000 & 7.80 [6.70,9.06] & 92.20 [90.94,93.30] \\
Additive covariate / 0.01 & \TestFS{} & 0.75 & 10000 & 28.85 [26.91,30.87] & 71.15 [69.13,73.09] \\
Additive covariate / 0.01 & \TestAU{} (S) & 0.75 & 10000 & 56.95 [54.77,59.10] & 43.05 [40.90,45.23] \\
Additive covariate / 0.01 & \(T_n^{\mathrm{AXS}}\) & 0.75 & 10000 & 29.45 [27.49,31.49] & 70.55 [68.51,72.51] \\
Additive covariate / 0.01 & \TestFS{} & 0.55 & 20000 & 5.15 [4.26,6.21] & 94.85 [93.79,95.74] \\
Additive covariate / 0.01 & \TestAU{} (S) & 0.55 & 20000 & 47.45 [45.27,49.64] & 52.55 [50.36,54.73] \\
Additive covariate / 0.01 & \(T_n^{\mathrm{AXS}}\) & 0.55 & 20000 & 5.40 [4.49,6.48] & 94.60 [93.52,95.51] \\
Additive covariate / 0.01 & \TestFC{} & --- & 20000 & 4.35 [3.54,5.33] & 95.65 [94.67,96.46] \\
Additive covariate / 0.01 & \TestFS{} & 0.60 & 20000 & 6.10 [5.13,7.24] & 93.90 [92.76,94.87] \\
Additive covariate / 0.01 & \TestAU{} (S) & 0.60 & 20000 & 48.55 [46.36,50.74] & 51.45 [49.26,53.64] \\
Additive covariate / 0.01 & \(T_n^{\mathrm{AXS}}\) & 0.60 & 20000 & 6.50 [5.50,7.67] & 93.50 [92.33,94.50] \\
Additive covariate / 0.01 & \TestFS{} & 0.75 & 20000 & 22.35 [20.58,24.23] & 77.65 [75.77,79.42] \\
Additive covariate / 0.01 & \TestAU{} (S) & 0.75 & 20000 & 65.70 [63.59,67.75] & 34.30 [32.25,36.41] \\
Additive covariate / 0.01 & \(T_n^{\mathrm{AXS}}\) & 0.75 & 20000 & 22.80 [21.01,24.69] & 77.20 [75.31,78.99] \\
Additive covariate / 0.05 & \TestFS{} & 0.55 & 2000 & 6.90 [5.87,8.10] & 93.10 [91.90,94.13] \\
Additive covariate / 0.05 & \TestAU{} (S) & 0.55 & 2000 & 70.40 [68.36,72.36] & 29.60 [27.64,31.64] \\
Additive covariate / 0.05 & \(T_n^{\mathrm{AXS}}\) & 0.55 & 2000 & 11.05 [9.75,12.50] & 88.95 [87.50,90.25] \\
Additive covariate / 0.05 & \TestFC{} & --- & 2000 & 5.00 [4.13,6.04] & 95.00 [93.96,95.87] \\
Additive covariate / 0.05 & \TestFS{} & 0.60 & 2000 & 8.70 [7.54,10.02] & 91.30 [89.98,92.46] \\
Additive covariate / 0.05 & \TestAU{} (S) & 0.60 & 2000 & 72.65 [70.65,74.56] & 27.35 [25.44,29.35] \\
Additive covariate / 0.05 & \(T_n^{\mathrm{AXS}}\) & 0.60 & 2000 & 13.40 [11.98,14.96] & 86.60 [85.04,88.02] \\
Additive covariate / 0.05 & \TestFS{} & 0.75 & 2000 & 33.95 [31.91,36.05] & 66.05 [63.95,68.09] \\
Additive covariate / 0.05 & \TestAU{} (S) & 0.75 & 2000 & 85.70 [84.10,87.17] & 14.30 [12.83,15.90] \\
Additive covariate / 0.05 & \(T_n^{\mathrm{AXS}}\) & 0.75 & 2000 & 40.95 [38.81,43.12] & 59.05 [56.88,61.19] \\
Additive covariate / 0.05 & \TestFS{} & 0.55 & 5000 & 6.70 [5.69,7.88] & 93.30 [92.12,94.31] \\
Additive covariate / 0.05 & \TestAU{} (S) & 0.55 & 5000 & 95.80 [94.83,96.59] & 4.20 [3.41,5.17] \\
Additive covariate / 0.05 & \(T_n^{\mathrm{AXS}}\) & 0.55 & 5000 & 10.00 [8.76,11.39] & 90.00 [88.61,91.24] \\
Additive covariate / 0.05 & \TestFC{} & --- & 5000 & 5.05 [4.17,6.10] & 94.95 [93.90,95.83] \\
Additive covariate / 0.05 & \TestFS{} & 0.60 & 5000 & 7.70 [6.61,8.95] & 92.30 [91.05,93.39] \\
Additive covariate / 0.05 & \TestAU{} (S) & 0.60 & 5000 & 95.85 [94.88,96.64] & 4.15 [3.36,5.12] \\
Additive covariate / 0.05 & \(T_n^{\mathrm{AXS}}\) & 0.60 & 5000 & 11.15 [9.84,12.60] & 88.85 [87.40,90.16] \\
Additive covariate / 0.05 & \TestFS{} & 0.75 & 5000 & 32.20 [30.19,34.28] & 67.80 [65.72,69.81] \\
Additive covariate / 0.05 & \TestAU{} (S) & 0.75 & 5000 & 95.35 [94.34,96.19] & 4.65 [3.81,5.66] \\
Additive covariate / 0.05 & \(T_n^{\mathrm{AXS}}\) & 0.75 & 5000 & 37.40 [35.31,39.54] & 62.60 [60.46,64.69] \\
Additive covariate / 0.05 & \TestFS{} & 0.55 & 10000 & 5.50 [4.58,6.59] & 94.50 [93.41,95.42] \\
Additive covariate / 0.05 & \TestAU{} (S) & 0.55 & 10000 & 99.90 [99.64,99.97] & 0.10 [0.03,0.36] \\
Additive covariate / 0.05 & \(T_n^{\mathrm{AXS}}\) & 0.55 & 10000 & 8.30 [7.17,9.59] & 91.70 [90.41,92.83] \\
Additive covariate / 0.05 & \TestFC{} & --- & 10000 & 5.10 [4.22,6.15] & 94.90 [93.85,95.78] \\
Additive covariate / 0.05 & \TestFS{} & 0.60 & 10000 & 6.20 [5.22,7.34] & 93.80 [92.66,94.78] \\
Additive covariate / 0.05 & \TestAU{} (S) & 0.60 & 10000 & 99.90 [99.64,99.97] & 0.10 [0.03,0.36] \\
Additive covariate / 0.05 & \(T_n^{\mathrm{AXS}}\) & 0.60 & 10000 & 9.10 [7.92,10.44] & 90.90 [89.56,92.08] \\
Additive covariate / 0.05 & \TestFS{} & 0.75 & 10000 & 26.95 [25.05,28.94] & 73.05 [71.06,74.95] \\
Additive covariate / 0.05 & \TestAU{} (S) & 0.75 & 10000 & 99.30 [98.83,99.58] & 0.70 [0.42,1.17] \\
Additive covariate / 0.05 & \(T_n^{\mathrm{AXS}}\) & 0.75 & 10000 & 32.25 [30.24,34.33] & 67.75 [65.67,69.76] \\
Additive covariate / 0.05 & \TestFS{} & 0.55 & 20000 & 5.00 [4.13,6.04] & 95.00 [93.96,95.87] \\
Additive covariate / 0.05 & \TestAU{} (S) & 0.55 & 20000 & 100.00 [99.81,100.00] & 0.00 [0.00,0.19] \\
Additive covariate / 0.05 & \(T_n^{\mathrm{AXS}}\) & 0.55 & 20000 & 8.20 [7.08,9.48] & 91.80 [90.52,92.92] \\
Additive covariate / 0.05 & \TestFC{} & --- & 20000 & 4.80 [3.95,5.83] & 95.20 [94.17,96.05] \\
Additive covariate / 0.05 & \TestFS{} & 0.60 & 20000 & 5.55 [4.63,6.64] & 94.45 [93.36,95.37] \\
Additive covariate / 0.05 & \TestAU{} (S) & 0.60 & 20000 & 100.00 [99.81,100.00] & 0.00 [0.00,0.19] \\
Additive covariate / 0.05 & \(T_n^{\mathrm{AXS}}\) & 0.60 & 20000 & 8.40 [7.26,9.70] & 91.60 [90.30,92.74] \\
Additive covariate / 0.05 & \TestFS{} & 0.75 & 20000 & 19.50 [17.82,21.29] & 80.50 [78.71,82.18] \\
Additive covariate / 0.05 & \TestAU{} (S) & 0.75 & 20000 & 100.00 [99.81,100.00] & 0.00 [0.00,0.19] \\
Additive covariate / 0.05 & \(T_n^{\mathrm{AXS}}\) & 0.75 & 20000 & 25.30 [23.44,27.25] & 74.70 [72.75,76.56] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.55 & 2000 & 9.60 [8.39,10.97] & 90.40 [89.03,91.61] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.55 & 2000 & 10.05 [8.81,11.45] & 89.95 [88.55,91.19] \\
Multiplicative covariate / 0.01 & \TestM{} (C) & --- & 2000 & 5.75 [4.81,6.86] & 94.25 [93.14,95.19] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.60 & 2000 & 12.45 [11.07,13.97] & 87.55 [86.03,88.93] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.60 & 2000 & 12.85 [11.45,14.39] & 87.15 [85.61,88.55] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.75 & 2000 & 41.10 [38.96,43.27] & 58.90 [56.73,61.04] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.75 & 2000 & 41.40 [39.26,43.57] & 58.60 [56.43,60.74] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.55 & 5000 & 8.45 [7.31,9.75] & 91.55 [90.25,92.69] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.55 & 5000 & 8.90 [7.73,10.23] & 91.10 [89.77,92.27] \\
Multiplicative covariate / 0.01 & \TestM{} (C) & --- & 5000 & 6.10 [5.13,7.24] & 93.90 [92.76,94.87] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.60 & 5000 & 10.65 [9.37,12.08] & 89.35 [87.92,90.63] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.60 & 5000 & 11.05 [9.75,12.50] & 88.95 [87.50,90.25] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.75 & 5000 & 35.85 [33.78,37.98] & 64.15 [62.02,66.22] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.75 & 5000 & 36.35 [34.27,38.48] & 63.65 [61.52,65.73] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.55 & 10000 & 7.45 [6.38,8.68] & 92.55 [91.32,93.62] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.55 & 10000 & 7.75 [6.66,9.00] & 92.25 [91.00,93.34] \\
Multiplicative covariate / 0.01 & \TestM{} (C) & --- & 10000 & 5.30 [4.40,6.37] & 94.70 [93.63,95.60] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.60 & 10000 & 8.10 [6.98,9.38] & 91.90 [90.62,93.02] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.60 & 10000 & 8.35 [7.22,9.64] & 91.65 [90.36,92.78] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.75 & 10000 & 29.85 [27.88,31.89] & 70.15 [68.11,72.12] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.75 & 10000 & 30.25 [28.28,32.30] & 69.75 [67.70,71.72] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.55 & 20000 & 6.25 [5.27,7.40] & 93.75 [92.60,94.73] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.55 & 20000 & 6.40 [5.41,7.56] & 93.60 [92.44,94.59] \\
Multiplicative covariate / 0.01 & \TestM{} (C) & --- & 20000 & 5.10 [4.22,6.15] & 94.90 [93.85,95.78] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.60 & 20000 & 7.30 [6.24,8.52] & 92.70 [91.48,93.76] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.60 & 20000 & 7.55 [6.47,8.79] & 92.45 [91.21,93.53] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.75 & 20000 & 23.35 [21.55,25.25] & 76.65 [74.75,78.45] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.75 & 20000 & 24.05 [22.23,25.97] & 75.95 [74.03,77.77] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.55 & 2000 & 9.55 [8.34,10.92] & 90.45 [89.08,91.66] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.55 & 2000 & 11.15 [9.84,12.60] & 88.85 [87.40,90.16] \\
Multiplicative covariate / 0.05 & \TestM{} (C) & --- & 2000 & 5.90 [4.95,7.02] & 94.10 [92.98,95.05] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.60 & 2000 & 11.90 [10.55,13.39] & 88.10 [86.61,89.45] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.60 & 2000 & 13.95 [12.50,15.54] & 86.05 [84.46,87.50] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.75 & 2000 & 38.85 [36.74,41.01] & 61.15 [58.99,63.26] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.75 & 2000 & 40.80 [38.67,42.97] & 59.20 [57.03,61.33] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.55 & 5000 & 8.30 [7.17,9.59] & 91.70 [90.41,92.83] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.55 & 5000 & 9.80 [8.57,11.18] & 90.20 [88.82,91.43] \\
Multiplicative covariate / 0.05 & \TestM{} (C) & --- & 5000 & 5.60 [4.67,6.70] & 94.40 [93.30,95.33] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.60 & 5000 & 9.80 [8.57,11.18] & 90.20 [88.82,91.43] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.60 & 5000 & 11.80 [10.46,13.29] & 88.20 [86.71,89.54] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.75 & 5000 & 34.35 [32.30,36.46] & 65.65 [63.54,67.70] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.75 & 5000 & 36.65 [34.57,38.79] & 63.35 [61.21,65.43] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.55 & 10000 & 7.20 [6.15,8.42] & 92.80 [91.58,93.85] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.55 & 10000 & 8.50 [7.36,9.80] & 91.50 [90.20,92.64] \\
Multiplicative covariate / 0.05 & \TestM{} (C) & --- & 10000 & 5.55 [4.63,6.64] & 94.45 [93.36,95.37] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.60 & 10000 & 8.40 [7.26,9.70] & 91.60 [90.30,92.74] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.60 & 10000 & 10.00 [8.76,11.39] & 90.00 [88.61,91.24] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.75 & 10000 & 28.30 [26.37,30.31] & 71.70 [69.69,73.63] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.75 & 10000 & 30.75 [28.77,32.81] & 69.25 [67.19,71.23] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.55 & 20000 & 6.65 [5.64,7.83] & 93.35 [92.17,94.36] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.55 & 20000 & 8.05 [6.94,9.32] & 91.95 [90.68,93.06] \\
Multiplicative covariate / 0.05 & \TestM{} (C) & --- & 20000 & 5.30 [4.40,6.37] & 94.70 [93.63,95.60] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.60 & 20000 & 7.00 [5.96,8.20] & 93.00 [91.80,94.04] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.60 & 20000 & 8.55 [7.40,9.86] & 91.45 [90.14,92.60] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.75 & 20000 & 22.35 [20.58,24.23] & 77.65 [75.77,79.42] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.75 & 20000 & 24.45 [22.62,26.38] & 75.55 [73.62,77.38] \\
Additive residual / 0.01 & \TestG{} & 0.55 & 2000 & 9.35 [8.15,10.71] & 90.65 [89.29,91.85] \\
Additive residual / 0.01 & \TestGX{} & 0.55 & 2000 & 9.40 [8.20,10.76] & 90.60 [89.24,91.80] \\
Additive residual / 0.01 & \TestG{} & 0.60 & 2000 & 12.35 [10.98,13.86] & 87.65 [86.14,89.02] \\
Additive residual / 0.01 & \TestGX{} & 0.60 & 2000 & 12.40 [11.03,13.92] & 87.60 [86.08,88.97] \\
Additive residual / 0.01 & \TestG{} & 0.75 & 2000 & 41.85 [39.71,44.03] & 58.15 [55.97,60.29] \\
Additive residual / 0.01 & \TestGX{} & 0.75 & 2000 & 41.90 [39.76,44.08] & 58.10 [55.92,60.24] \\
Additive residual / 0.01 & \TestG{} & 0.55 & 5000 & 8.65 [7.50,9.96] & 91.35 [90.04,92.50] \\
Additive residual / 0.01 & \TestGX{} & 0.55 & 5000 & 8.85 [7.68,10.17] & 91.15 [89.83,92.32] \\
Additive residual / 0.01 & \TestG{} & 0.60 & 5000 & 10.55 [9.28,11.97] & 89.45 [88.03,90.72] \\
Additive residual / 0.01 & \TestGX{} & 0.60 & 5000 & 10.60 [9.33,12.03] & 89.40 [87.97,90.67] \\
Additive residual / 0.01 & \TestG{} & 0.75 & 5000 & 35.85 [33.78,37.98] & 64.15 [62.02,66.22] \\
Additive residual / 0.01 & \TestGX{} & 0.75 & 5000 & 36.10 [34.02,38.23] & 63.90 [61.77,65.98] \\
Additive residual / 0.01 & \TestG{} & 0.55 & 10000 & 7.40 [6.33,8.63] & 92.60 [91.37,93.67] \\
Additive residual / 0.01 & \TestGX{} & 0.55 & 10000 & 7.50 [6.43,8.74] & 92.50 [91.26,93.57] \\
Additive residual / 0.01 & \TestG{} & 0.60 & 10000 & 8.80 [7.64,10.12] & 91.20 [89.88,92.36] \\
Additive residual / 0.01 & \TestGX{} & 0.60 & 10000 & 8.90 [7.73,10.23] & 91.10 [89.77,92.27] \\
Additive residual / 0.01 & \TestG{} & 0.75 & 10000 & 29.40 [27.44,31.43] & 70.60 [68.57,72.56] \\
Additive residual / 0.01 & \TestGX{} & 0.75 & 10000 & 29.85 [27.88,31.89] & 70.15 [68.11,72.12] \\
Additive residual / 0.01 & \TestG{} & 0.55 & 20000 & 5.50 [4.58,6.59] & 94.50 [93.41,95.42] \\
Additive residual / 0.01 & \TestGX{} & 0.55 & 20000 & 5.65 [4.72,6.75] & 94.35 [93.25,95.28] \\
Additive residual / 0.01 & \TestG{} & 0.60 & 20000 & 6.80 [5.78,7.99] & 93.20 [92.01,94.22] \\
Additive residual / 0.01 & \TestGX{} & 0.60 & 20000 & 6.90 [5.87,8.10] & 93.10 [91.90,94.13] \\
Additive residual / 0.01 & \TestG{} & 0.75 & 20000 & 23.80 [21.98,25.72] & 76.20 [74.28,78.02] \\
Additive residual / 0.01 & \TestGX{} & 0.75 & 20000 & 23.90 [22.08,25.82] & 76.10 [74.18,77.92] \\
Additive residual / 0.05 & \TestG{} & 0.55 & 2000 & 9.30 [8.10,10.65] & 90.70 [89.35,91.90] \\
Additive residual / 0.05 & \TestGX{} & 0.55 & 2000 & 9.90 [8.67,11.29] & 90.10 [88.71,91.33] \\
Additive residual / 0.05 & \TestG{} & 0.60 & 2000 & 11.90 [10.55,13.39] & 88.10 [86.61,89.45] \\
Additive residual / 0.05 & \TestGX{} & 0.60 & 2000 & 12.80 [11.41,14.34] & 87.20 [85.66,88.59] \\
Additive residual / 0.05 & \TestG{} & 0.75 & 2000 & 41.65 [39.51,43.82] & 58.35 [56.18,60.49] \\
Additive residual / 0.05 & \TestGX{} & 0.75 & 2000 & 42.45 [40.30,44.63] & 57.55 [55.37,59.70] \\
Additive residual / 0.05 & \TestG{} & 0.55 & 5000 & 8.40 [7.26,9.70] & 91.60 [90.30,92.74] \\
Additive residual / 0.05 & \TestGX{} & 0.55 & 5000 & 9.30 [8.10,10.65] & 90.70 [89.35,91.90] \\
Additive residual / 0.05 & \TestG{} & 0.60 & 5000 & 10.35 [9.09,11.76] & 89.65 [88.24,90.91] \\
Additive residual / 0.05 & \TestGX{} & 0.60 & 5000 & 11.35 [10.03,12.81] & 88.65 [87.19,89.97] \\
Additive residual / 0.05 & \TestG{} & 0.75 & 5000 & 35.20 [33.14,37.32] & 64.80 [62.68,66.86] \\
Additive residual / 0.05 & \TestGX{} & 0.75 & 5000 & 36.55 [34.47,38.68] & 63.45 [61.32,65.53] \\
Additive residual / 0.05 & \TestG{} & 0.55 & 10000 & 7.45 [6.38,8.68] & 92.55 [91.32,93.62] \\
Additive residual / 0.05 & \TestGX{} & 0.55 & 10000 & 8.20 [7.08,9.48] & 91.80 [90.52,92.92] \\
Additive residual / 0.05 & \TestG{} & 0.60 & 10000 & 8.65 [7.50,9.96] & 91.35 [90.04,92.50] \\
Additive residual / 0.05 & \TestGX{} & 0.60 & 10000 & 9.60 [8.39,10.97] & 90.40 [89.03,91.61] \\
Additive residual / 0.05 & \TestG{} & 0.75 & 10000 & 28.85 [26.91,30.87] & 71.15 [69.13,73.09] \\
Additive residual / 0.05 & \TestGX{} & 0.75 & 10000 & 30.45 [28.47,32.50] & 69.55 [67.50,71.53] \\
Additive residual / 0.05 & \TestG{} & 0.55 & 20000 & 5.70 [4.77,6.80] & 94.30 [93.20,95.23] \\
Additive residual / 0.05 & \TestGX{} & 0.55 & 20000 & 6.40 [5.41,7.56] & 93.60 [92.44,94.59] \\
Additive residual / 0.05 & \TestG{} & 0.60 & 20000 & 6.50 [5.50,7.67] & 93.50 [92.33,94.50] \\
Additive residual / 0.05 & \TestGX{} & 0.60 & 20000 & 7.50 [6.43,8.74] & 92.50 [91.26,93.57] \\
Additive residual / 0.05 & \TestG{} & 0.75 & 20000 & 23.50 [21.69,25.41] & 76.50 [74.59,78.31] \\
Additive residual / 0.05 & \TestGX{} & 0.75 & 20000 & 24.10 [22.28,26.02] & 75.90 [73.98,77.72] \\
Multiplicative residual / 0.01 & \TestG{} & 0.55 & 2000 & 8.90 [7.73,10.23] & 91.10 [89.77,92.27] \\
Multiplicative residual / 0.01 & \TestGX{} & 0.55 & 2000 & 9.10 [7.92,10.44] & 90.90 [89.56,92.08] \\
Multiplicative residual / 0.01 & \TestG{} & 0.60 & 2000 & 12.15 [10.79,13.65] & 87.85 [86.35,89.21] \\
Multiplicative residual / 0.01 & \TestGX{} & 0.60 & 2000 & 12.20 [10.84,13.71] & 87.80 [86.29,89.16] \\
Multiplicative residual / 0.01 & \TestG{} & 0.75 & 2000 & 42.00 [39.85,44.18] & 58.00 [55.82,60.15] \\
Multiplicative residual / 0.01 & \TestGX{} & 0.75 & 2000 & 42.10 [39.95,44.28] & 57.90 [55.72,60.05] \\
Multiplicative residual / 0.01 & \TestG{} & 0.55 & 5000 & 8.05 [6.94,9.32] & 91.95 [90.68,93.06] \\
Multiplicative residual / 0.01 & \TestGX{} & 0.55 & 5000 & 8.20 [7.08,9.48] & 91.80 [90.52,92.92] \\
Multiplicative residual / 0.01 & \TestG{} & 0.60 & 5000 & 9.90 [8.67,11.29] & 90.10 [88.71,91.33] \\
Multiplicative residual / 0.01 & \TestGX{} & 0.60 & 5000 & 10.20 [8.95,11.60] & 89.80 [88.40,91.05] \\
Multiplicative residual / 0.01 & \TestG{} & 0.75 & 5000 & 36.35 [34.27,38.48] & 63.65 [61.52,65.73] \\
Multiplicative residual / 0.01 & \TestGX{} & 0.75 & 5000 & 36.50 [34.42,38.63] & 63.50 [61.37,65.58] \\
Multiplicative residual / 0.01 & \TestG{} & 0.55 & 10000 & 7.55 [6.47,8.79] & 92.45 [91.21,93.53] \\
Multiplicative residual / 0.01 & \TestGX{} & 0.55 & 10000 & 7.65 [6.56,8.90] & 92.35 [91.10,93.44] \\
Multiplicative residual / 0.01 & \TestG{} & 0.60 & 10000 & 8.65 [7.50,9.96] & 91.35 [90.04,92.50] \\
Multiplicative residual / 0.01 & \TestGX{} & 0.60 & 10000 & 8.80 [7.64,10.12] & 91.20 [89.88,92.36] \\
Multiplicative residual / 0.01 & \TestG{} & 0.75 & 10000 & 30.05 [28.08,32.10] & 69.95 [67.90,71.92] \\
Multiplicative residual / 0.01 & \TestGX{} & 0.75 & 10000 & 30.30 [28.33,32.35] & 69.70 [67.65,71.67] \\
Multiplicative residual / 0.01 & \TestG{} & 0.55 & 20000 & 6.00 [5.04,7.13] & 94.00 [92.87,94.96] \\
Multiplicative residual / 0.01 & \TestGX{} & 0.55 & 20000 & 6.15 [5.18,7.29] & 93.85 [92.71,94.82] \\
Multiplicative residual / 0.01 & \TestG{} & 0.60 & 20000 & 6.80 [5.78,7.99] & 93.20 [92.01,94.22] \\
Multiplicative residual / 0.01 & \TestGX{} & 0.60 & 20000 & 6.95 [5.92,8.15] & 93.05 [91.85,94.08] \\
Multiplicative residual / 0.01 & \TestG{} & 0.75 & 20000 & 23.75 [21.94,25.66] & 76.25 [74.34,78.06] \\
Multiplicative residual / 0.01 & \TestGX{} & 0.75 & 20000 & 24.05 [22.23,25.97] & 75.95 [74.03,77.77] \\
Multiplicative residual / 0.05 & \TestG{} & 0.55 & 2000 & 8.80 [7.64,10.12] & 91.20 [89.88,92.36] \\
Multiplicative residual / 0.05 & \TestGX{} & 0.55 & 2000 & 9.40 [8.20,10.76] & 90.60 [89.24,91.80] \\
Multiplicative residual / 0.05 & \TestG{} & 0.60 & 2000 & 11.90 [10.55,13.39] & 88.10 [86.61,89.45] \\
Multiplicative residual / 0.05 & \TestGX{} & 0.60 & 2000 & 12.55 [11.17,14.07] & 87.45 [85.93,88.83] \\
Multiplicative residual / 0.05 & \TestG{} & 0.75 & 2000 & 41.40 [39.26,43.57] & 58.60 [56.43,60.74] \\
Multiplicative residual / 0.05 & \TestGX{} & 0.75 & 2000 & 42.40 [40.25,44.58] & 57.60 [55.42,59.75] \\
Multiplicative residual / 0.05 & \TestG{} & 0.55 & 5000 & 8.30 [7.17,9.59] & 91.70 [90.41,92.83] \\
Multiplicative residual / 0.05 & \TestGX{} & 0.55 & 5000 & 9.20 [8.01,10.55] & 90.80 [89.45,91.99] \\
Multiplicative residual / 0.05 & \TestG{} & 0.60 & 5000 & 9.95 [8.71,11.34] & 90.05 [88.66,91.29] \\
Multiplicative residual / 0.05 & \TestGX{} & 0.60 & 5000 & 10.70 [9.42,12.13] & 89.30 [87.87,90.58] \\
Multiplicative residual / 0.05 & \TestG{} & 0.75 & 5000 & 36.15 [34.07,38.28] & 63.85 [61.72,65.93] \\
Multiplicative residual / 0.05 & \TestGX{} & 0.75 & 5000 & 36.95 [34.86,39.09] & 63.05 [60.91,65.14] \\
Multiplicative residual / 0.05 & \TestG{} & 0.55 & 10000 & 6.75 [5.73,7.93] & 93.25 [92.07,94.27] \\
Multiplicative residual / 0.05 & \TestGX{} & 0.55 & 10000 & 7.80 [6.70,9.06] & 92.20 [90.94,93.30] \\
Multiplicative residual / 0.05 & \TestG{} & 0.60 & 10000 & 7.90 [6.80,9.16] & 92.10 [90.84,93.20] \\
Multiplicative residual / 0.05 & \TestGX{} & 0.60 & 10000 & 8.95 [7.78,10.28] & 91.05 [89.72,92.22] \\
Multiplicative residual / 0.05 & \TestG{} & 0.75 & 10000 & 29.95 [27.98,31.99] & 70.05 [68.01,72.02] \\
Multiplicative residual / 0.05 & \TestGX{} & 0.75 & 10000 & 31.20 [29.21,33.26] & 68.80 [66.74,70.79] \\
Multiplicative residual / 0.05 & \TestG{} & 0.55 & 20000 & 6.30 [5.32,7.45] & 93.70 [92.55,94.68] \\
Multiplicative residual / 0.05 & \TestGX{} & 0.55 & 20000 & 6.70 [5.69,7.88] & 93.30 [92.12,94.31] \\
Multiplicative residual / 0.05 & \TestG{} & 0.60 & 20000 & 6.90 [5.87,8.10] & 93.10 [91.90,94.13] \\
Multiplicative residual / 0.05 & \TestGX{} & 0.60 & 20000 & 7.35 [6.29,8.58] & 92.65 [91.42,93.71] \\
Multiplicative residual / 0.05 & \TestG{} & 0.75 & 20000 & 23.05 [21.26,24.95] & 76.95 [75.05,78.74] \\
Multiplicative residual / 0.05 & \TestGX{} & 0.75 & 20000 & 24.10 [22.28,26.02] & 75.90 [73.98,77.72] \\
\end{longtable}
\endgroup

\FloatBarrier

\subsection{Nonzero null value}
\label{sec:nonzero}

The multiplicative covariate experiment is repeated under $H_0:a^\top w^*=0.5$, with $w^*=\mathbf1+0.5a$ and data independent of the zero-null experiment. The settings retain $c_\gamma=1$, the three stepsize exponents, and the four sample sizes, with $\epsilon_d=0.01,0.05$ and $R=2000$ per configuration ($12{,}000$ paths).
Table~\ref{tab:B-headline} compares \TestM{} on both tracks with \TestMU{} and \TestMX{} on Track~S. Here \TestMU{} in~\eqref{eq:test-U} is $\sqrt n(a^\top\bar w_n-0.5)/\sqrt{\hat V_n^{\rm path}}$. The corrected estimate $(1+\epsilon_d)a^\top\bar w_n$ targets $0.5$, whereas $a^\top\bar w_n$ targets $0.5/(1+\epsilon_d)$, equal to $0.476190$ at $\epsilon_d=0.05$.

\begin{table}[!htbp]

\centering\small
\begingroup
\tbl{Null rejection rates and coverage (\%), multiplicative covariate quantisation, with $c_0=0.5$, $\epsilon_d=0.05$, $\kappa=0.55$, $n=20000$, $\alpha=0.05$, and $R=2000$. C and S denote the two tracks. Mean estimates and standard errors are on the scale used by each statistic.}
{\small
\begin{tabular}{@{}lrrrr@{}}\toprule Statistic & Mean estimate & Mean SE & Rejection (\%) & Coverage (\%) \\ \midrule
\TestM{} (S) & 0.499833 & 0.012044 & 5.05 & 94.95 \\
\TestMU{} (S) & 0.476032 & 0.011470 & 55.45 & 44.55 \\
\TestMX{} (S) & 0.499833 & 0.011470 & 6.40 & 93.60 \\
\TestM{} (C) & 0.499467 & 0.012044 & 4.05 & 95.95 \\
\bottomrule\end{tabular}}
\label{tab:B-headline}
\par\endgroup

\end{table}

At $n=20000$, $\epsilon_d=0.05$, and $\kappa=0.55$, \TestM{} on Track~S has a mean corrected estimate of $0.499833$ and a rejection rate of $5.05\%$. For \TestMU{}, the mean estimate is $0.476032$ and the rejection rate is $55.45\%$. The \TestMX{} statistic uses the corrected estimate without the corresponding standard-error scaling and rejects at $6.40\%$, illustrating the separate effects of centring and variance correction.
Table~\ref{tab:b-complete} gives the complete rejection rates and coverage. Figure~\ref{fig:B01} shows the results at $\epsilon_d=0.01$.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth,height=0.85\textheight,keepaspectratio]{figures/nonzero_null_rates_eps001.pdf}
\caption{Null rejection rates and coverage (\%), multiplicative covariate quantisation, Track~S, with $c_0=0.5$, $\epsilon_d=0.01$, $\alpha=0.05$, and $R=2000$. Curves compare \TestM{} with \TestMU{}. Vertical bars show pointwise Wilson 95\% intervals. Dashed lines mark 5\% rejection and 95\% coverage.}
\label{fig:B01}
\end{figure}

\FloatBarrier
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{38mm}>{\raggedright\arraybackslash}p{11mm}rrll@{}}
\caption{Null rejection rates and coverage (\%), multiplicative covariate quantisation, with $c_0=0.5$, $\alpha=0.05$, and $R=2000$. Brackets contain pointwise Wilson 95\% intervals. Statistics use the same observations within each replication, independently of the zero-null experiment. Track~C results are reported once per setting, with a dash in the $\kappa$ column. C denotes OLS and S denotes averaged SGD.}\label{tab:b-complete}\\
\toprule Quantisation / $\epsilon$ & Statistic & $\kappa$ & $n$ & Rejection [95\% CI] & Coverage [95\% CI] \\ \midrule\endfirsthead
\multicolumn{6}{l}{\textit{Table~\thetable\ (continued)}}\\
\toprule Quantisation / $\epsilon$ & Statistic & $\kappa$ & $n$ & Rejection [95\% CI] & Coverage [95\% CI] \\ \midrule\endhead
\bottomrule\endfoot
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.55 & 2000 & 9.05 [7.87,10.39] & 90.95 [89.61,92.13] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.55 & 2000 & 9.15 [7.96,10.49] & 90.85 [89.51,92.04] \\
Multiplicative covariate / 0.01 & \TestM{} (C) & --- & 2000 & 4.65 [3.81,5.66] & 95.35 [94.34,96.19] \\
Multiplicative covariate / 0.01 & \TestMU{} (S) & 0.55 & 2000 & 9.25 [8.06,10.60] & 90.75 [89.40,91.94] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.55 & 5000 & 6.10 [5.13,7.24] & 93.90 [92.76,94.87] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.55 & 5000 & 6.60 [5.59,7.77] & 93.40 [92.23,94.41] \\
Multiplicative covariate / 0.01 & \TestM{} (C) & --- & 5000 & 4.50 [3.68,5.50] & 95.50 [94.50,96.32] \\
Multiplicative covariate / 0.01 & \TestMU{} (S) & 0.55 & 5000 & 7.00 [5.96,8.20] & 93.00 [91.80,94.04] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.55 & 10000 & 5.05 [4.17,6.10] & 94.95 [93.90,95.83] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.55 & 10000 & 5.35 [4.45,6.42] & 94.65 [93.58,95.55] \\
Multiplicative covariate / 0.01 & \TestM{} (C) & --- & 10000 & 3.90 [3.14,4.84] & 96.10 [95.16,96.86] \\
Multiplicative covariate / 0.01 & \TestMU{} (S) & 0.55 & 10000 & 6.10 [5.13,7.24] & 93.90 [92.76,94.87] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.55 & 20000 & 4.55 [3.72,5.55] & 95.45 [94.45,96.28] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.55 & 20000 & 4.80 [3.95,5.83] & 95.20 [94.17,96.05] \\
Multiplicative covariate / 0.01 & \TestM{} (C) & --- & 20000 & 4.05 [3.27,5.01] & 95.95 [94.99,96.73] \\
Multiplicative covariate / 0.01 & \TestMU{} (S) & 0.55 & 20000 & 7.20 [6.15,8.42] & 92.80 [91.58,93.85] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.60 & 2000 & 11.90 [10.55,13.39] & 88.10 [86.61,89.45] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.60 & 2000 & 12.05 [10.70,13.55] & 87.95 [86.45,89.30] \\
Multiplicative covariate / 0.01 & \TestMU{} (S) & 0.60 & 2000 & 11.25 [9.94,12.71] & 88.75 [87.29,90.06] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.60 & 5000 & 7.55 [6.47,8.79] & 92.45 [91.21,93.53] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.60 & 5000 & 7.85 [6.75,9.11] & 92.15 [90.89,93.25] \\
Multiplicative covariate / 0.01 & \TestMU{} (S) & 0.60 & 5000 & 8.00 [6.89,9.27] & 92.00 [90.73,93.11] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.60 & 10000 & 6.35 [5.36,7.50] & 93.65 [92.50,94.64] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.60 & 10000 & 6.60 [5.59,7.77] & 93.40 [92.23,94.41] \\
Multiplicative covariate / 0.01 & \TestMU{} (S) & 0.60 & 10000 & 6.80 [5.78,7.99] & 93.20 [92.01,94.22] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.60 & 20000 & 5.40 [4.49,6.48] & 94.60 [93.52,95.51] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.60 & 20000 & 5.55 [4.63,6.64] & 94.45 [93.36,95.37] \\
Multiplicative covariate / 0.01 & \TestMU{} (S) & 0.60 & 20000 & 7.40 [6.33,8.63] & 92.60 [91.37,93.67] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.75 & 2000 & 36.10 [34.02,38.23] & 63.90 [61.77,65.98] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.75 & 2000 & 36.50 [34.42,38.63] & 63.50 [61.37,65.58] \\
Multiplicative covariate / 0.01 & \TestMU{} (S) & 0.75 & 2000 & 34.85 [32.79,36.97] & 65.15 [63.03,67.21] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.75 & 5000 & 29.70 [27.74,31.74] & 70.30 [68.26,72.26] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.75 & 5000 & 30.40 [28.42,32.45] & 69.60 [67.55,71.58] \\
Multiplicative covariate / 0.01 & \TestMU{} (S) & 0.75 & 5000 & 28.20 [26.27,30.21] & 71.80 [69.79,73.73] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.75 & 10000 & 25.15 [23.30,27.10] & 74.85 [72.90,76.70] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.75 & 10000 & 25.45 [23.59,27.40] & 74.55 [72.60,76.41] \\
Multiplicative covariate / 0.01 & \TestMU{} (S) & 0.75 & 10000 & 22.45 [20.68,24.33] & 77.55 [75.67,79.32] \\
Multiplicative covariate / 0.01 & \TestM{} (S) & 0.75 & 20000 & 17.70 [16.09,19.43] & 82.30 [80.57,83.91] \\
Multiplicative covariate / 0.01 & \TestMX{} & 0.75 & 20000 & 18.30 [16.67,20.05] & 81.70 [79.95,83.33] \\
Multiplicative covariate / 0.01 & \TestMU{} (S) & 0.75 & 20000 & 17.00 [15.42,18.71] & 83.00 [81.29,84.58] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.55 & 2000 & 8.70 [7.54,10.02] & 91.30 [89.98,92.46] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.55 & 2000 & 10.65 [9.37,12.08] & 89.35 [87.92,90.63] \\
Multiplicative covariate / 0.05 & \TestM{} (C) & --- & 2000 & 5.55 [4.63,6.64] & 94.45 [93.36,95.37] \\
Multiplicative covariate / 0.05 & \TestMU{} (S) & 0.55 & 2000 & 12.50 [11.12,14.02] & 87.50 [85.98,88.88] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.55 & 5000 & 6.60 [5.59,7.77] & 93.40 [92.23,94.41] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.55 & 5000 & 7.60 [6.52,8.84] & 92.40 [91.16,93.48] \\
Multiplicative covariate / 0.05 & \TestM{} (C) & --- & 5000 & 4.75 [3.90,5.77] & 95.25 [94.23,96.10] \\
Multiplicative covariate / 0.05 & \TestMU{} (S) & 0.55 & 5000 & 18.65 [17.00,20.42] & 81.35 [79.58,83.00] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.55 & 10000 & 5.30 [4.40,6.37] & 94.70 [93.63,95.60] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.55 & 10000 & 6.70 [5.69,7.88] & 93.30 [92.12,94.31] \\
Multiplicative covariate / 0.05 & \TestM{} (C) & --- & 10000 & 3.90 [3.14,4.84] & 96.10 [95.16,96.86] \\
Multiplicative covariate / 0.05 & \TestMU{} (S) & 0.55 & 10000 & 32.30 [30.29,34.38] & 67.70 [65.62,69.71] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.55 & 20000 & 5.05 [4.17,6.10] & 94.95 [93.90,95.83] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.55 & 20000 & 6.40 [5.41,7.56] & 93.60 [92.44,94.59] \\
Multiplicative covariate / 0.05 & \TestM{} (C) & --- & 20000 & 4.05 [3.27,5.01] & 95.95 [94.99,96.73] \\
Multiplicative covariate / 0.05 & \TestMU{} (S) & 0.55 & 20000 & 55.45 [53.26,57.62] & 44.55 [42.38,46.74] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.60 & 2000 & 11.35 [10.03,12.81] & 88.65 [87.19,89.97] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.60 & 2000 & 13.40 [11.98,14.96] & 86.60 [85.04,88.02] \\
Multiplicative covariate / 0.05 & \TestMU{} (S) & 0.60 & 2000 & 13.55 [12.12,15.12] & 86.45 [84.88,87.88] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.60 & 5000 & 7.50 [6.43,8.74] & 92.50 [91.26,93.57] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.60 & 5000 & 8.90 [7.73,10.23] & 91.10 [89.77,92.27] \\
Multiplicative covariate / 0.05 & \TestMU{} (S) & 0.60 & 5000 & 18.70 [17.05,20.47] & 81.30 [79.53,82.95] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.60 & 10000 & 6.45 [5.45,7.61] & 93.55 [92.39,94.55] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.60 & 10000 & 7.55 [6.47,8.79] & 92.45 [91.21,93.53] \\
Multiplicative covariate / 0.05 & \TestMU{} (S) & 0.60 & 10000 & 31.85 [29.84,33.92] & 68.15 [66.08,70.16] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.60 & 20000 & 5.75 [4.81,6.86] & 94.25 [93.14,95.19] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.60 & 20000 & 6.90 [5.87,8.10] & 93.10 [91.90,94.13] \\
Multiplicative covariate / 0.05 & \TestMU{} (S) & 0.60 & 20000 & 54.20 [52.01,56.37] & 45.80 [43.63,47.99] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.75 & 2000 & 34.70 [32.64,36.81] & 65.30 [63.19,67.36] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.75 & 2000 & 37.75 [35.65,39.90] & 62.25 [60.10,64.35] \\
Multiplicative covariate / 0.05 & \TestMU{} (S) & 0.75 & 2000 & 28.80 [26.86,30.82] & 71.20 [69.18,73.14] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.75 & 5000 & 29.60 [27.64,31.64] & 70.40 [68.36,72.36] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.75 & 5000 & 30.95 [28.96,33.01] & 69.05 [66.99,71.04] \\
Multiplicative covariate / 0.05 & \TestMU{} (S) & 0.75 & 5000 & 25.70 [23.83,27.66] & 74.30 [72.34,76.17] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.75 & 10000 & 23.05 [21.26,24.95] & 76.95 [75.05,78.74] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.75 & 10000 & 24.80 [22.96,26.74] & 75.20 [73.26,77.04] \\
Multiplicative covariate / 0.05 & \TestMU{} (S) & 0.75 & 10000 & 29.50 [27.54,31.54] & 70.50 [68.46,72.46] \\
Multiplicative covariate / 0.05 & \TestM{} (S) & 0.75 & 20000 & 16.25 [14.70,17.93] & 83.75 [82.07,85.30] \\
Multiplicative covariate / 0.05 & \TestMX{} & 0.75 & 20000 & 19.00 [17.34,20.78] & 81.00 [79.22,82.66] \\
Multiplicative covariate / 0.05 & \TestMU{} (S) & 0.75 & 20000 & 45.30 [43.13,47.49] & 54.70 [52.51,56.87] \\
\end{longtable}
\endgroup

\FloatBarrier

\subsection{Paired comparisons}
\label{sec:paired-comparisons}
The comparisons between Tracks~C and~S use the same observations.
For multiplicative covariate quantisation, the difference on the original coefficient scale is
\[
(1+\epsilon_d)(\bar w_n-\hat w_n).
\]
For additive covariate quantisation, it is
\[
\bar w_n^{\mathrm{feas}}
-\hat w_n^{\mathrm{feas}}
=
G_n(\bar w_n-\hat w_n).
\]

Figure~\ref{fig:TS-TF-X} compares the \TestFS{} and \TestFC{} rejection rates, and Table~\ref{tab:paired-all} reports paired rejection-rate differences and their Monte Carlo standard errors.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth,height=0.85\textheight,keepaspectratio]{figures/additive_same_data_rates.pdf}
\caption{Null rejection rates and coverage (\%), additive covariate quantisation, with $\epsilon_d=0.01,0.05$, $\alpha=0.05$, and $R=2000$. The statistics use the same observations. Dashed horizontal lines mark 5\% rejection and 95\% coverage.}
\label{fig:TS-TF-X}
\end{figure}

\FloatBarrier
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{43mm}rrr>{\raggedright\arraybackslash}p{29mm}rr@{}}\caption{Paired rejection-rate differences and Monte Carlo standard errors (percentage points), with $R=2000$. Each difference is the first statistic minus the second in the listed comparison. Zero and Nonzero denote $c_0=0$ and $c_0=0.5$. Monte Carlo standard errors use the paired rejection indicators defined in the text. FC and FS denote feasible OLS and averaged-SGD tests, and M denotes the multiplicatively corrected test. AU and MU omit target correction, AXC and AXS use the oracle variance target, and MX omits multiplicative variance rescaling. C and S denote OLS and averaged SGD.}\label{tab:paired-all}\\
\toprule Null / quantisation & $\epsilon$ & $\kappa$ & $n$ & Comparison & Difference (pp) & MCSE (pp) \\ \midrule\endfirsthead
\multicolumn{7}{l}{\textit{Table~\thetable\ (continued)}}\\
\toprule Null / quantisation & $\epsilon$ & $\kappa$ & $n$ & Comparison & Difference (pp) & MCSE (pp) \\ \midrule\endhead
\bottomrule\endfoot
Zero / Additive covariate & 0.01 & 0.55 & 2000 & \TestAU{} (S) $-$ \TestFS{} & 8.20 & 0.712 \\
Zero / Additive covariate & 0.01 & 0.55 & 2000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 0.70 & 0.186 \\
Zero / Additive covariate & 0.01 & 0.55 & 2000 & \TestFC{} $-$ \TestFS{} & -2.55 & 0.604 \\
Zero / Additive covariate & 0.01 & 0.55 & 5000 & \TestAU{} (S) $-$ \TestFS{} & 13.30 & 0.890 \\
Zero / Additive covariate & 0.01 & 0.55 & 5000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 0.45 & 0.150 \\
Zero / Additive covariate & 0.01 & 0.55 & 5000 & \TestFC{} $-$ \TestFS{} & -1.80 & 0.488 \\
Zero / Additive covariate & 0.01 & 0.55 & 10000 & \TestAU{} (S) $-$ \TestFS{} & 22.85 & 1.069 \\
Zero / Additive covariate & 0.01 & 0.55 & 10000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 0.50 & 0.158 \\
Zero / Additive covariate & 0.01 & 0.55 & 10000 & \TestFC{} $-$ \TestFS{} & -0.90 & 0.430 \\
Zero / Additive covariate & 0.01 & 0.55 & 20000 & \TestAU{} (S) $-$ \TestFS{} & 42.30 & 1.186 \\
Zero / Additive covariate & 0.01 & 0.55 & 20000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 0.25 & 0.112 \\
Zero / Additive covariate & 0.01 & 0.55 & 20000 & \TestFC{} $-$ \TestFS{} & -0.80 & 0.353 \\
Zero / Additive covariate & 0.01 & 0.60 & 2000 & \TestAU{} (S) $-$ \TestFS{} & 9.80 & 0.760 \\
Zero / Additive covariate & 0.01 & 0.60 & 2000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 0.35 & 0.132 \\
Zero / Additive covariate & 0.01 & 0.60 & 2000 & \TestFC{} $-$ \TestFS{} & -5.35 & 0.713 \\
Zero / Additive covariate & 0.01 & 0.60 & 5000 & \TestAU{} (S) $-$ \TestFS{} & 14.10 & 0.901 \\
Zero / Additive covariate & 0.01 & 0.60 & 5000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 0.40 & 0.141 \\
Zero / Additive covariate & 0.01 & 0.60 & 5000 & \TestFC{} $-$ \TestFS{} & -4.10 & 0.614 \\
Zero / Additive covariate & 0.01 & 0.60 & 10000 & \TestAU{} (S) $-$ \TestFS{} & 23.95 & 1.091 \\
Zero / Additive covariate & 0.01 & 0.60 & 10000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 0.50 & 0.158 \\
Zero / Additive covariate & 0.01 & 0.60 & 10000 & \TestFC{} $-$ \TestFS{} & -1.95 & 0.506 \\
Zero / Additive covariate & 0.01 & 0.60 & 20000 & \TestAU{} (S) $-$ \TestFS{} & 42.45 & 1.193 \\
Zero / Additive covariate & 0.01 & 0.60 & 20000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 0.40 & 0.141 \\
Zero / Additive covariate & 0.01 & 0.60 & 20000 & \TestFC{} $-$ \TestFS{} & -1.75 & 0.414 \\
Zero / Additive covariate & 0.01 & 0.75 & 2000 & \TestAU{} (S) $-$ \TestFS{} & 10.75 & 0.787 \\
Zero / Additive covariate & 0.01 & 0.75 & 2000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 0.70 & 0.186 \\
Zero / Additive covariate & 0.01 & 0.75 & 2000 & \TestFC{} $-$ \TestFS{} & -35.50 & 1.181 \\
Zero / Additive covariate & 0.01 & 0.75 & 5000 & \TestAU{} (S) $-$ \TestFS{} & 19.10 & 0.992 \\
Zero / Additive covariate & 0.01 & 0.75 & 5000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 0.55 & 0.165 \\
Zero / Additive covariate & 0.01 & 0.75 & 5000 & \TestFC{} $-$ \TestFS{} & -29.45 & 1.124 \\
Zero / Additive covariate & 0.01 & 0.75 & 10000 & \TestAU{} (S) $-$ \TestFS{} & 28.10 & 1.141 \\
Zero / Additive covariate & 0.01 & 0.75 & 10000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 0.60 & 0.173 \\
Zero / Additive covariate & 0.01 & 0.75 & 10000 & \TestFC{} $-$ \TestFS{} & -23.50 & 1.060 \\
Zero / Additive covariate & 0.01 & 0.75 & 20000 & \TestAU{} (S) $-$ \TestFS{} & 43.35 & 1.234 \\
Zero / Additive covariate & 0.01 & 0.75 & 20000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 0.45 & 0.150 \\
Zero / Additive covariate & 0.01 & 0.75 & 20000 & \TestFC{} $-$ \TestFS{} & -18.00 & 0.929 \\
Zero / Additive covariate & 0.05 & 0.55 & 2000 & \TestAU{} (S) $-$ \TestFS{} & 63.50 & 1.157 \\
Zero / Additive covariate & 0.05 & 0.55 & 2000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 4.15 & 0.446 \\
Zero / Additive covariate & 0.05 & 0.55 & 2000 & \TestFC{} $-$ \TestFS{} & -1.90 & 0.518 \\
Zero / Additive covariate & 0.05 & 0.55 & 5000 & \TestAU{} (S) $-$ \TestFS{} & 89.10 & 0.819 \\
Zero / Additive covariate & 0.05 & 0.55 & 5000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 3.30 & 0.400 \\
Zero / Additive covariate & 0.05 & 0.55 & 5000 & \TestFC{} $-$ \TestFS{} & -1.65 & 0.506 \\
Zero / Additive covariate & 0.05 & 0.55 & 10000 & \TestAU{} (S) $-$ \TestFS{} & 94.40 & 0.524 \\
Zero / Additive covariate & 0.05 & 0.55 & 10000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 2.80 & 0.369 \\
Zero / Additive covariate & 0.05 & 0.55 & 10000 & \TestFC{} $-$ \TestFS{} & -0.40 & 0.412 \\
Zero / Additive covariate & 0.05 & 0.55 & 20000 & \TestAU{} (S) $-$ \TestFS{} & 95.00 & 0.487 \\
Zero / Additive covariate & 0.05 & 0.55 & 20000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 3.20 & 0.394 \\
Zero / Additive covariate & 0.05 & 0.55 & 20000 & \TestFC{} $-$ \TestFS{} & -0.20 & 0.361 \\
Zero / Additive covariate & 0.05 & 0.60 & 2000 & \TestAU{} (S) $-$ \TestFS{} & 63.95 & 1.157 \\
Zero / Additive covariate & 0.05 & 0.60 & 2000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 4.70 & 0.473 \\
Zero / Additive covariate & 0.05 & 0.60 & 2000 & \TestFC{} $-$ \TestFS{} & -3.70 & 0.615 \\
Zero / Additive covariate & 0.05 & 0.60 & 5000 & \TestAU{} (S) $-$ \TestFS{} & 88.15 & 0.841 \\
Zero / Additive covariate & 0.05 & 0.60 & 5000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 3.45 & 0.408 \\
Zero / Additive covariate & 0.05 & 0.60 & 5000 & \TestFC{} $-$ \TestFS{} & -2.65 & 0.574 \\
Zero / Additive covariate & 0.05 & 0.60 & 10000 & \TestAU{} (S) $-$ \TestFS{} & 93.70 & 0.553 \\
Zero / Additive covariate & 0.05 & 0.60 & 10000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 2.90 & 0.375 \\
Zero / Additive covariate & 0.05 & 0.60 & 10000 & \TestFC{} $-$ \TestFS{} & -1.10 & 0.469 \\
Zero / Additive covariate & 0.05 & 0.60 & 20000 & \TestAU{} (S) $-$ \TestFS{} & 94.45 & 0.512 \\
Zero / Additive covariate & 0.05 & 0.60 & 20000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 2.85 & 0.372 \\
Zero / Additive covariate & 0.05 & 0.60 & 20000 & \TestFC{} $-$ \TestFS{} & -0.75 & 0.409 \\
Zero / Additive covariate & 0.05 & 0.75 & 2000 & \TestAU{} (S) $-$ \TestFS{} & 51.75 & 1.235 \\
Zero / Additive covariate & 0.05 & 0.75 & 2000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 7.00 & 0.571 \\
Zero / Additive covariate & 0.05 & 0.75 & 2000 & \TestFC{} $-$ \TestFS{} & -28.95 & 1.122 \\
Zero / Additive covariate & 0.05 & 0.75 & 5000 & \TestAU{} (S) $-$ \TestFS{} & 63.15 & 1.224 \\
Zero / Additive covariate & 0.05 & 0.75 & 5000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 5.20 & 0.497 \\
Zero / Additive covariate & 0.05 & 0.75 & 5000 & \TestFC{} $-$ \TestFS{} & -27.15 & 1.118 \\
Zero / Additive covariate & 0.05 & 0.75 & 10000 & \TestAU{} (S) $-$ \TestFS{} & 72.35 & 1.035 \\
Zero / Additive covariate & 0.05 & 0.75 & 10000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 5.30 & 0.501 \\
Zero / Additive covariate & 0.05 & 0.75 & 10000 & \TestFC{} $-$ \TestFS{} & -21.85 & 1.039 \\
Zero / Additive covariate & 0.05 & 0.75 & 20000 & \TestAU{} (S) $-$ \TestFS{} & 80.50 & 0.886 \\
Zero / Additive covariate & 0.05 & 0.75 & 20000 & \(T_n^{\mathrm{AXS}}\) $-$ \TestFS{} & 5.80 & 0.523 \\
Zero / Additive covariate & 0.05 & 0.75 & 20000 & \TestFC{} $-$ \TestFS{} & -14.70 & 0.923 \\
Zero / Multiplicative covariate & 0.01 & 0.55 & 2000 & \TestMX{} $-$ \TestM{} (S) & 0.45 & 0.150 \\
Zero / Multiplicative covariate & 0.01 & 0.55 & 2000 & \TestM{} (C) $-$ \TestM{} (S) & -3.85 & 0.629 \\
Zero / Multiplicative covariate & 0.01 & 0.55 & 5000 & \TestMX{} $-$ \TestM{} (S) & 0.45 & 0.150 \\
Zero / Multiplicative covariate & 0.01 & 0.55 & 5000 & \TestM{} (C) $-$ \TestM{} (S) & -2.35 & 0.515 \\
Zero / Multiplicative covariate & 0.01 & 0.55 & 10000 & \TestMX{} $-$ \TestM{} (S) & 0.30 & 0.122 \\
Zero / Multiplicative covariate & 0.01 & 0.55 & 10000 & \TestM{} (C) $-$ \TestM{} (S) & -2.15 & 0.419 \\
Zero / Multiplicative covariate & 0.01 & 0.55 & 20000 & \TestMX{} $-$ \TestM{} (S) & 0.15 & 0.087 \\
Zero / Multiplicative covariate & 0.01 & 0.55 & 20000 & \TestM{} (C) $-$ \TestM{} (S) & -1.15 & 0.421 \\
Zero / Multiplicative covariate & 0.01 & 0.60 & 2000 & \TestMX{} $-$ \TestM{} (S) & 0.40 & 0.141 \\
Zero / Multiplicative covariate & 0.01 & 0.60 & 2000 & \TestM{} (C) $-$ \TestM{} (S) & -6.70 & 0.737 \\
Zero / Multiplicative covariate & 0.01 & 0.60 & 5000 & \TestMX{} $-$ \TestM{} (S) & 0.40 & 0.141 \\
Zero / Multiplicative covariate & 0.01 & 0.60 & 5000 & \TestM{} (C) $-$ \TestM{} (S) & -4.55 & 0.618 \\
Zero / Multiplicative covariate & 0.01 & 0.60 & 10000 & \TestMX{} $-$ \TestM{} (S) & 0.25 & 0.112 \\
Zero / Multiplicative covariate & 0.01 & 0.60 & 10000 & \TestM{} (C) $-$ \TestM{} (S) & -2.80 & 0.476 \\
Zero / Multiplicative covariate & 0.01 & 0.60 & 20000 & \TestMX{} $-$ \TestM{} (S) & 0.25 & 0.112 \\
Zero / Multiplicative covariate & 0.01 & 0.60 & 20000 & \TestM{} (C) $-$ \TestM{} (S) & -2.20 & 0.477 \\
Zero / Multiplicative covariate & 0.01 & 0.75 & 2000 & \TestMX{} $-$ \TestM{} (S) & 0.30 & 0.122 \\
Zero / Multiplicative covariate & 0.01 & 0.75 & 2000 & \TestM{} (C) $-$ \TestM{} (S) & -35.35 & 1.189 \\
Zero / Multiplicative covariate & 0.01 & 0.75 & 5000 & \TestMX{} $-$ \TestM{} (S) & 0.50 & 0.158 \\
Zero / Multiplicative covariate & 0.01 & 0.75 & 5000 & \TestM{} (C) $-$ \TestM{} (S) & -29.75 & 1.138 \\
Zero / Multiplicative covariate & 0.01 & 0.75 & 10000 & \TestMX{} $-$ \TestM{} (S) & 0.40 & 0.141 \\
Zero / Multiplicative covariate & 0.01 & 0.75 & 10000 & \TestM{} (C) $-$ \TestM{} (S) & -24.55 & 1.052 \\
Zero / Multiplicative covariate & 0.01 & 0.75 & 20000 & \TestMX{} $-$ \TestM{} (S) & 0.70 & 0.186 \\
Zero / Multiplicative covariate & 0.01 & 0.75 & 20000 & \TestM{} (C) $-$ \TestM{} (S) & -18.25 & 0.957 \\
Zero / Multiplicative covariate & 0.05 & 0.55 & 2000 & \TestMX{} $-$ \TestM{} (S) & 1.60 & 0.281 \\
Zero / Multiplicative covariate & 0.05 & 0.55 & 2000 & \TestM{} (C) $-$ \TestM{} (S) & -3.65 & 0.625 \\
Zero / Multiplicative covariate & 0.05 & 0.55 & 5000 & \TestMX{} $-$ \TestM{} (S) & 1.50 & 0.272 \\
Zero / Multiplicative covariate & 0.05 & 0.55 & 5000 & \TestM{} (C) $-$ \TestM{} (S) & -2.70 & 0.496 \\
Zero / Multiplicative covariate & 0.05 & 0.55 & 10000 & \TestMX{} $-$ \TestM{} (S) & 1.30 & 0.253 \\
Zero / Multiplicative covariate & 0.05 & 0.55 & 10000 & \TestM{} (C) $-$ \TestM{} (S) & -1.65 & 0.426 \\
Zero / Multiplicative covariate & 0.05 & 0.55 & 20000 & \TestMX{} $-$ \TestM{} (S) & 1.40 & 0.263 \\
Zero / Multiplicative covariate & 0.05 & 0.55 & 20000 & \TestM{} (C) $-$ \TestM{} (S) & -1.35 & 0.414 \\
Zero / Multiplicative covariate & 0.05 & 0.60 & 2000 & \TestMX{} $-$ \TestM{} (S) & 2.05 & 0.317 \\
Zero / Multiplicative covariate & 0.05 & 0.60 & 2000 & \TestM{} (C) $-$ \TestM{} (S) & -6.00 & 0.716 \\
Zero / Multiplicative covariate & 0.05 & 0.60 & 5000 & \TestMX{} $-$ \TestM{} (S) & 2.00 & 0.313 \\
Zero / Multiplicative covariate & 0.05 & 0.60 & 5000 & \TestM{} (C) $-$ \TestM{} (S) & -4.20 & 0.580 \\
Zero / Multiplicative covariate & 0.05 & 0.60 & 10000 & \TestMX{} $-$ \TestM{} (S) & 1.60 & 0.281 \\
Zero / Multiplicative covariate & 0.05 & 0.60 & 10000 & \TestM{} (C) $-$ \TestM{} (S) & -2.85 & 0.499 \\
Zero / Multiplicative covariate & 0.05 & 0.60 & 20000 & \TestMX{} $-$ \TestM{} (S) & 1.55 & 0.276 \\
Zero / Multiplicative covariate & 0.05 & 0.60 & 20000 & \TestM{} (C) $-$ \TestM{} (S) & -1.70 & 0.462 \\
Zero / Multiplicative covariate & 0.05 & 0.75 & 2000 & \TestMX{} $-$ \TestM{} (S) & 1.95 & 0.309 \\
Zero / Multiplicative covariate & 0.05 & 0.75 & 2000 & \TestM{} (C) $-$ \TestM{} (S) & -32.95 & 1.166 \\
Zero / Multiplicative covariate & 0.05 & 0.75 & 5000 & \TestMX{} $-$ \TestM{} (S) & 2.30 & 0.335 \\
Zero / Multiplicative covariate & 0.05 & 0.75 & 5000 & \TestM{} (C) $-$ \TestM{} (S) & -28.75 & 1.109 \\
Zero / Multiplicative covariate & 0.05 & 0.75 & 10000 & \TestMX{} $-$ \TestM{} (S) & 2.45 & 0.346 \\
Zero / Multiplicative covariate & 0.05 & 0.75 & 10000 & \TestM{} (C) $-$ \TestM{} (S) & -22.75 & 1.044 \\
Zero / Multiplicative covariate & 0.05 & 0.75 & 20000 & \TestMX{} $-$ \TestM{} (S) & 2.10 & 0.321 \\
Zero / Multiplicative covariate & 0.05 & 0.75 & 20000 & \TestM{} (C) $-$ \TestM{} (S) & -17.05 & 0.934 \\
Zero / Additive residual & 0.01 & 0.55 & 2000 & \TestGX{} $-$ \TestG{} & 0.05 & 0.050 \\
Zero / Additive residual & 0.01 & 0.55 & 5000 & \TestGX{} $-$ \TestG{} & 0.20 & 0.100 \\
Zero / Additive residual & 0.01 & 0.55 & 10000 & \TestGX{} $-$ \TestG{} & 0.10 & 0.071 \\
Zero / Additive residual & 0.01 & 0.55 & 20000 & \TestGX{} $-$ \TestG{} & 0.15 & 0.087 \\
Zero / Additive residual & 0.01 & 0.60 & 2000 & \TestGX{} $-$ \TestG{} & 0.05 & 0.050 \\
Zero / Additive residual & 0.01 & 0.60 & 5000 & \TestGX{} $-$ \TestG{} & 0.05 & 0.050 \\
Zero / Additive residual & 0.01 & 0.60 & 10000 & \TestGX{} $-$ \TestG{} & 0.10 & 0.071 \\
Zero / Additive residual & 0.01 & 0.60 & 20000 & \TestGX{} $-$ \TestG{} & 0.10 & 0.071 \\
Zero / Additive residual & 0.01 & 0.75 & 2000 & \TestGX{} $-$ \TestG{} & 0.05 & 0.050 \\
Zero / Additive residual & 0.01 & 0.75 & 5000 & \TestGX{} $-$ \TestG{} & 0.25 & 0.112 \\
Zero / Additive residual & 0.01 & 0.75 & 10000 & \TestGX{} $-$ \TestG{} & 0.45 & 0.150 \\
Zero / Additive residual & 0.01 & 0.75 & 20000 & \TestGX{} $-$ \TestG{} & 0.10 & 0.071 \\
Zero / Additive residual & 0.05 & 0.55 & 2000 & \TestGX{} $-$ \TestG{} & 0.60 & 0.173 \\
Zero / Additive residual & 0.05 & 0.55 & 5000 & \TestGX{} $-$ \TestG{} & 0.90 & 0.211 \\
Zero / Additive residual & 0.05 & 0.55 & 10000 & \TestGX{} $-$ \TestG{} & 0.75 & 0.193 \\
Zero / Additive residual & 0.05 & 0.55 & 20000 & \TestGX{} $-$ \TestG{} & 0.70 & 0.186 \\
Zero / Additive residual & 0.05 & 0.60 & 2000 & \TestGX{} $-$ \TestG{} & 0.90 & 0.211 \\
Zero / Additive residual & 0.05 & 0.60 & 5000 & \TestGX{} $-$ \TestG{} & 1.00 & 0.223 \\
Zero / Additive residual & 0.05 & 0.60 & 10000 & \TestGX{} $-$ \TestG{} & 0.95 & 0.217 \\
Zero / Additive residual & 0.05 & 0.60 & 20000 & \TestGX{} $-$ \TestG{} & 1.00 & 0.223 \\
Zero / Additive residual & 0.05 & 0.75 & 2000 & \TestGX{} $-$ \TestG{} & 0.80 & 0.199 \\
Zero / Additive residual & 0.05 & 0.75 & 5000 & \TestGX{} $-$ \TestG{} & 1.35 & 0.258 \\
Zero / Additive residual & 0.05 & 0.75 & 10000 & \TestGX{} $-$ \TestG{} & 1.60 & 0.281 \\
Zero / Additive residual & 0.05 & 0.75 & 20000 & \TestGX{} $-$ \TestG{} & 0.60 & 0.173 \\
Zero / Multiplicative residual & 0.01 & 0.55 & 2000 & \TestGX{} $-$ \TestG{} & 0.20 & 0.100 \\
Zero / Multiplicative residual & 0.01 & 0.55 & 5000 & \TestGX{} $-$ \TestG{} & 0.15 & 0.087 \\
Zero / Multiplicative residual & 0.01 & 0.55 & 10000 & \TestGX{} $-$ \TestG{} & 0.10 & 0.071 \\
Zero / Multiplicative residual & 0.01 & 0.55 & 20000 & \TestGX{} $-$ \TestG{} & 0.15 & 0.087 \\
Zero / Multiplicative residual & 0.01 & 0.60 & 2000 & \TestGX{} $-$ \TestG{} & 0.05 & 0.050 \\
Zero / Multiplicative residual & 0.01 & 0.60 & 5000 & \TestGX{} $-$ \TestG{} & 0.30 & 0.122 \\
Zero / Multiplicative residual & 0.01 & 0.60 & 10000 & \TestGX{} $-$ \TestG{} & 0.15 & 0.087 \\
Zero / Multiplicative residual & 0.01 & 0.60 & 20000 & \TestGX{} $-$ \TestG{} & 0.15 & 0.087 \\
Zero / Multiplicative residual & 0.01 & 0.75 & 2000 & \TestGX{} $-$ \TestG{} & 0.10 & 0.071 \\
Zero / Multiplicative residual & 0.01 & 0.75 & 5000 & \TestGX{} $-$ \TestG{} & 0.15 & 0.087 \\
Zero / Multiplicative residual & 0.01 & 0.75 & 10000 & \TestGX{} $-$ \TestG{} & 0.25 & 0.112 \\
Zero / Multiplicative residual & 0.01 & 0.75 & 20000 & \TestGX{} $-$ \TestG{} & 0.30 & 0.122 \\
Zero / Multiplicative residual & 0.05 & 0.55 & 2000 & \TestGX{} $-$ \TestG{} & 0.60 & 0.173 \\
Zero / Multiplicative residual & 0.05 & 0.55 & 5000 & \TestGX{} $-$ \TestG{} & 0.90 & 0.211 \\
Zero / Multiplicative residual & 0.05 & 0.55 & 10000 & \TestGX{} $-$ \TestG{} & 1.05 & 0.228 \\
Zero / Multiplicative residual & 0.05 & 0.55 & 20000 & \TestGX{} $-$ \TestG{} & 0.40 & 0.141 \\
Zero / Multiplicative residual & 0.05 & 0.60 & 2000 & \TestGX{} $-$ \TestG{} & 0.65 & 0.180 \\
Zero / Multiplicative residual & 0.05 & 0.60 & 5000 & \TestGX{} $-$ \TestG{} & 0.75 & 0.193 \\
Zero / Multiplicative residual & 0.05 & 0.60 & 10000 & \TestGX{} $-$ \TestG{} & 1.05 & 0.228 \\
Zero / Multiplicative residual & 0.05 & 0.60 & 20000 & \TestGX{} $-$ \TestG{} & 0.45 & 0.150 \\
Zero / Multiplicative residual & 0.05 & 0.75 & 2000 & \TestGX{} $-$ \TestG{} & 1.00 & 0.223 \\
Zero / Multiplicative residual & 0.05 & 0.75 & 5000 & \TestGX{} $-$ \TestG{} & 0.80 & 0.199 \\
Zero / Multiplicative residual & 0.05 & 0.75 & 10000 & \TestGX{} $-$ \TestG{} & 1.25 & 0.248 \\
Zero / Multiplicative residual & 0.05 & 0.75 & 20000 & \TestGX{} $-$ \TestG{} & 1.05 & 0.228 \\
Nonzero / Multiplicative covariate & 0.01 & 0.55 & 2000 & \TestMX{} $-$ \TestM{} (S) & 0.10 & 0.071 \\
Nonzero / Multiplicative covariate & 0.01 & 0.55 & 2000 & \TestMU{} (S) $-$ \TestM{} (S) & 0.20 & 0.332 \\
Nonzero / Multiplicative covariate & 0.01 & 0.55 & 2000 & \TestM{} (C) $-$ \TestM{} (S) & -4.40 & 0.588 \\
Nonzero / Multiplicative covariate & 0.01 & 0.55 & 5000 & \TestMX{} $-$ \TestM{} (S) & 0.50 & 0.158 \\
Nonzero / Multiplicative covariate & 0.01 & 0.55 & 5000 & \TestMU{} (S) $-$ \TestM{} (S) & 0.90 & 0.412 \\
Nonzero / Multiplicative covariate & 0.01 & 0.55 & 5000 & \TestM{} (C) $-$ \TestM{} (S) & -1.60 & 0.440 \\
Nonzero / Multiplicative covariate & 0.01 & 0.55 & 10000 & \TestMX{} $-$ \TestM{} (S) & 0.30 & 0.122 \\
Nonzero / Multiplicative covariate & 0.01 & 0.55 & 10000 & \TestMU{} (S) $-$ \TestM{} (S) & 1.05 & 0.444 \\
Nonzero / Multiplicative covariate & 0.01 & 0.55 & 10000 & \TestM{} (C) $-$ \TestM{} (S) & -1.15 & 0.370 \\
Nonzero / Multiplicative covariate & 0.01 & 0.55 & 20000 & \TestMX{} $-$ \TestM{} (S) & 0.25 & 0.112 \\
Nonzero / Multiplicative covariate & 0.01 & 0.55 & 20000 & \TestMU{} (S) $-$ \TestM{} (S) & 2.65 & 0.538 \\
Nonzero / Multiplicative covariate & 0.01 & 0.55 & 20000 & \TestM{} (C) $-$ \TestM{} (S) & -0.50 & 0.353 \\
Nonzero / Multiplicative covariate & 0.01 & 0.60 & 2000 & \TestMX{} $-$ \TestM{} (S) & 0.15 & 0.087 \\
Nonzero / Multiplicative covariate & 0.01 & 0.60 & 2000 & \TestMU{} (S) $-$ \TestM{} (S) & -0.65 & 0.364 \\
Nonzero / Multiplicative covariate & 0.01 & 0.60 & 2000 & \TestM{} (C) $-$ \TestM{} (S) & -7.25 & 0.690 \\
Nonzero / Multiplicative covariate & 0.01 & 0.60 & 5000 & \TestMX{} $-$ \TestM{} (S) & 0.30 & 0.122 \\
Nonzero / Multiplicative covariate & 0.01 & 0.60 & 5000 & \TestMU{} (S) $-$ \TestM{} (S) & 0.45 & 0.403 \\
Nonzero / Multiplicative covariate & 0.01 & 0.60 & 5000 & \TestM{} (C) $-$ \TestM{} (S) & -3.05 & 0.541 \\
Nonzero / Multiplicative covariate & 0.01 & 0.60 & 10000 & \TestMX{} $-$ \TestM{} (S) & 0.25 & 0.112 \\
Nonzero / Multiplicative covariate & 0.01 & 0.60 & 10000 & \TestMU{} (S) $-$ \TestM{} (S) & 0.45 & 0.498 \\
Nonzero / Multiplicative covariate & 0.01 & 0.60 & 10000 & \TestM{} (C) $-$ \TestM{} (S) & -2.45 & 0.463 \\
Nonzero / Multiplicative covariate & 0.01 & 0.60 & 20000 & \TestMX{} $-$ \TestM{} (S) & 0.15 & 0.087 \\
Nonzero / Multiplicative covariate & 0.01 & 0.60 & 20000 & \TestMU{} (S) $-$ \TestM{} (S) & 2.00 & 0.532 \\
Nonzero / Multiplicative covariate & 0.01 & 0.60 & 20000 & \TestM{} (C) $-$ \TestM{} (S) & -1.35 & 0.408 \\
Nonzero / Multiplicative covariate & 0.01 & 0.75 & 2000 & \TestMX{} $-$ \TestM{} (S) & 0.40 & 0.141 \\
Nonzero / Multiplicative covariate & 0.01 & 0.75 & 2000 & \TestMU{} (S) $-$ \TestM{} (S) & -1.25 & 0.408 \\
Nonzero / Multiplicative covariate & 0.01 & 0.75 & 2000 & \TestM{} (C) $-$ \TestM{} (S) & -31.45 & 1.133 \\
Nonzero / Multiplicative covariate & 0.01 & 0.75 & 5000 & \TestMX{} $-$ \TestM{} (S) & 0.70 & 0.186 \\
Nonzero / Multiplicative covariate & 0.01 & 0.75 & 5000 & \TestMU{} (S) $-$ \TestM{} (S) & -1.50 & 0.489 \\
Nonzero / Multiplicative covariate & 0.01 & 0.75 & 5000 & \TestM{} (C) $-$ \TestM{} (S) & -25.20 & 1.064 \\
Nonzero / Multiplicative covariate & 0.01 & 0.75 & 10000 & \TestMX{} $-$ \TestM{} (S) & 0.30 & 0.122 \\
Nonzero / Multiplicative covariate & 0.01 & 0.75 & 10000 & \TestMU{} (S) $-$ \TestM{} (S) & -2.70 & 0.563 \\
Nonzero / Multiplicative covariate & 0.01 & 0.75 & 10000 & \TestM{} (C) $-$ \TestM{} (S) & -21.25 & 0.994 \\
Nonzero / Multiplicative covariate & 0.01 & 0.75 & 20000 & \TestMX{} $-$ \TestM{} (S) & 0.60 & 0.173 \\
Nonzero / Multiplicative covariate & 0.01 & 0.75 & 20000 & \TestMU{} (S) $-$ \TestM{} (S) & -0.70 & 0.675 \\
Nonzero / Multiplicative covariate & 0.01 & 0.75 & 20000 & \TestM{} (C) $-$ \TestM{} (S) & -13.65 & 0.874 \\
Nonzero / Multiplicative covariate & 0.05 & 0.55 & 2000 & \TestMX{} $-$ \TestM{} (S) & 1.95 & 0.309 \\
Nonzero / Multiplicative covariate & 0.05 & 0.55 & 2000 & \TestMU{} (S) $-$ \TestM{} (S) & 3.80 & 0.740 \\
Nonzero / Multiplicative covariate & 0.05 & 0.55 & 2000 & \TestM{} (C) $-$ \TestM{} (S) & -3.15 & 0.577 \\
Nonzero / Multiplicative covariate & 0.05 & 0.55 & 5000 & \TestMX{} $-$ \TestM{} (S) & 1.00 & 0.223 \\
Nonzero / Multiplicative covariate & 0.05 & 0.55 & 5000 & \TestMU{} (S) $-$ \TestM{} (S) & 12.05 & 0.930 \\
Nonzero / Multiplicative covariate & 0.05 & 0.55 & 5000 & \TestM{} (C) $-$ \TestM{} (S) & -1.85 & 0.459 \\
Nonzero / Multiplicative covariate & 0.05 & 0.55 & 10000 & \TestMX{} $-$ \TestM{} (S) & 1.40 & 0.263 \\
Nonzero / Multiplicative covariate & 0.05 & 0.55 & 10000 & \TestMU{} (S) $-$ \TestM{} (S) & 27.00 & 1.125 \\
Nonzero / Multiplicative covariate & 0.05 & 0.55 & 10000 & \TestM{} (C) $-$ \TestM{} (S) & -1.40 & 0.380 \\
Nonzero / Multiplicative covariate & 0.05 & 0.55 & 20000 & \TestMX{} $-$ \TestM{} (S) & 1.35 & 0.258 \\
Nonzero / Multiplicative covariate & 0.05 & 0.55 & 20000 & \TestMU{} (S) $-$ \TestM{} (S) & 50.40 & 1.233 \\
Nonzero / Multiplicative covariate & 0.05 & 0.55 & 20000 & \TestM{} (C) $-$ \TestM{} (S) & -1.00 & 0.374 \\
Nonzero / Multiplicative covariate & 0.05 & 0.60 & 2000 & \TestMX{} $-$ \TestM{} (S) & 2.05 & 0.317 \\
Nonzero / Multiplicative covariate & 0.05 & 0.60 & 2000 & \TestMU{} (S) $-$ \TestM{} (S) & 2.20 & 0.780 \\
Nonzero / Multiplicative covariate & 0.05 & 0.60 & 2000 & \TestM{} (C) $-$ \TestM{} (S) & -5.80 & 0.684 \\
Nonzero / Multiplicative covariate & 0.05 & 0.60 & 5000 & \TestMX{} $-$ \TestM{} (S) & 1.40 & 0.263 \\
Nonzero / Multiplicative covariate & 0.05 & 0.60 & 5000 & \TestMU{} (S) $-$ \TestM{} (S) & 11.20 & 0.932 \\
Nonzero / Multiplicative covariate & 0.05 & 0.60 & 5000 & \TestM{} (C) $-$ \TestM{} (S) & -2.75 & 0.533 \\
Nonzero / Multiplicative covariate & 0.05 & 0.60 & 10000 & \TestMX{} $-$ \TestM{} (S) & 1.10 & 0.233 \\
Nonzero / Multiplicative covariate & 0.05 & 0.60 & 10000 & \TestMU{} (S) $-$ \TestM{} (S) & 25.40 & 1.137 \\
Nonzero / Multiplicative covariate & 0.05 & 0.60 & 10000 & \TestM{} (C) $-$ \TestM{} (S) & -2.55 & 0.441 \\
Nonzero / Multiplicative covariate & 0.05 & 0.60 & 20000 & \TestMX{} $-$ \TestM{} (S) & 1.15 & 0.238 \\
Nonzero / Multiplicative covariate & 0.05 & 0.60 & 20000 & \TestMU{} (S) $-$ \TestM{} (S) & 48.45 & 1.253 \\
Nonzero / Multiplicative covariate & 0.05 & 0.60 & 20000 & \TestM{} (C) $-$ \TestM{} (S) & -1.70 & 0.429 \\
Nonzero / Multiplicative covariate & 0.05 & 0.75 & 2000 & \TestMX{} $-$ \TestM{} (S) & 3.05 & 0.385 \\
Nonzero / Multiplicative covariate & 0.05 & 0.75 & 2000 & \TestMU{} (S) $-$ \TestM{} (S) & -5.90 & 0.871 \\
Nonzero / Multiplicative covariate & 0.05 & 0.75 & 2000 & \TestM{} (C) $-$ \TestM{} (S) & -29.15 & 1.137 \\
Nonzero / Multiplicative covariate & 0.05 & 0.75 & 5000 & \TestMX{} $-$ \TestM{} (S) & 1.35 & 0.258 \\
Nonzero / Multiplicative covariate & 0.05 & 0.75 & 5000 & \TestMU{} (S) $-$ \TestM{} (S) & -3.90 & 1.097 \\
Nonzero / Multiplicative covariate & 0.05 & 0.75 & 5000 & \TestM{} (C) $-$ \TestM{} (S) & -24.85 & 1.063 \\
Nonzero / Multiplicative covariate & 0.05 & 0.75 & 10000 & \TestMX{} $-$ \TestM{} (S) & 1.75 & 0.293 \\
Nonzero / Multiplicative covariate & 0.05 & 0.75 & 10000 & \TestMU{} (S) $-$ \TestM{} (S) & 6.45 & 1.287 \\
Nonzero / Multiplicative covariate & 0.05 & 0.75 & 10000 & \TestM{} (C) $-$ \TestM{} (S) & -19.15 & 0.959 \\
Nonzero / Multiplicative covariate & 0.05 & 0.75 & 20000 & \TestMX{} $-$ \TestM{} (S) & 2.75 & 0.366 \\
Nonzero / Multiplicative covariate & 0.05 & 0.75 & 20000 & \TestMU{} (S) $-$ \TestM{} (S) & 29.05 & 1.446 \\
Nonzero / Multiplicative covariate & 0.05 & 0.75 & 20000 & \TestM{} (C) $-$ \TestM{} (S) & -12.20 & 0.837 \\
\end{longtable}
\endgroup

\FloatBarrier

\section{Finite-sample diagnostics}
\label{sec:emp-stress}
\subsection{Differences between averaged SGD and OLS}

Figure~\ref{fig:CS-pairing} compares the Track~S and Track~C estimators computed from the same observations. In the primary direction, their normalised root-$n$ differences decrease over the reported sample sizes and are smaller at $\kappa=0.55$ than at $\kappa=0.75$. Several differences increase in the weak direction, particularly at $\kappa=0.75$. These results relate the remaining finite-sample over-rejection to the stepsize exponent and the contrast direction.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth,height=0.85\textheight,keepaspectratio]{figures/pr_ols_pairing.pdf}
\caption{Root mean square of $\sqrt n\,b^\top(\bar w_n-\hat w_n)/\sqrt{V_{\mathrm{path}}}$ over $R=2000$ replications, with $\epsilon_d=0.05$ for covariate quantisation. Columns show the primary direction $b=(e_1-e_2)/\sqrt2$ and the weak direction $b=e_{10}$.}
\label{fig:CS-pairing}
\end{figure}

\subsection{Remainder decomposition}
\label{sec:integrated-remainders}

Lemma~\ref{lem:lin} gives
\[
H_q\sqrt n\,\bar\eta_n
=
\frac1{\sqrt n}\sum_{t=1}^nD_t
+B_n+J_n-R_{H,n},
\]
with
\[
R_n
=
H_q^{-1}(B_n+J_n-R_{H,n}).
\]
The remainder $R_n$ is already on the
root-$n$ scale.

Let $V_{\mathrm{ref}}>0$ denote the
state- and direction-specific population
variance reference used for normalisation
in Figures~\ref{fig:S-rem}
and~\ref{fig:PR-bias}.
The variance is $V_{\mathrm{path}}$ for covariate quantisation, $V_0$ for full precision, and $V_G$ for residual quantisation.
The normalisation constants are the population variances computed analytically for each Gaussian mechanism and contrast.
For a direction $b$ (the primary contrast or $e_{10}$), define the
normalised scalar components
\[
B_n^b
=
\frac{b^\top H_q^{-1}B_n}
{\sqrt{V_{\mathrm{ref}}}},
\qquad
J_n^b
=
\frac{b^\top H_q^{-1}J_n}
{\sqrt{V_{\mathrm{ref}}}},
\]
\[
R_{H,n}^b
=
\frac{b^\top H_q^{-1}R_{H,n}}
{\sqrt{V_{\mathrm{ref}}}},
\qquad
R_n^b
=
\frac{b^\top R_n}
{\sqrt{V_{\mathrm{ref}}}}.
\]
They satisfy
\[
R_n^b=B_n^b+J_n^b-R_{H,n}^b.
\]
The component RMS curves describe the magnitude of each term. The RMS of $R_n^b$ also depends on their cross-moments.
Figure~\ref{fig:PR-bias} and Table~\ref{tab:pr-diagnostic} summarise the normalised estimation errors.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth,height=0.85\textheight,keepaspectratio]{figures/pr_remainders.pdf}
\caption{Root mean square of the normalised remainder components $B_n^b$, $J_n^b$, $R_{H,n}^b$, and $R_n^b$, additive covariate quantisation, Track~S, with $\epsilon_d=0.05$ and $R=2000$. Rows correspond to $\kappa=0.55,0.60,0.75$. Columns show the primary direction $b=(e_1-e_2)/\sqrt2$ and the weak direction $b=e_{10}$. Vertical scales differ across panels.}
\label{fig:S-rem}
\end{figure}

\subsection{Initialisation effects}
Figure~\ref{fig:PR-bias} reports signed
Track~S estimation errors.
Let
\[
D_{n,r}^b
=
\frac{\sqrt n\,b^\top
(\bar w_{n,r}-w^\dagger)}
{\sqrt{V_{\mathrm{ref}}}},
\]
where $w^\dagger=w^{(q)*}$ for covariate quantisation
and $w^\dagger=w^*$ under full precision
or residual quantisation.
The empirical mean is compared with the
deterministic mean implied by
\[
m_t=(I-\gamma_tH_q)m_{t-1},
\qquad
m_0=w_0-w^\dagger.
\]
For the averaging convention used here,
the corresponding normalised mean is
\[
\frac{b^\top\sum_{t=0}^{n-1}m_t}
{\sqrt{nV_{\mathrm{ref}}}}.
\]

The weak direction, with eigenvalue $0.01$, retains appreciable finite-sample effects, particularly at $\kappa=0.75$, revealing discrepancies that are less pronounced in the primary contrast.
The normalised component magnitudes describe the finite-sample optimisation error, while the deterministic mean recursion identifies the contribution of initialisation.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth,height=0.85\textheight,keepaspectratio]{figures/pr_signed_bias.pdf}
\caption{Mean normalised Track~S estimation error $D_{n,r}^b$, with $R=2000$. Rows show full precision, additive covariate quantisation at $\epsilon_d=0.05$, and multiplicative residual quantisation at $\epsilon_o=0.05$. Columns show the primary and weak directions. Solid lines are empirical means, with pointwise Monte Carlo intervals $\bar D_n^b\pm1.96s_{D,n}/\sqrt R$, where $s_{D,n}$ is the sample standard deviation. Dotted lines are the normalised means from the recursion for $m_t$. Vertical scales differ across panels.}
\label{fig:PR-bias}
\end{figure}

\FloatBarrier
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}lrrlrrrr@{}}\caption{Empirical moments and quantiles of the normalised Track~S estimation error $D_{n,r}^b$ at $n=20000$, with $R=2000$. Primary and Weak denote $b=(e_1-e_2)/\sqrt2$ and $b=e_{10}$. Here $\epsilon=\epsilon_d$ for covariate quantisation and $\epsilon=\epsilon_o$ for residual quantisation. SD is the sample standard deviation, and $q_p$ is the empirical $p$-quantile computed by linear interpolation.}\label{tab:pr-diagnostic}\\
\toprule Quantisation & $\epsilon$ & $\kappa$ & Direction & Mean $D_n^b$ & SD & $q_{0.025}$ & $q_{0.975}$ \\ \midrule\endfirsthead
\multicolumn{8}{l}{\textit{Table~\thetable\ (continued)}}\\
\toprule Quantisation & $\epsilon$ & $\kappa$ & Direction & Mean $D_n^b$ & SD & $q_{0.025}$ & $q_{0.975}$ \\ \midrule\endhead
\bottomrule\endfoot
Full precision & 0 & 0.55 & Primary & 0.093 & 1.046 & -1.958 & 2.111 \\
Full precision & 0 & 0.55 & Weak & -6.362 & 1.488 & -9.257 & -3.417 \\
Full precision & 0 & 0.60 & Primary & 0.131 & 1.071 & -1.977 & 2.221 \\
Full precision & 0 & 0.60 & Weak & -7.968 & 1.613 & -11.020 & -4.744 \\
Full precision & 0 & 0.75 & Primary & 0.696 & 1.468 & -2.326 & 3.518 \\
Full precision & 0 & 0.75 & Weak & -11.341 & 1.797 & -14.762 & -7.522 \\
Additive covariate & 0.05 & 0.55 & Primary & 0.093 & 1.038 & -1.833 & 2.104 \\
Additive covariate & 0.05 & 0.55 & Weak & -0.282 & 1.294 & -2.709 & 2.329 \\
Additive covariate & 0.05 & 0.60 & Primary & 0.131 & 1.060 & -1.889 & 2.198 \\
Additive covariate & 0.05 & 0.60 & Weak & -0.535 & 1.612 & -3.648 & 2.533 \\
Additive covariate & 0.05 & 0.75 & Primary & 0.762 & 1.470 & -2.132 & 3.656 \\
Additive covariate & 0.05 & 0.75 & Weak & -1.994 & 3.605 & -9.465 & 4.941 \\
Multiplicative covariate & 0.05 & 0.55 & Primary & 0.081 & 1.047 & -1.992 & 2.138 \\
Multiplicative covariate & 0.05 & 0.55 & Weak & -5.997 & 1.483 & -8.864 & -3.170 \\
Multiplicative covariate & 0.05 & 0.60 & Primary & 0.116 & 1.070 & -2.015 & 2.211 \\
Multiplicative covariate & 0.05 & 0.60 & Weak & -7.513 & 1.606 & -10.627 & -4.408 \\
Multiplicative covariate & 0.05 & 0.75 & Primary & 0.646 & 1.457 & -2.313 & 3.498 \\
Multiplicative covariate & 0.05 & 0.75 & Weak & -10.701 & 1.774 & -14.054 & -6.962 \\
Additive residual & 0.05 & 0.55 & Primary & 0.092 & 1.047 & -1.942 & 2.141 \\
Additive residual & 0.05 & 0.55 & Weak & -6.207 & 1.480 & -9.080 & -3.275 \\
Additive residual & 0.05 & 0.60 & Primary & 0.128 & 1.071 & -1.943 & 2.207 \\
Additive residual & 0.05 & 0.60 & Weak & -7.774 & 1.601 & -10.891 & -4.610 \\
Additive residual & 0.05 & 0.75 & Primary & 0.675 & 1.462 & -2.266 & 3.503 \\
Additive residual & 0.05 & 0.75 & Weak & -11.067 & 1.779 & -14.612 & -7.311 \\
Multiplicative residual & 0.05 & 0.55 & Primary & 0.085 & 1.045 & -2.010 & 2.070 \\
Multiplicative residual & 0.05 & 0.55 & Weak & -6.203 & 1.496 & -9.012 & -3.293 \\
Multiplicative residual & 0.05 & 0.60 & Primary & 0.121 & 1.069 & -2.041 & 2.131 \\
Multiplicative residual & 0.05 & 0.60 & Weak & -7.769 & 1.623 & -10.808 & -4.532 \\
Multiplicative residual & 0.05 & 0.75 & Primary & 0.673 & 1.468 & -2.256 & 3.465 \\
Multiplicative residual & 0.05 & 0.75 & Weak & -11.059 & 1.811 & -14.439 & -7.216 \\
\end{longtable}
\endgroup

\FloatBarrier

\section{Additional simulations}
\label{sec:sensitivity}
\subsection{Covariance spectrum}

Table~\ref{tab:r20-j1} uses the spectrum
$\lambda_j=j^{-1}$ with $d=10$.
Truncation is inactive in all $2000$ replications, which satisfy $E_n$.
The variance mismatch is less pronounced than
under $\lambda_j=j^{-2}$: at $\epsilon_d=0.05$,
the limiting \TestAX{} rejection probability is
approximately $5.86\%$.

\begin{table}[!htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\tbl{Null rejection rates (\%), additive covariate quantisation, Track~C, with $d=10$, $\lambda_j=j^{-1}$, $\alpha=0.05$, and $R=2000$. Values in each entry correspond to $n=2000,5000,10000,20000$, respectively.}
{\scriptsize
\begin{tabular}{@{}lcccc@{}}
\toprule
$\epsilon_d$
& \TestFC{}
& \TestO{}
& \TestAX{}
& \TestAU{} \\
\midrule
0.01
& 5.30/4.75/4.10/4.85
& 5.10/4.85/4.30/5.15
& 5.35/4.75/4.20/5.00
& 5.80/5.75/7.70/11.30 \\
0.05
& 4.95/5.20/4.75/5.25
& 4.80/5.60/4.70/5.10
& 5.90/6.10/5.40/6.00
& 18.15/34.00/59.65/86.65 \\
\bottomrule
\end{tabular}}
\label{tab:r20-j1}

\smallskip
\begin{minipage}{0.98\linewidth}
\footnotesize
The unquantised OLS sandwich rejection percentages
are $5.20/4.85/4.10/5.40$ in the same sample-size
order.
The underlying draws are shared across
quantisation levels, so these results are correlated.
\end{minipage}
\end{table}

\FloatBarrier

\subsection{Spectral truncation}
\label{sec:truncation-stress}

The stress design uses $d=50$,
$\lambda_j=j^{-2}$, and $\tau=10^{-3}$.
Since
\[
\frac{\lambda_{50}}{\lambda_1}
=0.0004<\tau,
\]
the design does not satisfy S-Trunc, and truncation is active in every replication, with $E_n$ false throughout.
Table~\ref{tab:r20-stress} compares the truncated \TestFC{} and
\TestAX{} constructions with \TestO{}, which uses the true $H$
without truncation.

\begin{table}[!htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\tbl{Null rejection rates (\%) and variance ratios, additive covariate quantisation, Track~C, with $d=50$, $\lambda_j=j^{-2}$, $\tau=10^{-3}$, $\alpha=0.05$, and $R=2000$. \TestFC{} and \TestAX{} use truncation, whereas \TestO{} uses the true $H$. The variance ratio uses $\widetilde V_{\mathrm{feas}}$, an independent Monte Carlo approximation to the untruncated population variance based on $10^6$ draws. Dashes indicate unreported ratios.}
{\scriptsize
\begin{tabular}{@{}lrccccc@{}}
\toprule
$\epsilon_d$
& $n$
& \TestFC{}
& Mean $\hat V_n^{\mathrm{feas}}/
        \widetilde V_{\mathrm{feas}}$
& \TestO{}
& \TestAX{}
& \TestAU{} \\
\midrule
0.05 & 2000
& 0.10 & 5.065 & 5.15 & 9.10 & 60.25 \\
0.05 & 5000
& 0.20 & 2.725 & 5.85 & 9.60 & 94.00 \\
0.05 & 10000
& 0.70 & 1.819 & 5.30 & 11.70 & 99.85 \\
0.01 & 2000
& 2.50 & --- & 5.00 & 6.20 & 8.50 \\
0.01 & 5000
& 3.85 & --- & 6.00 & 7.30 & 13.15 \\
0.01 & 10000
& 4.55 & --- & 4.95 & 6.90 & 22.50 \\
\bottomrule
\end{tabular}}
\label{tab:r20-stress}
\end{table}

\FloatBarrier

\subsection{Local alternatives}
\label{sec:supp-local-diagnostics}

The local-alternative experiment compares the full-precision Track~C test with \TestMX{} under multiplicative covariate quantisation.
The design has $d=50$, $\lambda_j=j^{-2}$,
$n=5000$, $R=150$, and
\[
w_n^*
=
\mathbf 1+\frac{\nu}{\sqrt n}a,
\qquad
a=\frac{e_1-e_2}{\sqrt2}.
\]
Since $a^\top\mathbf 1=0$ and $a^\top a=1$,
\[
a^\top w_n^*=\frac{\nu}{\sqrt n}.
\]
Thus $\nu=0$ gives the true null
$H_0:a^\top w^*=0$, whereas $\nu>0$ gives
local alternatives of the form in
Definition~\ref{def:locarr}.

The full-precision row of
Table~\ref{tab:local-diagnostic}
uses the OLS sandwich test.
The quantised row, at $\epsilon_d=0.05$,
uses the statistic \TestMX{}.
On the same observations,
\[
T_n^{\mathrm{MX}}
=
(1+\epsilon_d)T_n^M.
\]
Consequently,
\[
\left\{
|T_n^M|>z_{1-\alpha/2}
\right\}
\subseteq
\left\{
|T_n^{\mathrm{MX}}|>z_{1-\alpha/2}
\right\}.
\]
The rejection probability of \TestMX{} thus combines local power with the effect of its distorted null rejection rate.
The reported rejection rates increase
with $\nu$ in both rows.
With $R=150$, the Monte Carlo standard error of a rejection percentage is at most
\[
100\sqrt{\frac{1}{4R}}\approx4.1\quad\text{percentage points}.
\]

\begin{table}[!htbp]
\centering
\small
\setlength{\tabcolsep}{6pt}
\tbl{Rejection rates (\%) for $H_0:a^\top w^*=0$, Track~C, under $w_n^*=\mathbf1+(\nu/\sqrt n)a$, with $d=50$, $\lambda_j=j^{-2}$, $n=5000$, $\alpha=0.05$, and $R=150$. The rows compare full-precision OLS with \TestMX{} under multiplicative covariate quantisation.}
{\small
\begin{tabular}{@{}llccccc@{}}
\toprule
Statistic
& $\epsilon_d$
& $\nu=0$
& $1$
& $2$
& $3$
& $4$ \\
\midrule
Full-precision OLS
& 0
& 4.67 & 6.00 & 30.67 & 52.00 & 70.67 \\
\TestMX{}
& 0.05
& 6.67 & 8.67 & 24.67 & 42.67 & 71.33 \\
\bottomrule
\end{tabular}}
\label{tab:local-diagnostic}
\end{table}

\FloatBarrier

\subsection{Constant stepsizes}
\label{sec:supp-trackS}

The constant-step experiments use averaged SGD under residual quantisation with $d=50$, $\lambda_j=j^{-2}$, $a=(e_1-e_2)/\sqrt2$, and $w^*=\mathbf1$. The null is $H_0:a^\top w^*=0$, and the stepsize is
\[
\gamma=\frac{\gamma_{\mathrm{factor}}}{\operatorname{tr}(H)}.
\]
The covariates are unquantised, so $H^{(q)}=H$. Appendix~\ref{sec:supp-fixedgamma} shows that a fixed stepsize can produce a long-run variance different from the decreasing-step limit.
Both variance estimators evaluate residuals at the averaged-SGD estimate. The quantisation-adjusted estimator uses the homoscedastic residual-variance formula including the residual quantisation contribution. The residual sandwich estimator has no explicit quantisation adjustment. Their formulas therefore differ in their treatment of both heteroscedasticity and quantisation. The comparison uses separately seeded, unpaired replications.

Table~\ref{tab:constant-step} and Figure~\ref{fig:constant-step} report rejection rates at $n=5000$ and $\epsilon_o=0.05$. Rates increase with the stepsize factor, reaching $48.50\%$--$59.25\%$ at $\gamma_{\mathrm{factor}}=1$. The quantisation-adjusted estimator gives lower rates at each setting, and the smallest stepsize factor gives rates closest to the nominal level.
The three factors $\gamma_{\mathrm{factor}}\in\{0.25,0.50,1.00\}$ illustrate the stepsize dependence of the averaged-iterate variance discussed in Remark~\ref{rem:fixed-gamma}.

\begin{table}[!htbp]
\centering
\small
\setlength{\tabcolsep}{5pt}
\tbl{Null rejection rates (\%), constant-step averaged SGD under residual quantisation, with $d=50$, $\lambda_j=j^{-2}$, $n=5000$, $\epsilon_o=0.05$, $\alpha=0.05$, $R=400$, and homoscedastic noise. Both variance estimators use residuals at the averaged estimate.}
{\small
\begin{tabular}{@{}llccc@{}}
\toprule
Residual quantisation
& Variance estimator
& $\gamma_{\mathrm{factor}}=0.25$
& $0.5$
& $1.0$ \\
\midrule
Multiplicative & Quantisation-adjusted & 6.00 & 12.25 & 55.00 \\
Multiplicative & Residual sandwich & 9.75 & 15.75 & 59.25 \\
Additive       & Quantisation-adjusted & 6.25 & 8.75 & 48.50 \\
Additive       & Residual sandwich & 7.75 & 12.00 & 54.75 \\
\bottomrule
\end{tabular}}
\label{tab:constant-step}
\end{table}

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth,height=0.85\textheight,keepaspectratio]{figures/constant_step_rates.pdf}
\caption{Null rejection rates (\%), constant-step averaged SGD under residual quantisation, with $d=50$, $\lambda_j=j^{-2}$, $a=(e_1-e_2)/\sqrt2$, $w^*=\mathbf1$, $n=5000$, $\epsilon_o=0.05$, $\alpha=0.05$, and $R=400$. The stepsize is $\gamma=\gamma_{\mathrm{factor}}/\operatorname{tr}(H)$. The dashed line marks the nominal level.}
\label{fig:constant-step}
\end{figure}

\FloatBarrier

\section{Further discussion}
\label{sec:discussion}
Quantised regression tests depend on the target of the estimator, its sampling variance, and the finite-sample error of iterative estimation. The feasible correction and the comparisons between Tracks~C and~S distinguish these contributions.

\subsection{Inferential implications}
Unbiased quantisation can preserve the order of prediction risk while changing the calibration of a hypothesis test. For covariate quantisation, the relevant correction depends on how the second moments change the regression target. For residual quantisation, the target remains fixed but the SGD innovation variance increases. In both cases, valid inference pairs the corrected contrast with its matching standard error.

The additive feasible construction illustrates why estimating a correction matters at first order. Its influence function contains the empirical Gram fluctuation, and the corrected-score sandwich estimates the resulting variance. An oracle numerator based on the population Gram matrix has a different influence function. Their variance ordering depends on the distribution: the independent Gaussian design gives a larger feasible variance, whereas the counterexample in Appendix~\ref{sec:supp-N} reverses the ordering.

\subsection{Finite-sample interpretation}
The numerical results show both the benefit of the corrections and the effect of optimisation error. In the nonzero-null multiplicative experiment, centring on the original coefficient scale substantially improves calibration, and rescaling the standard error provides the additional required adjustment. For averaged SGD, sizeable over-rejection remains at the larger stepsize exponent even when the asymptotic variance formula is correct.

The averaged-SGD decomposition helps interpret these discrepancies. Its boundary and summation terms have bounds of order \(n^{(\kappa-1)/2}\), which decay slowly for larger \(\kappa\). Comparisons between Tracks~C and~S on the same observations reveal the remaining algorithmic error directly, and the weak-direction diagnostics show that initialisation effects can persist beyond those seen in the primary contrast. 

\subsection{Further directions}
\label{sec:param-extension}
Further questions concern inference with estimated quantisation levels, heteroscedastic residual quantisation, and finite-grid mechanisms with overload or saturation. Estimating the quantisation level adds calibration uncertainty to the corrected moment equation. Heteroscedastic residual quantisation leads to a matrix-valued innovation covariance.

Local-array limits for averaged SGD and inference under parameter quantisation are also of interest. A fresh unbiased parameter quantiser preserves the population mean-drift root and contributes a potentially state-dependent innovation covariance. Appendix~\ref{sec:supp-param} gives its conditional moments.

\FloatBarrier
\end{document}